\documentclass[11pt,a4paper]{article}
\newcommand{\PaperTitle}{Zeta pseudomoments from Brownian maxima to the supremum norm}
\newcommand{\TitleLines}{Zeta pseudomoments from Brownian maxima\\[.12em] to the supremum norm}
\newcommand{\ShortTitle}{Zeta pseudomoments}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,top=27mm,bottom=29mm,left=29mm,right=29mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor,booktabs,enumitem,fancyhdr}
\usepackage{titlesec}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182E42}
\definecolor{link}{HTML}{155474}
\hypersetup{colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,
  pdfauthor={Brice Pouly},pdftitle={\PaperTitle},bookmarksnumbered=true,bookmarksopen=false}
\setlist{nosep,topsep=.4em,leftmargin=*}
\titleformat{\section}{\normalfont\large\bfseries\color{ink}}{\thesection}{.8em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.8ex plus .9ex minus .3ex}{1.3ex plus .4ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.8ex plus .2ex}
\newcommand{\frontmatterRMF}{%
 \thispagestyle{plain}
 \begin{center}
 {\LARGE\bfseries\color{ink}\TitleLines\par}
 \vspace{.9em}{\large Brice Pouly\par}
 \vspace{.45em}{\small Research and writing with AI assistance\par}
 \end{center}\vspace{.25em}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\Tr}{tr}
\newcommand{\eps}{\varepsilon}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}

\newcommand{\one}{\mathbf1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\newcommand{\qt}{\mathbb Q}
\newcommand{\et}{\mathbb E}
\newcommand{\gn}{\gamma_{\rm E}}
\newcommand{\bH}{\mathcal H}
\newcommand{\bD}{\mathcal D}
\newcommand{\bN}{\mathcal N}
\newcommand{\bW}{\mathcal W}
\newcommand{\bP}{\mathcal P}

\newcommand{\bL}{\mathcal L}
\newcommand{\bU}{\mathcal U}

\newcommand{\bB}{\mathcal B}

\newcommand{\wh}{\widehat}

\newcommand{\toLaw}{\Longrightarrow}
\newcommand{\dd}{\,d}
\newcommand{\phibar}{\overline\Phi}
\newcommand{\bC}{\mathcal C}
\newcommand{\bI}{\mathcal I}

\newcommand{\bM}{\mathcal M}

\newcommand{\dick}{\varrho}

\newcommand{\Qstar}{\mathbb Q_*}
\newcommand{\Estar}{\mathbb E_*}
\newcommand{\pstar}{p_*}
\newcommand{\bE}{\mathcal E}
\newcommand{\bJ}{\mathcal J}

\newcommand{\sX}{\mathcal S_X}
\newcommand{\Gau}{\mathrm{G}}
\newcommand{\Haar}{\mathrm{U}}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\rank}{rank}
\begin{document}
\frontmatterRMF
\begin{abstract}
Let \(f\) be a Steinhaus random multiplicative function. We show
that the logarithm of the modulus of \(\sum_{n\le X} f(n)/\sqrt n\)
follows the running maximum of a Brownian motion on the
\(\log\log X\) scale. The central limit is half-normal.
We give asymptotic formulas with leading constants for all
positive real pseudomoments of the Riemann zeta function,
including a transition at orders tending to zero. We also obtain
precise probabilities from the central range up to every fixed
power of \(\log X\). These results hold for the running maximum
of the modulus as well. A lower bound at a prescribed cutoff comes
from the energy of earlier sums in the conditional variance over
the last primes.
For every positive real order the leading constant of the
terminal moment factors into an arithmetic product and a
limit of moments of truncated characteristic polynomials of
Haar unitary matrices. We determine the moments and the
probabilities of large values of the truncations also when their
degree is a positive fraction of the matrix size.
For growing orders \(2q\) we obtain a relative asymptotic
for the pseudomoment up to every fixed multiple of
\(\log X/\log\log X\), and the asymptotic volume of the
polytope of doubly substochastic matrices. At larger orders
we estimate the logarithm of the norm and determine the
threshold at which it reaches a given fraction of its maximum.
The Dickman function sets the exponent of this threshold.
Close to the maximum we obtain relative asymptotics for
moments and probabilities in terms of the covariance
of the prime exponents.
\end{abstract}
\begingroup\small\linespread{.96}\selectfont
\tableofcontents
\endgroup
\section{How much of a large product survives?}\label{sec:results}

Let the \(f(p)\) at the primes be independent and uniform on the
complex unit circle. Extend \(f\) completely multiplicatively with
\(f(1)=1\). Put
\begin{equation}\label{eq:basic}
 S(v)=\sum_{n\le e^v}\frac{f(n)}{\sqrt n},\qquad
 P_b(s)=\prod_{\log p\le b}(1-f(p)p^{-1/2-s})^{-1}.
\end{equation}
All logarithms of positive numbers are natural. Write
\(L=\log X\), \(T=\log L\), with \(X\) real tending to infinity.

There are two simple calculations for the size of \(S(L)\).
By orthogonality
\[
 \EE |S(L)|^2=L+O(1).
\]
On the other hand, including the terms with all prime factors
at most \(X\), regardless of the size of the integer, gives
\(P_L(0)\). Its logarithmic modulus has mean zero and variance
\(T/2+O(1)\), and a normal limit after division by \(\sqrt{T/2}\).
What happens if this logarithm rises high and then falls back
before the cutoff?

For example, consider the two events
\[
 \log |P_{\sqrt L}(0)|>\sqrt{T/2},\qquad
 \log |P_L(0)|<0 .
\]
Their intersection has a limiting probability strictly greater
than zero by the independent increments in the two products.
We will see that on this intersection, with conditional
probability tending to one,
\[
                 \log|S(L)|>\sqrt{T/2}-O(\log T).
\]
The earlier large value persists even in the sum at the
prescribed upper limit. We first state the comparison that
explains this effect.

\subsection{The central law}

Let \(\sX(u)=S(uL)\), \(0\le u\le1\). We use the observations
\[
 \Psi_{\rm e}(z)=|z(1)|,\qquad
 \Psi_{\rm m}(z)=\|z\|_\infty=\sup_{0\le u\le1}|z(u)|.
\]
Write \(\Psi\) for either one and \(Z_\Psi=\log\Psi(\sX)\).
The terminal value is nonzero almost surely, as is seen by
conditioning on all but one prime in \((X/2,X]\). A Brownian
motion \(W\) in this paper has variance \(t/2\) at time \(t\)
unless specified otherwise. Set \(N_t=\sup_{0\le s\le t} W_s\).

\begin{thm}\label{thm:brown}
There is a coupling of \(f\) and \(W\) on which, for every
\(D>0\) and \(T\ge2\),
\begin{equation}\label{eq:path}
 \PP\left(\left|\log |P_L(0)|-W_T\right|
       +\sum_{\Psi}|Z_\Psi-N_T|>C_D\log(2+T)\right)
             \ll_D (2+T)^{-D}.
\end{equation}
In particular
\begin{equation}\label{eq:half}
 \frac{(\log |P_L(0)|,Z_{\rm e},Z_{\rm m})}{\sqrt{T/2}}
   \ \toLaw\
   \big(B_1,\sup_{s\le1}B_s,\sup_{s\le1}B_s\big)
\end{equation}
for a standard Brownian motion \(B\). Both last coordinates
have the law of the absolute value of a standard normal.
At finitely many times \(tT\), \(0<t\le1\), the same convergence
holds jointly with \(1\) replaced by \(t\) on the right, using
the same scaling and the same \(B\).

For the running maximum, on this coupling, almost surely as
\(T\to\infty\),
\begin{equation}\label{eq:uniformpath}
 \sup_{0\le s\le T}\left|
 \log\sup_{0\le v\le e^s}|S(v)|-N_s\right|=O(\log(2+T)).
\end{equation}
\end{thm}

The bound for a single endpoint in \eqref{eq:path} is in
probability at each prescribed cutoff. We use monotonicity only
for \eqref{eq:uniformpath}. The latter gives, for instance, the
law of the iterated logarithm
\begin{equation}\label{eq:lil}
 \limsup_{X\to\infty}
       \frac{\log|S(\log X)|}{\sqrt{T\log\log T}}=1
                  \qquad\text{almost surely},
\end{equation}
already proved by Hardy \cite[Theorems 1 and 2]{Hardy}. Indeed
the running maximum has this limsup by the Brownian law, and
taking the running maximum preserves a positive limsup against
an eventually increasing, unbounded scale.

\subsection{Pseudomoments and precise probabilities}

Use the convention
\begin{equation}\label{eq:pseudo}
 \mathcal M_q(X)=\lim_{U\to\infty}\frac1U
   \int_0^U\left|\sum_{n\le X}n^{-1/2-it}\right|^{2q}dt
                       =\EE|S(L)|^{2q}.
\end{equation}
The equality follows by equidistribution of the prime phases
at fixed \(X\), since the logarithms of distinct primes are
rationally independent. At \(q=0\) take the integrand to be one.
The sum in \eqref{eq:pseudo} is a Dirichlet polynomial. No
estimate for the length of averaging needed as \(X\) grows
is asserted.

Write \(\Phi\) for the standard normal distribution function and
\(\phibar=1-\Phi\). In the next two theorems \(Q>0\) is arbitrary
and fixed.

\begin{thm}\label{thm:mom}
There are positive continuous functions \(C_\Psi\) on
\([0,\infty)\), with \(C_\Psi(0)=2\), such that uniformly for
\(0\le q\le Q\),
\begin{equation}\label{eq:mom}
 \EE \Psi(\sX)^{2q}
       =\big(C_\Psi(q)+o(1)\big)L^{q^2}\Phi(q\sqrt{2T}).
\end{equation}
As \(q\downarrow0\),
\(C_\Psi(q)=2+O(q\log(2+1/q))\). For \(q>0\),
\begin{align}
 A(q)&=\prod_p\left[(1-1/p)^{q^2}
                   \EE |1-f(p)/\sqrt p|^{-2q}\right],
                     \label{eq:arithmetic}\\
 C_\Psi(q)&=A(q)\,e^{\gn q^2}\EE\Psi(F_q)^{2q}.
                     \label{eq:constant}
\end{align}
Here \(\gn\) is Euler's constant and \(F_q\) is the continuous
process in \eqref{eq:Fq} below.
\end{thm}

At a fixed \(q>0\), \(\Phi(q\sqrt{2T})\to1\), so
\(C_{\rm e}(q)\) is the leading coefficient of the pseudomoment.
In contrast, if \(q=h/\sqrt{2T}\) with \(h\) fixed and
nonnegative, the answer tends to \(2e^{h^2/2}\Phi(h)\).
In particular the value at zero is one. The two orders of
taking limits in \(L^{-q^2}\mathcal M_q(X)\) give different
answers.

\begin{thm}\label{thm:tails}
Uniformly for \(0\le s\le Q T\),
\begin{equation}\label{eq:tail}
   \PP(Z_\Psi>s)=\big(C_\Psi(s/T)+o(1)\big)
                                      \phibar(s\sqrt{2/T}).
\end{equation}
In particular for \(c\) in any compact subset of \((0,\infty)\),
\begin{equation}\label{eq:prec}
   \PP(\Psi(\sX)>L^c)
     \sim \frac{C_\Psi(c)}{2c\sqrt{\pi T}}L^{-c^2}.
\end{equation}
\end{thm}

For instance, \(\EE |S(L)|^2\sim L\) gives \(C_{\rm e}(1)=1\)
and the probability of exceeding \(L\) in modulus is asymptotic
to \(1/(2L\sqrt{\pi T})\). The fourth moment yields
\(C_{\rm e}(2)=1/\pi^2\). We check these constants in
Section~\ref{sec:dickman}.

\subsection{Two meanings of the geometric factor}

Let \(\bW\) be circular complex Gaussian white noise with
control \(dt/t\) on \((0,1]\). Thus for square integrable
\(g,h\) the covariance of the integrals is
\(\int_0^1g\bar h\,dt/t\) and the expectation of the product
without conjugation is zero. Put \(h_z(t)=e^{-zt}-1\) and
\begin{align}
 G_q(z)&=\exp\left(\int_0^1 h_z(t)\dd\bW(t)
                       +q\int_0^1 h_z(t)\frac{dt}t\right),
                                      \label{eq:Gq}\\
 F_q(u)&=\lim_{R\to\infty}\frac1{2\pi}
          \int_{-R}^R e^{(1+i\tau)u}
                 \frac{G_q(1+i\tau)}{1+i\tau}\dd\tau,
               \qquad 0\le u\le1.       \label{eq:Fq}
\end{align}
The limit is in mean \(2q\)-th power of the uniform norm.
One can use this single Gaussian construction for moments and
for the shape of the preceding sums.

\begin{thm}\label{thm:profile}
For \(c_X\to c>0\), condition on \(|S(L)|>L^{c_X}\). Then
\begin{equation}\label{eq:conditional}
 \left(\frac{\sX}{S(L)},\frac{|S(L)|}{L^{c_X}}\right)
   \ \toLaw\ \left(\frac{F_c}{F_c(1)},R_c\right).
\end{equation}
The law of \(F_c\) on the right is biased by
\(|F_c(1)|^{2c}/\EE |F_c(1)|^{2c}\). Independently
\(\PP(R_c>r)=r^{-2c}\) for \(r\ge1\). The paths in
\eqref{eq:conditional} have the uniform norm.
\end{thm}

Convergence of step paths to continuous paths in this norm
is understood along each sequence of cutoffs tending to infinity.
At each cutoff the functions belong to the span of finitely
many fixed steps. The closed span of these functions over the
sequence and of the continuous functions is separable.

Here is a second interpretation of the factor multiplying
\(A(q)\) for the endpoint. For \(m\ge n\) let \(U\) have Haar
law on the group \(\mathrm U(m)\) and write
\[
 \det(1-wU)=\sum_{j=0}^m a_j w^j,\qquad
 Z_{m,n}(w)=\sum_{j=0}^n a_j w^j .
\]
For \(q>0\) set
\[
             \gamma(q,\infty)=e^{\gn q^2}\EE |F_q(1)|^{2q}.
\]

\begin{thm}\label{thm:matrix}
There is a positive continuous extension \(\gamma(q,\lambda)\)
to \(q>0\), \(1\le\lambda\le\infty\), given in
Section~\ref{sec:toeplitz}. As \(n\to\infty\), uniformly in
\(m\ge n\) and in \(q\) on compact subsets of \((0,\infty)\),
\begin{align}
 \EE|Z_{m,n}(1)|^{2q}
       &=\big(\gamma(q,m/n)+o(1)\big)n^{q^2},\label{eq:umom}\\
 \PP\big(|Z_{m,n}(1)|>n^q\big)
       &\sim\frac{\gamma(q,m/n)}{2q\sqrt{\pi\log n}}n^{-q^2}.
                                                  \label{eq:utail}
\end{align}
In particular \(C_{\rm e}(q)=A(q)\gamma(q,\infty)\).
\end{thm}

For \(q=k\) a positive integer and \(m\ge kn\), the moment
in \eqref{eq:umom} is exactly the number of nonnegative
integral \(k\times k\) matrices with all row and column sums
at most \(n\) \cite[(32)--(34), at \(z=1\)]{CG}. Thus
\(\gamma(k,\infty)\) is the volume of the corresponding
polytope at threshold one. More generally, let \(G_*(x)\)
be the greatest sum of entries along a path from the top left
to the bottom right of \(x\), stepping right or down.
Then \(\gamma(k,\lambda)\) is the volume with the additional
constraint \(G_*(x)\le\lambda\). Indeed, expand the moment
and apply \cite[Proposition 4.1, (4.1)]{GMagic} at each pair
of margin lists, allowing zero rows and columns. The signs
cancel for equal total degree. Permuting either list preserves
the count by symmetry of the Schur functions in that proof.
Since the entries are nonnegative, the longest chain there can
be extended to a full path. The count divided by \(n^{k^2}\)
converges to this volume by Riemann sums, since the boundary
lies in a finite union of hyperplanes.

For example, for \(\lambda\ge1\),
\[
             \gamma(2,\lambda)=\frac16-\frac{(2-\lambda)_+^4}{12}.
\]
Given diagonal entries \(x,y\), each off-diagonal entry
ranges from zero to \(1-\max(x,y)\) subject to the further
upper bound \(\lambda-x-y\). The unrestricted integral of
\((1-\max(x,y))^2\) is \(1/6\). For \(1\le\lambda<2\) a
loss requires \(x,y>\lambda-1\). Subtracting \(\lambda-1\)
from both diagonal entries and dividing all four entries by
\(2-\lambda\) reduces the lost volume to the case \(\lambda=1\),
when the retained volume is the integral of
\((1-x-y)_+^2\), or \(1/12\).

At \(\lambda=1\) one has the Keating--Snaith constant
\begin{equation}\label{eq:KS}
 \gamma(q,1)=\frac{G(1+q)^2}{G(1+2q)}
\end{equation}
with Barnes' \(G\)-function \cite{KS}, see also
\cite[Section 7.5, pp.~61--62]{FMN}.
As \(q\downarrow0\) this tends to one, whereas
\(\gamma(q,\infty)\) tends to two. The uniformity in
Theorem~\ref{thm:matrix} keeps \(q\) away from zero.

\subsection{When the order grows with the length}

The fixed-order formula for \(\mathcal M_q(X)\) eventually
loses relative precision. To see the first change, take
\(q=(L/\log L)^{1/3}\). We will show that
\begin{equation}\label{eq:firstexample}
           \frac{\mathcal M_q(X)}{A(q)\gamma(q,\infty)L^{q^2}}
                       \longrightarrow e^{2/3}.
\end{equation}
We give a formula that includes this transition and a second one
at orders close to \((L/\log L)^{1/2}\).

For \(\rho>0\) put \(z_p=f(p)p^{-(1+\rho)/2}\) and write
\(\et_{q,\rho}^{p}\) for the expectation at \(p\) with density
proportional to \(|1-z_p|^{-2q}\). Define
\begin{align}
 B(q,\rho)&=\prod_p\EE|1-z_p|^{-2q},\qquad
 \mu(q,\rho)=-\frac1q\partial_\rho\log B(q,\rho),
                                                  \label{eq:sB}\\
 \tau(q,\rho)&=\frac{\rho^2}q\sum_p(\log p)^2
                  \et_{q,\rho}^{p}\Re\frac{z_p}{(1-z_p)^2}.
                                                  \label{eq:stau}
\end{align}
Here \(q>0\). The tilt of a single factor also makes sense at
\(\rho=0\). Denote by \(\Delta(q)\) the limit of
\(q/\rho-\mu(q,\rho)\) as \(\rho\downarrow0\), and set
\(\Delta(0)=0\).

\begin{thm}\label{thm:large}
Let \(q\to\infty\) through real values. Then
\begin{equation}\label{eq:largegamma}
 \gamma(q,\infty)\sim
       e^{-5/3}\sqrt{\frac q8}
             \left(\frac e q\right)^{q^2}
             \left(\frac{2}{\pi q}\right)^q.
\end{equation}
For \(x>0\) put \(M_j(x)=\int_x^\infty v^{j-1}e^{-v}\dd v\)
for integers \(j\ge0\), extending to \(x=0\) for \(j\ge1\).
Set
\begin{equation}\label{eq:Fxi}
    F(x)=\frac{M_4(x)}{2M_2(x)^2}
             -\frac{2M_3(x)^2}{3M_2(x)^3}.
\end{equation}
If \(q\log q\le C L\), for any fixed \(C>0\),
there is a unique \(\rho>0\) such that
\begin{equation}\label{eq:saddle}
                   L=\mu(q,\rho)+2/\rho .
\end{equation}
Write \(\xi=2\rho\log q\), \(\tau=\tau(q,\rho)\).
Then \(\xi\) is bounded in terms of \(C\),
\(\rho L/q=e^{-\xi}+o(1)\), \(\tau=M_2(\xi)+o(1)\), and
\begin{equation}\label{eq:sfinal}
   \mathcal M_q(X)\sim
    \sqrt{\frac{q\tau}8}
       \left(\frac{2}{\pi q\tau}\right)^q
               \exp\left(-4/\tau+F(\xi)+q\rho L\right) B(q,\rho).
\end{equation}
In particular if \(c=q\log q/L\) and \(x e^x=2c\), then
\begin{equation}\label{eq:transitionlog}
       q^{-2}\log\bM_q(X)=e^{-x}+M_0(x)+o(1).
\end{equation}
\end{thm}

The two products in \eqref{eq:arithmetic} and \eqref{eq:sB}
have different uses. The first removes the pole at zero for
each fixed \(q\). In the second one we keep the whole dependence
on the distance from the pole, including its effect on the
curvature \(\tau\). In \eqref{eq:sfinal} the exact curvature
is used inside the power \(q\). If \(q\log q=o(L)\) then
\(\xi\to0\), \(F(\xi)\to1/3\), \(\tau\to1\) and \(\rho\sim q/L\).

\begin{cor}\label{cor:transition}
We have \(\Delta(q)=2q\log q+O(q)\) as \(q\to\infty\).
Throughout \(q\to\infty\), \(q\log q=o(L)\),
\begin{align}
 \log\frac{\mathcal M_q(X)}{A(q)\gamma(q,\infty)L^{q^2}}
     &=(2+o(1))\frac{q^3\log q}{L}+o(1),             \label{eq:break1}\\
 \log\frac{\mathcal M_q(X)}
              {A(q)\gamma(q,\infty)(L+\Delta(q))^{q^2}}
     &=-(1+o(1))\frac{q^4\log^2 q}{L^2}+o(1).          \label{eq:break2}
\end{align}
In particular, for any \(Q_X\ge0\) with
\(Q_X^2\log(2+Q_X)=o(L)\), uniformly on \(0\le q\le Q_X\),
\begin{equation}\label{eq:allorders}
  \mathcal M_q(X)\sim
            C_{\rm e}(q)(L+\Delta(q))^{q^2}\Phi(q\sqrt{2T}).
\end{equation}
\end{cor}

Thus the unshifted ratio in \eqref{eq:break1} tends to
\(e^{2a}\) if \(q^3\log q/L\to a<\infty\). After shifting
the length, the ratio in \eqref{eq:break2} tends to \(e^{-a^2}\)
if \(q^2\log q/L\to a<\infty\). The two additive \(o(1)\)
terms in these logarithmic formulas allow an unspecified
relative error in the original moment. The growing-order
assertions concern the terminal Dirichlet polynomial.

\subsection{Reaching a fraction of the maximum}

Write \(N_q=\bM_q(X)^{1/(2q)}\) for \(q>0\). Its limit at
infinite order is the maximum on the prime torus,
\[
               M_X=\sum_{n\le X}n^{-1/2}=2\sqrt X+O(1).
\]
How large must \(q\) be to reach, for example, half of \(M_X\)?
This is the norm comparison problem of Brevig and Heap
\cite[Problem, p.~5]{BH}. Their argument gives
\(N_q\gg_\eps\sqrt X\) for \(q=X^\eps\) with any fixed
\(\eps>0\).

Let \(\dick\) be the Dickman function, one on \([0,1]\)
and given by \(u\dick'(u)=-\dick(u-1)\) for \(u>1\).
It decreases strictly to zero on \([1,\infty)\).
Define
\begin{equation}\label{eq:bessel}
    I_0(w)=\EE e^{w\Re f(2)},\qquad
    C_*=\int_0^\infty
        \frac{\log I_0(w)-w\one_{\{w\ge1\}}}{w^2}\dd w .
\end{equation}

\begin{thm}\label{thm:sup}
Uniformly for \(q\ge2\),
\begin{equation}\label{eq:sup}
          N_q/M_X=\dick(\log X/\log q)+o(1).
\end{equation}
For fixed \(0<\lambda<1\), let \(u>1\) satisfy
\(\dick(u)=\lambda\) and put \(b=\dick(u-1)/\dick(u)\).
The least \(q>0\) with \(N_q\ge\lambda M_X\) satisfies
\begin{equation}\label{eq:normthreshold}
               q_\lambda\sim
            \frac{\exp(-C_*-(2-\gn)/u)}{2b}\,X^{1/u}.
\end{equation}
Moreover,
\begin{equation}\label{eq:suptail}
 \log\PP\big(|S(L)|>\lambda M_X\big)
        \sim -\exp\big(-1-C_*-(2-\gn)/u\big)
                     \frac{X^{1/u}}{\log(X^{1/u})}.
\end{equation}
\end{thm}

In particular \(N_q\gg\sqrt X\) holds along a sequence
exactly when \(\liminf \log q/\log X>0\).
For half the maximum we have \(u=\sqrt e\) since
\(\dick(u)=1-\log u\) for \(1\le u\le2\). The threshold order
is a constant times \(X^{1/\sqrt e}\).
The correction involving \(2-\gn\) in both formulas comes
from the sharp cutoff with weight \(n^{-1/2}\).

The results between Theorems~\ref{thm:large} and \ref{thm:sup}
are given in Sections~\ref{sec:one}--\ref{sec:rates}.
For example, if \(q=L^a\) with fixed \(a>1\), then
\[
             N_q=X^{(a-1)/(2(a+1))+o(1)} .
\]
We give a second term in \(\log N_q\) and determine
\(\log\PP(|S(L)|>X^\alpha)\) up to relative error \(o(1)\)
for every \(0<\alpha<1/2\). We also treat thresholds tending
to the maximum, down to an arbitrarily small positive
relative deficit. The equivalents for the larger levels
are for logarithms of probabilities, with a further
range of relative precision at the very top. Specifically,
for \(0<\delta=o(\sqrt{\pi(X)}/X)\),
Theorem~\ref{thm:sphere} gives the probability itself of
exceeding \((1-\delta)M_X\) up to a factor \(1+o(1)\).
Here \(\pi(X)\) counts the primes up to \(X\).

\section{Earlier results and the plan of the proofs}
\label{sec:route}

\subsection{Comparison with earlier work}

Conrey and Gamburd \cite[Theorem 2]{CG} gave the integer
pseudomoments with a remainder of order \(L^{k^2-1}\).
Bondarenko, Heap and Seip \cite[Theorem 1]{BHS} proved
the lower bound of order \(L^{q^2}\) for all \(q>0\) and
the matching upper bound for \(q>1/2\). Their norm index
is \(2q\) here. Gerspach \cite[Theorem 1 and Corollary 1]{Ger}
settled the order of magnitude for the remaining exponents.
For estimates on the constants and orders growing with \(X\),
see \cite[Theorem 1]{BBS} and \cite[Theorem 1]{BH}.
Brevig and Heap explicitly discuss existence of the limit
in \cite[(10), footnote 1]{BH}. Theorem~\ref{thm:mom}
gives this limit at every fixed real \(q>0\) and its behaviour
at zero. For growing \(q\), \cite[Theorem 1]{BH} estimates
\(\log(\mathcal M_q(X)/L^{q^2})\) by
\(-q^2\log q-q^2\log\log q+O(q^2)\), with a lower bound
up to \(c\sqrt{\log L}\) and an upper bound up to
\(C_1L/\log L\). With the same constant in \(O(q^2)\),
the upper estimate fails if one replaces \(C_1\) by a
sufficiently large constant \cite[p.~17]{BH}.
Theorem~\ref{thm:large} gives relative precision for
\(q\log q\le C L\), with \(C\) fixed. The dependence
of the coefficient in the logarithmic estimate on the
size of this range can be seen in \eqref{eq:transitionlog}.
The analogous sums with coefficients of powers of
zeta have other regimes, studied for instance in
\cite{Ger,GL,Ham}.

Aymone, Heap and Zhao \cite[Theorem 1 and the remark on p.~3]{AHZ}
gave a Gaussian lower estimate at \(s\) of order \(\sqrt T\)
and a logarithmic asymptotic for the upper tail starting at
\(\sqrt T\log T\) and extending far beyond \(T\). The precise
probabilities here stop at \(Q T\). The factor two near the
centre distinguishes the law of the sum from the normal limit
for the logarithm of its complete Euler product. The almost sure
upper and lower bounds of Hardy \cite{Hardy} concern the same
weighted sum. With independent fair signs at the primes and
complete multiplicativity, the same weight gives a normal
limit for the logarithmic modulus after centring at \(T/2\)
and scaling by \(\sqrt T\) \cite[Theorem 1.1]{PoulyTilt}.

For Steinhaus variables, replacing \(1/\sqrt n\) by \(1/\sqrt X\)
changes the exponent of \(L\) in the moment of order \(2q\)
from \(q^2\) to \((q-1)^2\) for fixed \(q>1\).
See Harper \cite{Har,Har2} for moment bounds and
\cite[Theorem 1.1]{PoulyHigh} for the leading constant in
the latter case. We use two ideas from Harper's work, separating
the large primes and estimating energy by integration of an Euler product.
The connection with critical multiplicative chaos also figures
in \cite{SWprime,GWshort,GW}. We need a lower bound with
arbitrarily high polynomial confidence in a suitably chosen
interval.

For the comparison with Haar measure, Diaconis and Gamburd
\cite[Theorem 2]{DG} supply the integer count used by
Conrey and Gamburd. Barhoumi-Andr\'eani
\cite[Theorem 4.13]{BA} treated integral orders at a fixed
proportion of the size, with normalization \(m^{q^2}\).
Here we use \(n^{q^2}\), so the constant from that formula
at \(0<\rho=1/\lambda<1\) is
\(\rho^{q^2}\gamma(q,\lambda)\).
For single secular coefficients and holomorphic multiplicative
chaos see Najnudel, Paquette and Simm \cite{NPS}.
When \(m=n\) both assertions of Theorem~\ref{thm:matrix} are
known. In particular \eqref{eq:utail} then agrees with
\cite[Theorem 7.24, \(x=2q\)]{FMN}, and much larger deviations
of the full determinant are studied in \cite[Theorem A]{MN}.
Our use of the Fredholm determinant of Borodin and Okounkov
\cite{BO,BWi} is to retain the finite size effect for the
\emph{truncated} polynomial at real moment orders and in a
local calculation of probabilities.

\subsection{A route from the variance to the half-normal law}

Put \(b_j=e^j\), \(0\le j\le n_0=\lfloor\log(L/2)\rfloor\), and
\begin{equation}\label{eq:M}
 Z_j=\log |P_{b_j}(0)|,\qquad
 M=\max(0,Z_0,\ldots,Z_{n_0}),\qquad
 B_q=1+\min(T,q^{-2}),
\end{equation}
where \(B_0=1+T\). The \(Z_j\) here have integer indices,
distinct from the two subscripts \({\rm e},{\rm m}\) for
the sums. Our main comparison is
\begin{equation}\label{eq:work}
 \EE \exp(2qM+a|Z_\Psi-M|)
                 \ll_Q B_q^C e^{q^2T}\qquad (0\le q\le Q)
\end{equation}
for some \(a=a(Q)>0\). Throughout, exponents denoted by \(C\)
in upper bounds may increase and may depend on fixed parameters
such as \(Q\).

Here is the calculation behind the less direct side of
\eqref{eq:work}. Given the primes up to \(\sqrt X\), the part
of \(S(L)\) with a larger prime factor is
\[
      \sum_{\sqrt X<p\le X}\frac{f(p)}{\sqrt p}S(L-\log p).
\]
Its conditional variance is close to
\(\int_0^{L/2}|S(v)|^2\,dv/(L-v)\).
Thus an interval of earlier large values can prevent the final
sum from being small. To obtain enough energy, use Plancherel
for the sums with prime factors at most \(\sqrt X\).
At frequency \(t\asymp 1/b_j\), the squared product from
primes up to \(\exp b_j\) is roughly \(\exp(2Z_j)\).
The squared product from the remaining primes has mean of
order \(L/b_j\), at damping \(1/L\). The integration length
\(1/b_j\), the squared Perron kernel of order \(b_j^2\) and
the factor \(1/L\) in the variance cancel this last cost.
A lower estimate at the level of the mean would be too strong
in the critical regime. A loss polynomial in \(1+\log(L/b_j)\)
is affordable even under the weight \(e^{2qM}\), since
\begin{equation}\label{eq:budget}
 \sum_{j=0}^{n_0}(1+T-j)^d \EE e^{2qZ_j}
 \ll_{Q,d} e^{q^2T} B_q^{d+1}\qquad(d\ge0).
\end{equation}
Indeed, \(\EE e^{2qZ_j}\asymp_Q e^{q^2j}\) by the local
expansion below, and the sum is geometric with a polynomial
weight. Section~\ref{sec:lower} implements the calculation with
damping allowed to depend on the desired lower threshold.

For the upper bound we integrate the product itself.
The variation in the upper limit of summation requires a
maximal estimate on each frequency interval. Section~\ref{sec:upper}
proves this by revealing the primes one at a time.
Section~\ref{sec:brownian} then couples \(M\) to \(N_T\).
The dependence on \(B_q\) in \eqref{eq:work} will give the
right constant even for orders going to zero extremely slowly.

\subsection{What detects the constant at positive orders}

At \(q>0\) bounded away from zero, the geometric decay in
\eqref{eq:budget} localizes the integral near frequencies of
order \(1/L\). Changing the law by \(|P_L(0)|^{2q}\)
and dividing the sum by the same product to power one
cancels the cost of the new density in the \(2q\)-th moment.
The local ratios of products give \eqref{eq:Gq}. For precise
probabilities we keep the logarithm of an earlier product
separate. It has a Gaussian density approximation on the
scale of a bounded displacement, whereas the rest of the
integral retains the dependence on the cutoff.
Sections~\ref{sec:profile}--\ref{sec:dickman} complete the
proofs for the multiplicative function at bounded orders.

For matrices, the traces of different powers need not
be independent. We instead compare squared norms of analytic
expressions to Gaussian norms. This gives bounds for the
tails of the frequency integral. A limiting determinant
then determines the law on bounded intervals. For the
probability calculation the norms have to be localized
to a unit interval in a real logarithm. A contour shift in
the two Hankel operators leaves a correction of bounded rank.
This is the step that preserves the factor \(1/\sqrt{\log n}\)
in the error estimates.

\subsection{The geometric factor at high orders}

Sections~\ref{sec:frame}--\ref{sec:shift} concern the range
of Theorem~\ref{thm:large}. For this part one can pass directly from
Section~\ref{sec:dickman} to Section~\ref{sec:frame}.
Canfield and McKay \cite[Theorem 2]{CMc} found the asymptotic
volume for matrices with all margins \emph{equal} to one.
The volume with inequalities on both families of margins is
discussed as a separate problem in \cite[Section 4.2, before
Lemma 12]{BH}. We evaluate it by adding independent exponential
slack variables. The use of a density at its mean and of
cubic and quartic corrections follows the approach of Barvinok
and Hartigan \cite[Theorem 3.1]{BHa}, \cite[Theorem 1]{BHe}.
Barvinok and Rudelson \cite[Section 4]{BRu} use the geometric
Brascamp--Lieb inequality to bound the absolute Fourier integral
for volumes. Here a Gaussian mixture and a second copy of this
integral also control its mass outside a small region.

For the arithmetic problem we follow Brevig and Heap in using
Weissler's inequality to compare a real order to two adjacent
integer orders. Applying the dilation only at large primes
preserves the small prime factors. A second interpolation,
in an interval of width \(O(1/q)\), recovers the desired
relative precision. The directions orthogonal to the common
frequency have total dimension \(2k-1\) at moment order \(2k\).
In these directions even a small change of curvature can
affect the equivalent. We compute this change by translating
the small prime product to the mean of the frequencies.

\subsection{Which primes determine the largest values?}

Section~\ref{sec:one} onwards can be read directly after
Section~\ref{sec:results}, using the product formulas of
Section~\ref{sec:arith} and, for the first two probability
ranges, \eqref{eq:transitionlog}. The question changes
when \(q\log q/L\to\infty\). For \(\log q=o(L)\) the norm
can be estimated using an Euler product evaluated further
to the right. To test its accuracy we impose the cutoff
on just one of the \(2k\) factors in an integer moment,
then apply duality. This gives a logarithmic error estimate
in Section~\ref{sec:interior}. The Bessel integral there
also occurs in the study of large values of zeta inside
the strip by Lamzouri \cite[(1.5)]{Lam}.

For \(q\) a fixed power of \(X\) the proportion of the norm
left after discarding all prime factors above \(q\) is
controlled by smooth numbers. To compute the first
correction we need both the weight in the smooth count
and the interaction with primes close to \(q\).
The constant \(C_*+\log 2\) is the constant \(C\)
in Granville and Soundararajan \cite[p.~1]{GS} for extreme
values on the line \(\Re s=1\). Their subtraction in
\eqref{eq:bessel} starts at two. In Section~\ref{sec:dicknorm}
this constant occurs together with the logarithmic slope
of the Dickman function. At orders comparable with \(X\)
we retain the individual coefficients of the primes near
\(X\) in Section~\ref{sec:edge}. For relative precision
near the maximum, Section~\ref{sec:sphere} introduces
an additional phase and uses the geometric inequality
of Section~\ref{sec:frame} a second time.
Section~\ref{sec:rates} passes from norms to upper tails in all these ranges.

\section{An upper estimate for all cutoffs}\label{sec:upper}

\subsection{Local factors}

Write \(t_p=\log p/L\). Use the branch of each logarithm
given by its power series, and set
\[
  \ell_p(s)=\sum_{d\ge1}\frac{f(p)^d}{d p^{d(1/2+s)}} .
\]
For \(b\ge1\) and \(0\le q\le Q\) write \(\qt_{b,q}\) for the law
of density \(|P_b(0)|^{2q}/\EE |P_b(0)|^{2q}\), with expectation
\(\et_{b,q}\). The primes stay independent. The identity
\begin{equation}\label{eq:mertens}
 \log\EE |1-f(p)/\sqrt p|^{-2q}=q^2/p+O_Q(p^{-2})
\end{equation}
holds also with two derivatives in \(q\), by the two absolutely
convergent binomial series and angular integration. Thus
\begin{equation}\label{eq:Pnorm}
 \EE |P_b(0)|^{2q}=(A(q)e^{\gn q^2}+o_Q(1))b^{q^2}
                      \qquad(b\to\infty)
\end{equation}
by Mertens' product theorem. In particular \(A(q)\) is positive
and continuous. Under \(\qt_{b,q}\), for \(\log p\le b\),
\begin{equation}\label{eq:localmean}
 \et_{b,q}f(p)=q/\sqrt p+O_Q(p^{-3/2}),\qquad
 \et_{b,q}f(p)^d=O_Q(p^{-1})\quad(d\ge2).
\end{equation}
For the latter bound, subtract the constant and the linear
terms of the density. Throughout we use
\(\sum_{\log p\le b}(\log p)^j/p\ll_j b^j\) for \(j>0\),
by partial summation.

We record two consequences for changes of the argument of a
short product. For fixed \(C_0\) put \(R_b(z)=P_b(z/b)/P_b(0)\).
Uniformly for \(b\ge1\),
\begin{align}
 \et_{b,q}\exp\left(h\sup_{\Re z\ge0,\ |z|\le C_0}
           |(\log R_b)'(z)|\right)&\ll_{h,C_0,Q}1,\label{eq:ratio}\\
 \et_{b,q}\sup_{1\le w\le2}|R_b(D+iw)|^{-h}
                               &\ll_{h,Q}(1+D)^C \quad(D\ge0)
                                                   \label{eq:lowratio}
\end{align}
for every \(h>0\). To see \eqref{eq:ratio}, enlarge the region
by a fixed distance less than \(1/8\). For \(\log p\le b\)
the factors \(p^{-z/b}\) on this enlargement have modulus
at most \(e^{1/8}\), so all denominators stay separated from
zero. The derivative is a sum
of independent variables bounded by \(C(\log p/b)p^{-1/2}\)
with means \(O_Q((\log p/b)/p)\) in modulus. The sum of
the squared bounds and the sum of the mean bounds are \(O_Q(1)\).
The exponential estimate for bounded centred summands gives all
fixed exponential moments of the modulus. The mean-value
inequality on discs of fixed radius inside the enlargement
then bounds the supremum by a constant times an integral,
and Jensen gives the claim. The same derivative bound holds on
any translate of this region to the right.
For \(\log R_b(D)\), replace \(\log p/b\) in the two bounds by
\(\min(1,D\log p/b)\), using
\(1-e^{-dx}\le d\min(1,x)\). The resulting sums are
\(O_Q(1+\log(1+D))\), splitting at \(b/(1+D)\).
This proves \eqref{eq:lowratio} by integrating the derivative
along the vertical segment. In particular on a disc of radius
\(\delta\le1\) in the right half-plane about zero,
\(\sup|R_b-1|\) is \(O(\delta)\) in every fixed positive
moment norm under \(\qt_{b,q}\).

\subsection{A maximal estimate for a frequency interval}

For \(1\le V\le L\), let \(b=L/V\), \(I\subset[\tau_0,\tau_0+V]\)
and let \(a\) be deterministic and measurable, supported on
\(I\), with \(|a|\le1/V\). Set
\[
 J(u)=\int_I e^{iu\tau}a(\tau)
       \frac{P_L((1+i\tau)/L)}{P_b((1+i\tau)/L)}\dd\tau.
\]
We write \(\|\cdot\|\) for the supremum norm over \(0\le u\le1\)
unless otherwise indicated.

\begin{lem}\label{lem:J}
For every fixed \(Q>0\), uniformly for \(0<r\le Q\),
\begin{equation}\label{eq:J}
        \EE\|J\|^{2r}\ll_Q
           (1+\log V)^C V^{r(r-1)_+}.
\end{equation}
In particular the bound holds conditionally for a weight
determined by the primes with \(\log p\le b\).
\end{lem}

\begin{proof}
Reveal the primes with \(b<\log p\le L\) in increasing order.
Let \(B_k(u)\) be the integral with \(\tau\) replaced in the
modulation by \(\tau-\tau_0\) and with only the first \(k\)
of these primes in the product. For fixed \(u\) this is a
complex martingale starting at a point of modulus at most one.
The increment at the next prime is
\[
       \sum_{d\ge1} f(p)^d p^{-d/2} e^{-dt_p(1+i\tau_0)}
                         B_k(u-dt_p).
\]
The sum of the moduli is a predictable bound \(c_p(u)\)
on its size. By Cauchy--Schwarz,
\[
 c_p(u)^2\ll \frac1p\sum_{d\ge1}
                         2^{-(d-1)/2}|B_k(u-dt_p)|^2 .
\]
Group these primes by \(m\le\log p<2m\), \(m=2^j b\), and
stop both \(B_k(v)\) and \(B'_k(v)/V\) at the end of the
block in question. Denote the two stopped martingales by
\(B_{i,k}(v)\), \(i=0,1\), keeping them constant to the
terminal index \(N\). Put
\[
 A_m=\frac Lm\sum_{i=0}^1\int_\R\max_k|B_{i,k}(v)|^2\dd v,
 \qquad D_m=\frac Lm\sum_{i=0}^1\int_\R|B_{i,N}(v)|^2\dd v .
\]
Then simultaneously for every \(u\),
\begin{equation}\label{eq:Qvar}
              \sum_p c_p(u)^2\ll\sum_m A_m .
\end{equation}
Indeed, for fixed \(d\), restricting \(u-dt_p\) to a cell of
length \(1/V\) restricts \(\log p\) to an interval of length
at most \(b\). The sum of \(1/p\) in the block and the cell is
\(O(b/m)\), by subdividing into intervals of length one and
using \(\pi(y)\ll y/\log y\). For any differentiable \(g\) on
a cell \(E\),
\[
 \sup_E|g|^2\ll V\int_E(|g|^2+|g'/V|^2)\dd v.
\]
Apply this to \(B_k\), bring the maximum over \(k\) inside
the integral, then sum over cells, \(d\) and blocks. This gives
\eqref{eq:Qvar}, since \(Vb=L\).

To estimate \(A_m\), we recall the following weighted maximal
inequality of Fefferman--Stein type \cite{FS}. Write \(\EE_k\)
for conditional expectation at step \(k\), and
\(H^*=\max_k\EE_k H\) for \(H\ge0\). For a martingale \(B_k\),
\begin{equation}\label{eq:weighted}
          \EE H\max_k|B_k|^2\le4\EE H^*|B_N|^2.
\end{equation}
Here is a short proof. Set \(f_0=|B_N|\). If \(a_0\) and
\(a_1\) are the consecutive running maxima at steps \(k-1,k\)
(starting with zero), then on \(a_1>a_0\) we have
\(a_1=|B_k|\le\EE_k f_0\). Consequently
\[
 \EE H(a_1^2-a_0^2)
  \le 2\EE(\EE_k H)(a_1-a_0)(2f_0-a_1)
  \le \EE H^*\big((2f_0-a_0)_+^2-(2f_0-a_1)_+^2\big).
\]
For the last inequality expand the squares when \(a_1\le2f_0\)
and use the sign of \(2f_0-a_1\) otherwise. Sum over \(k\).
By duality, integration of \eqref{eq:weighted} and Doob's
inequality at the conjugate exponent give
\(\|A_m\|_r\le4r\|D_m\|_r\) for \(r>1\), with
\(\|\cdot\|_r\) here the probability \(L^r\) norm.
At \(r=1\) take \(H=1\).

By Plancherel, \(D_m\) is bounded by an absolute constant
times \(b/m\) times the average over the full interval of
length \(V\) of the terminal product modulus squared. The
derivative contributes a multiplier of modulus at most one.
By \eqref{eq:mertens} with the radii decreased by
\(e^{-t_p}\), the \(2r\)-th moment of that product is
\(O_Q((m/b)^{r^2})\). Minkowski thus gives
\[
                  \|A_m\|_r\ll_Q(m/b)^{r-1}
                           \qquad(1\le r\le Q).
\]

Finally, for each fixed \(u\), the exponential supermartingale
for the real and imaginary components gives
\[
 \PP\big(|B_N(u)-B_0(u)|>s,\ \sum c_p(u)^2\le t\big)
                                   \le4e^{-s^2/(4t)}.
\]
We may suppose \(V\ge2\), as otherwise integration of absolute
values suffices. For arbitrary fixed \(D>0\), the sum of the
\(A_m\) is at most \(V^{D+2}\) off an event of probability
\(O_D(V^{-D})\). The derivative of the demodulated terminal
integral is bounded by \(V\) times the average modulus of the
long product. This bound has second moment \(O(V^3)\).
Take a grid of mesh \(V^{-K}\) on \([0,1]\), \(K\) large in
terms of \(D\). The interpolation error is at most one with
the same exception probability. Split \(1+\sum A_m\) into
dyadic ranges \([t,2t]\). Apply the exponential estimate
using \eqref{eq:Qvar} on the grid, with
\(s=C_{D,K}\sqrt{t\log(2V)}\). Summing gives
\[
              \|J\|^2\ll_D \log(2V)(1+\textstyle\sum A_m)
\]
off another such exception. The trivial bound by the average
modulus has all fixed moments bounded by powers of \(V\), so
Cauchy--Schwarz absorbs the exceptions for \(D\) large. The
estimates for \(A_m\) and the \(O(1+\log V)\) blocks give
\eqref{eq:J} for \(r\ge1\). Jensen at \(r=1\) gives the rest.
\end{proof}

\subsection{Inversion and the cost of the high frequencies}

Take a nonnegative smooth \(\rho\) of integral one supported in
\((0,1)\). Extend \(S(v)\) by zero for \(v<0\), put \(h=L^{-K}\)
and write
\[
  \sX^h(u)=\int_0^1 S(uL-hv)\rho(v)\dd v,\qquad
  \wh\rho(z)=\int_0^1 e^{-izv}\rho(v)\dd v.
\]
For \(K\) large in terms of \(Q\),
\begin{equation}\label{eq:smoothcost}
           \EE\|\sX-\sX^h\|^{2r}\ll_Q1\qquad (0<r\le Q).
\end{equation}
To verify this, choose an integer \(k\ge\max(3,Q)\).
By orthogonality after taking the \(k\)-th power,
\[
 \left\|\sum a_n f(n)\right\|_{2k}^2\le
                        \sum \tau_k(n)|a_n|^2
\]
for finite sums, where \(\tau_k\) counts ordered factorizations.
Use Cauchy over tuples of the same product and
\(\tau_k(ab)\le\tau_k(a)\tau_k(b)\), by splitting prime
multiplicities. Similarly \(\tau_k(n)^2\le\tau_{k^2}(n)\)
by realizing two multiplicity lists as the row and column
sums of a nonnegative integral matrix. As
\(\sum_{n\le x}\tau_l(n)\le x(1+\log x)^{l-1}\), on a
dyadic block \([m,2m)\), \(m\le X\), the \(2k\)-norm of the
weighted sum on a subinterval of at most \(\delta m\)
integers is \(O_k(\delta^{1/4}L^{C_k})\). Indeed its square
is at most
\[
 \frac1m(\delta m)^{1/2}\Big(\sum_{n<2m}\tau_{k^2}(n)\Big)^{1/2}.
\]
For the maximum
over all such subintervals the cost is
\(O_k(\delta^{1/4-1/(2k)}L^{C_k})\). Indeed, at dyadic
length \(2^{-j}m\) sum the \(2k\)-th moments over the
\(2^j\) aligned intervals. Use at most two such intervals
per scale, starting with lengths at most \(\delta m\) and
stopping at singletons.
For \(x=e^{uL}\) with \(hx\ge1\), the difference is
bounded by the corresponding maxima with \(\delta=O(h)\)
over \(O(L)\) blocks. For \(hx<1\) only a bounded number
of terms can change. This proves \eqref{eq:smoothcost}.

Since only integers at most \(X\) are used, Fourier inversion
on the line of real part \(1/L\) gives
\begin{equation}\label{eq:perron}
 \sX^h(u)=\int_\R e^{(1+i\tau)u}P_L((1+i\tau)/L)
     \frac{\wh\rho(-ih(1+i\tau)/L)}{2\pi(1+i\tau)}\dd\tau.
\end{equation}
Indeed, first use the absolutely convergent expansion over
integers with all prime factors at most \(X\). The smooth
convolution eliminates the convention at a jump of the
indicator of the positive half-line.

Split \(1\ll|\tau|\le L\) at \(L/b_j\). More precisely,
for \(j<n_0\) take \(L/b_{j+1}<|\tau|\le L/b_j\), and for
\(j=n_0\) take the whole central interval \(|\tau|\le L/b_{n_0}\).
Write \(U_j\) for the corresponding path in \eqref{eq:perron}.
Any further restriction of an interval is allowed. Set
\(V=L/b_j,\ D=T-j\). Conditional on the small primes,
the weight after removing \(e^u\) is bounded by
\[
       C V^{-1} e^{Z_j}\sup_{\Re z\ge0,\, |z|\le 3}|R_{b_j}(z)|.
\]
Divide by the last two factors and apply Lemma~\ref{lem:J}
to each half. By \eqref{eq:ratio} under the tilted law,
for \(0<p\le 2Q+2\), \(0\le q\le Q\),
\begin{equation}\label{eq:band}
 \EE e^{(2q-p)Z_j}\|U_j\|^p
 \ll_Q (1+D)^C \exp\big(q^2 j+g_0(p/2)D\big),
 \qquad g_0(r)=r(r-1)_+ .
\end{equation}

The tail \(|\tau|>L\) obeys \eqref{eq:band} with \(j=0\),
\(D=T\) and \(Z_j\) replaced by zero. To see the uniformity
even at small \(p\), split it into pieces
\(lL<|\tau|\le(l+1)L\), \(l\ge1\). Apply Lemma~\ref{lem:J}
at \(V=L\) with the bounded factor of the prime 2 included
in the weight. The extra multipliers have size
\(O(l^{-1}(1+hl)^{-2})\), of sum \(O_K(1+T)\).
Sum the norms by Minkowski for \(p\ge1\). For \(p<1\)
use the bound for \(p=1\) before taking the smaller power,
since \(g_0(p/2)=0\).

Two applications will be useful. First, for any compact
subset of \(0<q<\infty\), taking \(p=2q\) gives a saving
\(\min(q^2,q)D\) in the exponent relative to \(q^2T\).
For the restriction \(\mathcal S_{X,>R}^h\) to \(|\tau|>R\) this gives
\begin{equation}\label{eq:highcut}
    \EE\|\mathcal S_{X,>R}^h\|^{2q}\ll e^{q^2T} R^{-\delta}
               \qquad(2\le R\le L)
\end{equation}
for some \(\delta>0\) depending on the compact set.
We sum powers for \(2q\le1\) and use Minkowski otherwise.
For \(0<q\le1/2\), summing at most \(O(1+T)\) powers gives
also
\begin{equation}\label{eq:highsmall}
   \EE\|\mathcal S_{X,>R}^h\|^{2q}\ll (1+T)^C e^{q^2T}R^{-q^2}.
\end{equation}

Second, put \(p=2q+a\) with \(0<a\le1/4\) sufficiently
small depending on \(Q\). Use \(M\ge Z_j\) on the left of
\eqref{eq:band}, and \(M\ge0\) for the high tail and the
smoothing error. When \(p\le2\) there is no \(g_0\) cost.
For \(p>2\), \(q^2-g_0(p/2)\) is bounded below by a positive
constant, by the choice of \(a\). Hence
\begin{equation}\label{eq:upper}
     \EE e^{2qM}(\|\sX\|e^{-M})^{2q+a}
                       \ll_Q B_q^C e^{q^2T}.
\end{equation}
Indeed, to sum path norms to a power \(p>1\), one may
insert weights \((1+D)^{-2}\) in H\"older's inequality, losing
only a fixed power of \(1+D\) on each summand. For \(p\le1\)
sum the powers directly. Apply the geometric estimate in
\eqref{eq:budget}. Since \(\EE e^{2qM}\ll_Q B_q e^{q^2T}\),
\eqref{eq:upper} bounds the contribution from \(Z_\Psi\ge M\)
to \eqref{eq:work}.

\section{A lower estimate at a prescribed cutoff}\label{sec:lower}

\subsection{The conditional variance}

Given the primes up to \(\sqrt X\), the variable \(S(L)\)
is a translate of a sum of independent circular variables.
The sum of their squared radii is
\begin{equation}\label{eq:var}
 V_X^2=\sum_{\sqrt X<p\le X}\frac{|S(L-\log p)|^2}{p}.
\end{equation}
For all sufficiently large \(L\) we have \(V_X^2\gg1/L\) by
the primes in \((X/2,X]\). Write \(\EE_0,\PP_0\) in this
section for the conditional law.

For any disc of radius \(r\), the conditional probability of
hitting the disc is \(O(\min(1,r/V_X))\). In fact if one radius
is at least \(V_X/\sqrt6\), condition on all the other phases
and use the length of an arc. Otherwise project on the real
axis. A circle of radius \(d\) has projected characteristic
function \(J_0(dt)\), where the Bessel function satisfies
\(|J_0(x)|\le(1+c x^2)^{-1/4}\) for some \(c>0\). This follows
from the expansion at zero, strict inequality away from zero
and the \(O(|x|^{-1/2})\) bound at infinity. The last bound
also follows by excluding intervals of length \(|x|^{-1/2}\)
at the stationary points in the circular integral and
integrating by parts elsewhere. By concavity of
\(\log(1+c t^2 y)\) on \(0\le y\le V_X^2/6\), the product
is bounded in modulus by \((1+c t^2 V_X^2/6)^{-3/2}\).
Fourier inversion bounds the density by \(O(1/V_X)\).
Consequently
\begin{equation}\label{eq:disc}
    \EE_0 |S(L)|^{-a}\ll_a V_X^{-a},\qquad 0<a<1 .
\end{equation}
The maximum \(M\) in \eqref{eq:M} is measurable with respect
to the primes on which we conditioned.

We first replace the prime measure in \eqref{eq:var} by its
continuous approximation. For every fixed \(D>0\),
\begin{equation}\label{eq:error}
 \Delta=\left|V_X^2-\int_0^{L/2}\frac{|S(v)|^2}{L-v}\dd v\right|,
                     \qquad \EE\Delta\ll_D L^{-D}.
\end{equation}
Indeed, divide \([0,L/2]\) into intervals of length
\(\asymp L^{-K}\) with \(K\) large in terms of \(D\).
The prime number theorem with remainder
\(O(y\exp(-c\sqrt{\log y}))\) and partial summation give
a discrepancy \(O(\exp(-c'\sqrt L))\) on each interval for
the two measures. Each has mass \(O(L^{-K-1})\) there.
For the substitution of \(S\) at the left endpoint of a
cell \(I\), the mean square error anywhere in \(I\) is at most
\(\sum_{\log n\in\bar I}1/n\). Summing these bounds over the
cells gives \(O(L)\). The integrated mean square error for
either measure is thus \(O(L^{-K})\), while the integrated
mean square of the original sum is \(O(L)\). Cauchy--Schwarz,
and the discrepancy estimate for the step approximation,
prove \eqref{eq:error}.

For \(A>0\), write \(\sigma=A/L\) and put
\[
 H(A)=\frac{1}{2\pi L}\int_\R
      \frac{|P_{L/2}(\sigma+it)|^2}{\sigma^2+t^2}\dd t.
\]
If \(S_0(v)\) retains only integers with all prime factors
at most \(\sqrt X\), Plancherel for the Laplace transform
gives
\[
                H(A)=\frac1L\int_0^\infty
                               |S_0(v)|^2 e^{-2Av/L}\dd v.
\]
In particular \(H\) is decreasing. Up to \(v=L/2\),
\(S_0(v)=S(v)\), so
\begin{equation}\label{eq:past}
              V_X^2\ge H(A)-e^{-A/2}H(A/2)-\Delta .
\end{equation}
The freedom to increase \(A\) will allow control of the
subtraction at a cost polynomial in \(A\) in the main term.

\subsection{Negative moments on a moving interval}

We give the required uniform lower estimate. For
\(1\le b\le L/2,\ A\ge1\), put \(V=\max(1,L/(Ab))\) and
\begin{equation}\label{eq:mass}
 I_b(A)=\frac1V\int_1^2
  \left|\frac{P_{L/2}(\sigma+iw/b)}{P_b(\sigma+iw/b)}
                                      \right|^2\dd w.
\end{equation}

\begin{lem}\label{lem:inv}
For every fixed \(h>0\),
\begin{equation}\label{eq:inv}
              \EE I_b(A)^{-h}\ll_h(1+\log V)^{h/2}.
\end{equation}
\end{lem}

\begin{proof}
We detail the comparison so that the estimate applies also
when the lower prime cutoff and the interval move together.
For a real continuous function \(x\) on \([1,2]\) let
\[
                F(x)=\left(\int_1^2 e^{2x(w)}\dd w\right)^{-h}.
\]
The directional derivatives of orders \(j=1,2,3\) along \(v\)
are bounded by \(C_h F(x)\|v\|_\infty^j\).
In particular the Hessian is represented by a signed measure
on \([1,2]^2\) of total variation \(O_h(F(x))\).
Indeed if \(\nu\) is the measure proportional to \(e^{2x}\)
of mass one, the measure is
\(4h(h+1)F(x)\nu\otimes\nu-4hF(x)\nu_{\rm diag}\),
where the last measure is the pushforward under \(w\mapsto(w,w)\).

Replace the summands \(\Re\ell_p(\sigma+iw/b)\),
\(b<\log p\le L/2\), one at a time by the real parts of
\(g_p p^{-1/2-\sigma-iw/b}\), with independent circular complex
normals \(g_p\) of variance one. The means vanish and the
covariances differ by \(O(p^{-2})\) uniformly because different
degrees are orthogonal. Conditional on the sum \(x\) of all
other fields, the two expectations of \(F(x+v)\) differ by
\(O_h(p^{-3/2}F(x))\). This follows by Taylor expansion to
second order, using the Hessian bound and
\[
       \EE\|v\|_\infty^3 e^{2h\|v\|_\infty}\ll_h p^{-3/2}
\]
for both fields. Each conditional expectation is
\(\gg_h F(x)\) by the same norm bounds. Multiplication of
the ratios \(1+O_h(p^{-3/2})\) costs a constant.

The resulting Gaussian covariance between \(w,w'\) is
\begin{equation}\label{eq:kernel}
 \frac12\sum_{b<\log p\le L/2}
       \frac{e^{-2A\log p/L}\cos((w-w')\log p/b)}p
 =\frac12\min\left(\log V,\log\frac1{|w-w'|}\right)+O(1).
\end{equation}
To verify uniformity, first replace the exponential cutoff
by the sharp one at \(L/A\) in \(\log p\), with bounded
absolute cost by dyadic subdivision. The additional cutoff at
\(L/2\) changes the result by \(O(1)\). When \(V>1\), the
prime number theorem gives the integral of
\(\cos((w-w')v)/v\) from \(1\) to \(V\), with error \(O(1)\)
before the factor \(1/2\). In partial summation the frequency
in \(\log p\) is at most one, so the exponential remainder is
integrable uniformly. Split at \(1/|w-w'|\) and integrate by
parts on the remaining interval.

We use the comparison principle for Gaussian multiplicative
chaos \cite{Kah}. In the present form, if two continuous
centred Gaussian fields have covariances differing by \(O(1)\)
then the expectations of \(F\) are comparable. Indeed, along
the affine interpolation of the covariances the derivative
of the expectation is half the expected Hessian paired with
the covariance difference. Its absolute value is at most a
constant times the expectation. This calculation follows by
Gaussian integration by parts on finite grids. Pass to the
integrals by Riemann sums, using Jensen on each normalized
sum to bound every fixed negative moment by the corresponding
exponential moment at a single point, uniformly on the grid
for each fixed cutoff.

Take \(s=\log V\), and a centred stationary Gaussian field
\(X_s(w)\) with independent increments in \(s\) and covariance
\[
       \int_0^s(1-e^v|w-w'|)_+\dd v .
\]
It is obtained by integrating real white noise \(\dd y\dd v\)
over \(0\le v\le s,\ |y-w|\le e^{-v}/2\) with weight
\(e^{v/2}\), and has a continuous version by Gaussian increment
bounds. The covariance of \(X_s/\sqrt2\) differs from
\eqref{eq:kernel} by \(O(1)\).
For \(s\ge1\) we now apply \cite[Corollary 6]{DRSV}
in dimension one. In the notation of \cite[(11)]{DRSV}
the covariance kernel is \(k(x)=(1-|x|)_+\), positive
definite by the interval representation, equal to one at
zero, Lipschitz and compactly supported. The set \((1,2)\)
is bounded, open and nonempty. The conclusion is
\[
   \EE\left(\sqrt{s}\int_1^2
                     e^{\sqrt2 X_s(w)-s}\dd w\right)^{-h}
                                       \ll_h 1.
\]
For \(s\le1\) Jensen gives the bound without \(\sqrt s\).
Since \(V=e^s\), both comparisons prove \eqref{eq:inv}.
\end{proof}

\subsection{The choice of the earlier scale}

We claim that for \(0\le q\le Q,\ x\ge0\), and every fixed
\(h>0\),
\begin{equation}\label{eq:varlower}
 \EE e^{2qM}\one_{\{V_X^2<e^{2M-x}\}}
              \ll_{Q,h} e^{q^2T} B_q^C e^{-hx}.
\end{equation}
We prove this for \(L\) sufficiently large. To estimate \(H(A)\)
from below, retain \(1\le b_j t\le2\). Put \(b=b_j\),
\(V=\max(1,L/(Ab))\), and
\[
             U_b=\inf_{1\le w\le2}|R_b(Ab/L+iw)|.
\]
Here \(dt=dw/b\) and \((\sigma^2+t^2)^{-1}
\gg b^2/(1+(Ab/L)^2)\). The resulting factor in front of
\eqref{eq:mass} is at least a constant times
\(Vb/(L(1+(Ab/L)^2))\gg A^{-3}\) since \(Vb/L\ge1/A\)
and \(b\le L/2\). Thus
\begin{equation}\label{eq:retain}
           H(A)\gg A^{-3}e^{2Z_j} U_b^2 I_b(A).
\end{equation}
This holds simultaneously for every \(j\). On the event
where \(M=0\) one may take \(j=0\), since the single factor
at the prime 2 is bounded above and away from zero.
For any \(j\) realizing the maximum, bound the probability
of \(H(A)<3e^{2M-x}\) under its weight \(e^{2qZ_j}\)
using \eqref{eq:retain}, and drop the restriction on the
other \(Z_i\) after replacing \(M\). The two factors
\(U_b\) and \(I_b(A)\) are independent under \(\qt_{b,q}\),
and the latter keeps its original law. Hence, for any
fixed \(h_1>0\), by \eqref{eq:lowratio} and Lemma~\ref{lem:inv},
\[
  \EE e^{2qM}\one_{\{H(A)<3e^{2M-x}\}}
  \ll e^{-h_1 x}(1+A)^C
              \sum_j e^{q^2j}(1+T-j)^C
  \ll e^{-h_1x}(1+A)^C B_q^C e^{q^2T}.
\]

Next,
\begin{equation}\label{eq:H}
             \EE e^{(2q-2)M}H(1/2)\ll_Q B_q^C e^{q^2T}.
\end{equation}
For \(q\le1\) use the same intervals as in \eqref{eq:band}
with \(\tau=Lt\) and replace \(M\) by \(Z_j\) on each.
Conditional on the primes up to \(\exp b_j\), the longer
factor of the product has second moment \(O(L/b_j)\).
The measure \(\dd t/(L((1/(2L))^2+t^2))\) has mass
\(O(b_j/L)\) there. The small product is handled by
\eqref{eq:ratio} after taking out the weight \(e^{2qZ_j}\).
For \(|t|>1\) use \(M\ge0\) and the original second moment
\(O(L)\). Summing gives \eqref{eq:H}. For \(q>1\),
Minkowski and the full product moment give
\(\|H(1/2)\|_q\ll_Q e^{qT}\), since this integrating
measure has bounded mass. Apply H\"older with
\(\EE e^{2qM}\ll_Q B_q e^{q^2T}\).
In \eqref{eq:past} choose \(A=K(1+x)\), with \(K>2(h+1)\),
and \(h_1>h\). Monotonicity and \eqref{eq:H} bound the
weighted cost of \(e^{-A/2}H(A/2)>e^{2M-x}\) as required.

For \(x\le C_0 T\), the weighted cost of
\(\Delta>e^{2M-x}\) follows from \eqref{eq:error} with
arbitrarily large \(D\), by Cauchy--Schwarz and
\(\EE e^{4qM}\ll_Q (1+T)e^{4q^2 T}\).
For \(x>C_0T\) use \(V_X^2\gg1/L\) directly. The event in
\eqref{eq:varlower} requires \(2M>x-T-O(1)\).
A moment \(\EE e^{(2q+2h+2)M}\) and \eqref{eq:budget} with
the enlarged compact set suffice on taking \(C_0\) large in
terms of \(h,Q\). This proves \eqref{eq:varlower}.

Integrate \eqref{eq:varlower} and use \eqref{eq:disc}.
For \(0<a<1\) this gives
\[
     \EE e^{2qM}(e^M/|S(L)|)^a
                           \ll_{Q,a} B_q^C e^{q^2 T}.
\]
It implies the same bound for the running maximum in the
denominator. Together with \eqref{eq:upper} this proves
\eqref{eq:work}.

\section{Coupling the logarithms}\label{sec:brownian}

We construct the coupling on the whole time axis. For \(j\ge1\)
write \(\xi_j=Z_j-Z_{j-1}\), using the products at \(b_j=e^j\)
for all \(j\), without an upper cutoff. The \(\xi_j\) are
independent with mean zero. By the power series and Mertens'
theorem with error \(O(1/\log x)\) for the sum of prime
reciprocals up to \(x\),
\[
 \Var(\xi_j)=\tfrac12+O(e^{-j}).
\]
The sum of absolute third moments of the individual summands
is \(O(\exp(-e^{j-1}/2))\). Each \(\xi_j\) has all fixed
exponential moments of its modulus bounded uniformly in \(j\),
by centring and the sum of squared bounds.

Couple the blocks independently by quantiles to
\(\eta_j\sim\bN(0,1/2)\). For some \(c>0\),
\begin{equation}\label{eq:quant}
       \EE|\xi_j-\eta_j|\ll e^{-c j}.
\end{equation}
Indeed, by Berry--Esseen and the variance estimate the two
distribution functions differ by \(O(e^{-j})\). Integrate
the difference in modulus on \([-j,j]\) and use the exponential
moments outside. The integral is the mean distance in the
quantile coupling by Fubini applied to the two threshold
indicators. The construction can be made from the actual
blocks by adding independent uniforms at any atoms.
For every fixed \(h>0\), \eqref{eq:quant} and Cauchy--Schwarz
give
\[
 \EE\exp(h|\xi_j-\eta_j|)=1+O_h(e^{-c'j}).
\]
For example, bound \(e^{h|d|}-1\) by
\(C_h |d|^{1/2}e^{(h+1)|d|}\). This estimate still holds
when the block law is multiplied by \(e^{2q\xi_j}\) or
\(e^{2q\eta_j}\) and normalized, uniformly for \(0\le q\le Q\),
by the same argument with the additional factor inside
Cauchy--Schwarz. In particular
\[
       D_0=|Z_0|+\sum_{j\ge1}|\xi_j-\eta_j|
\]
has every fixed exponential moment bounded also under any
one of the normalized weights \(e^{2q Z_j}\) and
\(e^{2q\sum_{l\le j}\eta_l}\). Here \(Z_0\) is bounded
and independent of the later blocks.

Insert independent Brownian bridges between the partial
sums of the \(\eta_j\) to obtain \(W\). For any fixed \(h>0\),
\begin{equation}\label{eq:integer}
 \EE e^{2qM+h|M-N_T|}\ll_{Q,h} B_q e^{q^2T}.
\end{equation}
On \(M\ge N_T\), use the point \(j\) realizing \(M\)
and \(M-W_j\le D_0\), then sum with \eqref{eq:budget}.
For the extra candidate \(M=0\) simply use \(W_0=0\).
On \(N_T>M\), split \([0,T]\) at the integers up to
\(n_0\). The last interval has length at most two.
If \(N_T\) is attained in the interval starting at \(j\),
then \(N_T\le W_j+O_j\), \(N_T-M\le O_j+D_0\), where
\(O_j=\sup_{0\le t\le2}|W_{j+t}-W_j|\).
In the expectation use \(e^{2qM}\le e^{2q(W_j+O_j)}\).
Under the normalized weight \(e^{2qW_j}\) the oscillation
\(O_j\) has its original Gaussian tail. Apply Cauchy--Schwarz
to the two error factors and sum \(e^{q^2j}\). This proves
\eqref{eq:integer} with \(B_q\) in place of a loss of order
\(T\) for fixed \(q>0\).

By \eqref{eq:work}, \eqref{eq:integer} and Cauchy--Schwarz,
for some \(a>0\), reduced if necessary,
\begin{equation}\label{eq:biasbrown}
            \EE e^{2qN_T+a|Z_\Psi-N_T|}
                     \ll_Q B_q^C e^{q^2T}.
\end{equation}
Indeed take the square roots of the two bounds with weight
\(e^{2qM}\) and error exponents \(2a\) for \(|Z_\Psi-M|\)
and \(4q+2a\) for \(|N_T-M|\). At \(q=0\) this gives the
estimate for the sums in \eqref{eq:path}. The difference
between \(\log|P_L(0)|\) and \(Z_{n_0}\) has all fixed
exponential moments of its modulus bounded, since
\(L/b_{n_0}\le2e\). Combine this with \(D_0\) and \(O_{n_0}\)
to include the product. Bounds on any remaining bounded
range \(2\le T\le T_0\) follow directly from the finite
products, the Gaussian tails and \eqref{eq:disc}.
Brownian scaling and reflection give \eqref{eq:half} and
the finite dimensional assertion. For the example at the beginning, apply
\eqref{eq:path} also at time \(T/2\), corresponding to the
cutoff \(\sqrt L\) in the product. Then \(N_T\ge W_{T/2}\).
Finally take \(D>2\) and apply Borel--Cantelli at integer
\(T\). The unit oscillations of \(W\) are eventually
\(O(\sqrt{\log(2+T)})\) almost surely. Monotonicity of both
maxima gives \eqref{eq:uniformpath}, completing
Theorem~\ref{thm:brown}.

\subsection{Two consequences near order zero}

By reflection,
\begin{equation}\label{eq:reflect}
              \EE e^{2qN_T}=2 e^{q^2T}\Phi(q\sqrt{2T}).
\end{equation}
Under this normalized weight the tail of \(|Z_\Psi-N_T|\)
at \(x\ge0\) is at most \(\min(1,C B_q^C e^{-ax})\).
For \(q\) sufficiently small this implies
\begin{equation}\label{eq:connection}
 e^{-q^2T}\EE e^{2qZ_\Psi}
      =2\Phi(q\sqrt{2T})+O\big(q\log(2+B_q)\big).
\end{equation}
Indeed integrate the tail against \(2q e^{2qx}\), splitting
at \(C'\log(2+B_q)\) with \(C'\) large. Use
\(2q<a/2\) and boundedness of \(q\log(2+B_q)\).

For \(0\le s=qT,\ q\le T^{-1/10}\), we also have
\begin{equation}\label{eq:smalltail}
               \PP(Z_\Psi>s)\sim2\phibar(s\sqrt{2/T})
\end{equation}
uniformly. Take \(H=C_1\log T\). Both events
\[
 \{Z_\Psi>s,\ N_T\le s-H\},\qquad
 \{Z_\Psi\le s,\ N_T>s+H\}
\]
have probability \(O(T^{-3} e^{-q^2T})\), by
\eqref{eq:biasbrown} with \(2q<a/2\) and \(C_1\)
sufficiently large. In the first event use
\(2qs\le2qN_T+2q|Z_\Psi-N_T|\).
Shifting the Brownian threshold by \(H\) changes the
probability by a relative \(o(1)\), by the normal hazard
bound \(O(1+x)\) at \(x\ge0\) and
\((q+T^{-1/2})H=o(1)\). A negative shifted threshold
has probability one. The error is negligible by the lower
Mills bound \(\phibar(s\sqrt{2/T})\gg e^{-q^2T}/(1+q\sqrt T)\).
This proves \eqref{eq:smalltail}.

\section{The profile that gives the constants}\label{sec:profile}

For now suppose \(q=q_X\to q_*>0\) in a compact subset of
\((0,\infty)\). We first take the limit under \(\qt_{L,q}\).
Write
\[
           R_L(z)=P_L(z/L)/P_L(0).
\]
On every compact subset of the closed right half-plane,
\begin{equation}\label{eq:profilelim}
               R_L\ \toLaw\ G_{q_*}
\end{equation}
in the uniform norm, with bounded moments of the supremum
of every fixed order. Here and below a complex logarithm of
a ratio is the difference of the logarithms given by the
series.

Indeed, in \(\log R_L\) the terms of degree at least two have
sum tending to zero in mean square at each \(z\). For each
fixed prime the differences tend to zero. The squared bounds
are summable, and the means are dominated by a summable
sequence by \eqref{eq:localmean}. The linear term is
\(\sum_{\log p\le L} f(p)h_z(t_p)/\sqrt p\).
For a continuous \(g\) with \(g(t)=O(t)\) at zero,
\[
           \sum_{\log p\le L}g(t_p)/p
                     \longrightarrow\int_0^1g(t)\frac{dt}t
\]
by Mertens' theorem away from zero and partial summation for
the omitted part. Thus \eqref{eq:localmean} gives the drift
in \eqref{eq:Gq}. After centring, the conjugated covariances
converge to \(\int h_z\bar h_w\,dt/t\), and the unconjugated
ones vanish. The largest linear summand tends to zero
uniformly on a compact set of \(z\), by splitting at a fixed
prime and then increasing it. The triangular array central
limit theorem gives convergence of the finite dimensional
laws. The bounds for \(\log R_L\) and its derivative from
\eqref{eq:ratio} give tightness and the moment assertion.
The Gaussian integral in \eqref{eq:Gq} has an entire version,
as follows also by expanding \(e^{-zt}-1\) and summing the
expected absolute values on each disc.

For a fixed \(R\ge2\), let \(F_{q,R}\) denote the integral
in \eqref{eq:Fq} with endpoints \(-R,R\).
The corresponding part of \eqref{eq:perron}, divided by
\(P_L(0)\), converges to \(F_{q_*,R}\) by
\eqref{eq:profilelim}, with convergence of all fixed
positive moments of the path norm. The same applies to
any fixed subinterval. For \(R'\ge R\), use the exact
cancellation
\begin{equation}\label{eq:cancel}
  \et_{L,q}\|D/P_L(0)\|^{2q}
                 =\frac{\EE\|D\|^{2q}}{\EE|P_L(0)|^{2q}}
\end{equation}
for the path \(D\) given by \(R<|\tau|\le R'\).
Taking \(q\) fixed and passing to the limit at fixed \(R,R'\)
in \eqref{eq:highcut} gives
\[
      \EE\|F_{q,R'}-F_{q,R}\|^{2q}\ll R^{-\delta}
\]
uniformly for \(q\) on the compact set. This proves existence
of \(F_q\) in \eqref{eq:Fq}, using the metric given by the
expected \(2q\)-th power of the distance when \(2q<1\).
The limit has continuous paths.

In particular, under \(\qt_{L,q}\),
\begin{equation}\label{eq:proc}
          \sX/P_L(0)\ \toLaw\ F_{q_*}.
\end{equation}
Indeed, \eqref{eq:cancel} also applies to the smoothing
error, negligible by \eqref{eq:smoothcost} and \eqref{eq:Pnorm},
and to the infinite tail. We have, in addition, uniform
integrability of \(\|\sX/P_L(0)\|^{2q}\) along the sequence.
For clarity, approximate by the fixed-\(R\) paths of bounded
higher moments. If \(\|x\|>M_1\) then
\[
 \|x\|^{2q}\le C_Q\left(\|x-y\|^{2q}
                 +\|y\|^{2q}\one_{\{\|y\|>M_1/2\}}\right).
\]
Apply this with \(y\) the approximation, let \(M_1\) tend
to infinity, then \(R\) tend to infinity. The same argument
and the continuity of the finite integrals in \(q\) show
that \(\EE\Psi(F_q)^{2q}\) is continuous for \(q>0\).

Taking the moment in \eqref{eq:proc} and using
\eqref{eq:Pnorm} gives \eqref{eq:constant} and
\begin{equation}\label{eq:positive}
                 e^{-q^2T}\EE\Psi(\sX)^{2q}
                          = C_\Psi(q)+o(1)
\end{equation}
on every compact subset of \((0,\infty)\).
The limit is strictly positive. In fact
\(\EE e^{2qM}\ge \EE e^{2qZ_{n_0}}\gg_Q e^{q^2T}\).
By \eqref{eq:work}, at fixed \(q>0\) one can choose a
constant \(K\) so large that at least half this weighted
mass has \(Z_{\rm e}\ge M-K\). This gives a positive lower
bound in \eqref{eq:positive} for both observations.

Let \(T\to\infty\) in \eqref{eq:connection} for small fixed
\(q>0\). This proves \(C_\Psi(q)=2+O(q\log(2+1/q))\).
For every sequence \(q\to0\), \eqref{eq:connection} itself
gives \eqref{eq:mom}, since \(B_q\le 1+q^{-2}\) for \(q>0\).
Together with \eqref{eq:positive} this proves
Theorem~\ref{thm:mom}, including the uniformity at zero.

\section{Precise probabilities and the preceding sums}\label{sec:tails}

It remains to treat \(s=qT\) with \(T^{-1/10}\le q\le Q\).
We want a relative asymptotic on the scale \(e^{-q^2T}/(q\sqrt T)\).
The earlier product that we now remove from the integral has
logarithmic variance close to \(T/2\), yet its relative variation
over the retained frequencies is negligible.

\subsection{A product independent of the remaining path}

Set \(d=T^{1/3}\), \(b=L e^{-3d}\), \(R=e^d\), and define
\[
  Y=\log |P_b(0)|,\qquad
  \mathcal V(u)=\int_{-R}^R e^{(1+i\tau)u}
    \frac{P_L((1+i\tau)/L)}{P_b((1+i\tau)/L)}
    \frac{\wh\rho(-ih(1+i\tau)/L)}{2\pi(1+i\tau)}\dd\tau.
\]
Thus \(\mathcal V\) is independent of \(P_b(0)\).
For every \(D>0\) we claim
\begin{equation}\label{eq:approx}
          \EE\|\sX-P_b(0)\mathcal V\|^{2q}
                           \ll_{D,Q} e^{q^2T}T^{-D}.
\end{equation}
The smoothing error is covered by \eqref{eq:smoothcost},
since \(q^2T\ge T^{4/5}\). The discarded intervals are
covered by \eqref{eq:highcut} for \(q\ge1/2\) and by
\eqref{eq:highsmall} for \(q\le1/2\), since
\(q^2 d\ge T^{1/3-1/5}\). For the replacement of the small
product, the error is bounded by the product of \(|P_b(0)|\),
\[
 \sup_{|\tau|\le R}|R_b(b(1+i\tau)/L)-1|
\]
and the integral of the remaining factors in absolute value
with \(e^{(1+i\tau)u}\) replaced by \(e\). Under \(\qt_{b,q}\)
the middle factor has \(2q\)-moment \(O_Q(e^{-4qd})\)
by \eqref{eq:ratio}. For \(2q\ge1\) the last factor has
\(2q\)-moment \(O_Q((1+d)^{2q}e^{3dq^2})\) by Minkowski
and the pointwise product moment. For \(2q<1\) use the
first moment before raising to power \(2q\), giving instead
\(O_Q((1+d)^{2q}e^{3dq/2})\). Both bounds give
\eqref{eq:approx} by independence and \eqref{eq:Pnorm}.

Put \(H=\Psi(\mathcal V)\). Theorem~\ref{thm:mom} and
\eqref{eq:approx} imply
\begin{equation}\label{eq:vnorm}
  \EE e^{2qY}\,\EE H^{2q}
       =(C_\Psi(q)+o(1)) e^{q^2T},\qquad
              \EE H^{2q}\asymp_Q e^{3dq^2}.
\end{equation}
Use the subadditivity of the power for \(2q\le1\) and the
triangle inequality for the norm otherwise. The factor
\(\Phi(q\sqrt{2T})\) tends to one uniformly here.
Under the density \(H^{2q}/\EE H^{2q}\), the complement of
\begin{equation}\label{eq:smallmark}
                         |\log H|\le C_Qd
\end{equation}
has probability \(O_{Q,D}(T^{-D})\) for every \(D>0\),
for \(C_Q\) large enough. Indeed the moment at order \(2q+1\)
is at most \(e^{C'_Q d}\) by the integral of absolute values,
and on the low side the numerator is bounded by
\(e^{-2q C_Qd}\).

\subsection{The local integral}

Under \(\qt_{b,q}\) the independent terms of \(Y\) have
total mean \(q(T-3d)+O_Q(1)\) and variance
\((T-3d)/2+O_Q(1)\) by differentiating \eqref{eq:mertens}.
Their centred third absolute moments sum to \(O_Q(1)\).
The Berry--Esseen error for the normal distribution with this
mean and variance is \(O_Q(T^{-3/2})\).

For bounded \(\beta\), uniformly on \eqref{eq:smallmark},
the variable \(x=Y+\log H-s-\beta\), at fixed \(H\), therefore
satisfies
\begin{equation}\label{eq:localY}
       \et_{b,q}\big[e^{-2qx}\one_{\{x>0\}}\big]
                        =\frac{1+o(1)}{2q\sqrt{\pi T}} .
\end{equation}
The integrand has total variation two. For the normal integral,
on \(0\le x\le 3(\log T)/q\) the density is
\((1+o(1))/\sqrt{\pi T}\) because
\(d+(\log T)/q=o(\sqrt T)\). The rest costs \(O(T^{-6})\).
It follows by changing the two laws back that for any
measurable \(g=g(\mathcal V)\), \(|g|\le1\),
\begin{equation}\label{eq:marked}
 \begin{split}
 \EE g\one_{\{e^Y H>e^{s+\beta}\}}
   =\frac{e^{-2q(s+\beta)}\EE e^{2qY}\,\EE H^{2q}}
            {2q\sqrt{\pi T}}
        \left(\frac{\EE[g H^{2q}]}{\EE H^{2q}}+o(1)\right).
 \end{split}
\end{equation}
The error is uniform in \(g\). Where \(H=0\) the biased mass
is zero. Markov's inequality and \eqref{eq:approx} show
that the probability of a path error greater than \(e^s/T\)
is \(O_{D,Q}(e^{-q^2T}T^{-D})\) for every \(D\).
Taking \(\beta=\pm 2/T\) and \(g=1\) therefore gives
\[
              \PP(Z_\Psi>s)
       =(C_\Psi(q)+o(1))\frac{e^{-q^2T}}{2q\sqrt{\pi T}} .
\]
Mills' formula, \eqref{eq:smalltail} and
\(C_\Psi(0)=2\) complete Theorem~\ref{thm:tails}.

\subsection{Retaining a path in the calculation}

Take \(\Psi=\Psi_{\rm e}\) and \(q=c_X\to c>0\).
Under the weight \(H^{2q}\) normalized to a probability,
\(\mathcal V/\mathcal V(1)\) converges in law to
\(F_c/F_c(1)\) with the bias of Theorem~\ref{thm:profile}.
To see this, for any bounded continuous test \(g_0\) on
the path space let
\[
             D_q(z)=|z(1)|^{2q}g_0(z/z(1))
\]
with value zero at a zero denominator. This is continuous
jointly in \((q,z)\) for \(q>0\). Under \(\qt_{L,q}\) use
the path \(P_b(0)\mathcal V/P_L(0)\). By \eqref{eq:approx}
and \eqref{eq:cancel} it has the limit \eqref{eq:proc} with
the same uniform integrability. In the expectation of \(D_q\),
the factor \(|P_L(0)|^{2q}\) cancels and the earlier prime
factor separates by independence. Dividing by the same
expression with \(g_0=1\) proves the assertion.

Use \eqref{eq:marked} with this test of the divided path (defined
arbitrarily on \(\mathcal V(1)=0\), a null set under the bias)
and
with \(\beta=\log r\), \(r\ge1\) fixed. The excess has limiting
tail \(r^{-2c}\) and is independent of the limiting path.
On the conditioning event the replacement of the original path
has relative error tending to zero in probability, by
\eqref{eq:approx}. The probability of crossing the displaced
boundary due to this error is negligible by \eqref{eq:marked}
at \(\beta\pm 2/T\). Tightness of the divided proxy paths
then allows division by the original terminal value as well,
proving Theorem~\ref{thm:profile}.

\section{Row and column sums in the Gaussian profile}
\label{sec:dickman}

The constant for integer orders admits a direct check. There
is also a mixed moment identity at noninteger bias. For \(a\ge0\)
let \(D_a\) be the sum of the points of a Poisson process on
\((0,1]\) of intensity \(a\dd t/t\), with \(D_0=0\). Its mean
is \(a\), and its Laplace transform is
\begin{equation}\label{eq:D}
           \EE e^{-zD_a}=
                  \exp\left(a\int_0^1 h_z(t)\frac{dt}t\right).
\end{equation}
For \(0<x\le1\),
\begin{equation}\label{eq:Dcdf}
         \PP(D_a\le x)=e^{-a\gn}\frac{x^a}{\Gamma(1+a)}.
\end{equation}
Indeed, there can be no points above \(x\), of probability
\(x^a\), and the rest, after rescaling, gives the original
process. Thus the dependence on \(x\) is as stated. For \(a>0\)
compute the coefficient by taking \(z\to+\infty\) in
\eqref{eq:D}, using
\(\int_0^z(1-e^{-v})\dd v/v=\log z+\gn+o(1)\). For \(a=0\)
the formula is immediate.

Let \(k,l\) be positive integers, \(q\ge\max(k,l)\).
Form a \(k\times l\) matrix of independent \(D_1\) variables.
To its row sums add independent copies of \(D_{q-l}\) and
to its column sums independent copies of \(D_{q-k}\), all
additional variables independent of the matrix. Denote the
resulting sums by \(R_i,C_j\). Then, for \(u_i,v_j\in(0,1]\),
\begin{equation}\label{eq:mixed}
 \EE \prod_{i=1}^k F_q(u_i)\prod_{j=1}^l\overline{F_q(v_j)}
      =\PP(R_i\le u_i,\ C_j\le v_j\text{ for all }i,j).
\end{equation}
To see this, take the expectation of the product with \(G_q(z_i)\)
and \(\overline{G_q(w_j)}\) in place of the path values.
The circular Gaussian identity gives an exponent with integrand
\[
 q\sum_i h_{z_i}+q\sum_j h_{\bar w_j}
   +\sum_{i,j} h_{z_i} h_{\bar w_j}
 =\sum_{i,j} h_{z_i+\bar w_j}
        +(q-l)\sum_i h_{z_i}+(q-k)\sum_j h_{\bar w_j}.
\]
By \eqref{eq:D} this gives the joint Laplace transform.
Invert with the finite intervals in \eqref{eq:Fq}. On the
left pass to the limit by H\"older since \(k+l\le2q\).
On the right the one-variable truncated inversion of
\(e^{z(u-y)}/z\), with \(0\le u\le1\), \(y\ge0\), is
uniformly bounded. Split \(1/(1+i\tau)\) at \(|\tau|=1\)
into \(1/(i\tau)\) and an integrable remainder on the tails,
then use the bounded sine integral. There is no atom at any
positive threshold by \eqref{eq:Dcdf} and the presence of
a \(D_1\) in each sum (the scaling argument also rules out
an atom at one). This proves \eqref{eq:mixed}.

At \(k=l=q\) and all thresholds one,
\[
       e^{\gn k^2}\EE|F_k(1)|^{2k}=\operatorname{vol}\bP_k,
 \quad
 \bP_k=\left\{(x_{ij})\in\R_+^{k\times k}:
            \sum_j x_{ij}\le1,\quad \sum_i x_{ij}\le1\right\},
\]
since every entry lies in \([0,1]\), where its density
is \(e^{-\gn}\). For \(k=1\) the length is one. For \(k=2\)
condition on the two diagonal entries \(x,y\).
Each off-diagonal entry then ranges over
\([0,1-\max(x,y)]\), giving volume
\(2\int_0^1 t(1-t)^2\dd t=1/6\).
The Euler products \(A(1)=1\) and \(A(2)=1/\zeta(2)\)
give the stated constants of the arithmetic problem.

\section{Analytic norms on the unitary group}\label{sec:unitary}

We now turn to Theorem~\ref{thm:matrix}. We use the notation
\(m\ge n\) of that theorem, \(T=\log n\), and
\[
 X_j=-\Tr U^j,\quad
 P_b^0=\exp\left(\sum_{1\le j\le b} X_j/j\right),\quad
 Y_b=\log|P_b^0|,\quad P=P_n^0,\quad Y=Y_n .
\]
All exponents of these products use the displayed logarithm
before taking real parts. Write \(\EE_\Haar\) for expectation
over \(U\), \(\EE_\Gau\) for expectation with \(X_j=\sqrt j\,g_j\)
where the \(g_j\) are independent circular complex normals of
variance one. In either model put
\[
  D_z=\exp\left(\sum_{j\ge1}X_j e^{-zj/n}/j\right),\qquad \Re z>0.
\]
For \(U\) this is \(\det(1-e^{-z/n}U)\). In the Gaussian model
the series converges locally uniformly almost surely. We also
use \(D_z^{[n]}\) with the series stopped at \(n\). The first
\(n+1\) Taylor coefficients in \(w=e^{-z/n}\) are unchanged.
Write \(Z_n(g)\) for their sum in the Gaussian model.

\subsection{Comparison of squared norms}

For sequences \(a=(a_j)\) of finite support or exponential
decay write \(E(a)=\exp(\sum a_j X_j/j)\). For any finite
linear combination \(F\) of such exponentials,
\begin{equation}\label{eq:compress}
 \EE_\Haar |F|^2\le\EE_\Gau |F|^2,\qquad
          \EE_\Gau |E(a)|^2=\exp\left(\sum_j |a_j|^2/j\right).
\end{equation}
Moreover, if \(N_j\) are independent Poisson variables of
means \(|a_j|^2/j\), then
\begin{equation}\label{eq:poisson}
 \frac{\EE_\Haar |E(a)|^2}{\EE_\Gau |E(a)|^2}
                   \ge 1-\PP\left(\sum_j j N_j>m\right).
\end{equation}
Here is the argument, using the Schur basis as in
\cite[Section 2.3, (18) and (22)]{DG}. For a partition \(\mu\), let
\(s_\mu(c)\) denote the Schur function with power sums
\(c_j\). With the eigenvalues of \(U\) as the other alphabet,
the Cauchy identity \cite[Chapter I, Section 4]{Mac} expands
\(E(a)\) into the characters \(s_\mu(U)\) with coefficients
\(s_\mu(-a)\). In the Cauchy identity of \cite[p.~6]{BO},
the variables \(t_j\) for this specialization are \(-a_j/j\).
Only partitions with at most \(m\) parts
remain. These characters are orthonormal by Weyl integration
and the alternant formula for Schur polynomials.
Another application of the Cauchy identity gives
\[
  \sum_\mu s_\mu(-a)\overline{s_\mu(-b)}
        =\exp\left(\sum_j a_j\bar b_j/j\right)
        =\EE_\Gau E(a)\overline{E(b)} .
\]
The identities apply first in each homogeneous degree, with
weight \(j\) for \(a_j\). The sums of squares converge by the
exponential on the right, and the expansions on the group
converge by absolute convergence of the defining exponential
series there. This proves \eqref{eq:compress}. All degrees
up to \(m\) are retained. Inserting a variable to count the
degrees in the last exponential with \(b=a\) gives the
Poisson generating function after normalization, proving
\eqref{eq:poisson}. The comparison extends to the integrals
used below by Riemann sums in both \(L^2\) spaces.

In particular, for \(\sup_j |a_j|\le C\) and
\(\sum_{j>n}|a_j|^2/j\le C\), the ratio in \eqref{eq:poisson}
is bounded below by a positive constant depending on \(C\).
Indeed, for fixed \(\delta>0\) the probability of no points
in the modes above \(\delta n\) is
\(\exp(-\sum_{j>\delta n}|a_j|^2/j)\gg_{C,\delta}1\).
Independently, the remaining degree has expectation
at most \(C^2\delta n\), so for small enough \(\delta\) it
is at most \(m\) with probability at least \(1/2\).
In particular \(\EE_\Haar e^{2qY}\asymp_Q n^{q^2}\)
for \(0\le q\le Q\).

\subsection{Cauchy inversion at positive real orders}

For the terminal truncation Cauchy's formula gives
\begin{equation}\label{eq:cauchy}
 Z_{m,n}(1)=\int_{-\pi n}^{\pi n} D_{1+i\tau} K_n(\tau)\dd\tau,
 \qquad K_n(\tau)=\frac{e^{1+i\tau}}
                   {2\pi n(1-e^{-(1+i\tau)/n})}.
\end{equation}
Indeed, take the coefficient of degree \(n\) after division
by \(1-w\). We have \(|K_n(\tau)|\ll (1+|\tau|)^{-1}\).
The formula also holds with \(D^{[n]}\), and for \(Z_n(g)\)
in the Gaussian model.

Take a band \(I\) of length at most \(V\), contained in
\(|\tau|\le 2V\) and in one half of \([-\pi n,\pi n]\),
with \(1\le V\le\pi n\). Put \(b=\max(1,\lfloor n/V\rfloor)\).
Use \(J=\int_I D_{1+i\tau}a(\tau)\dd\tau\) with deterministic
\(|a|\le C/V\), or the analogous integral for \(D^{[n]}\).
For nonnegative integers \(k\) and \(0\le q\le Q\),
\begin{align}
  \EE_\Haar |J|^{2k}e^{2(q-k)Y_b}
  &\le\EE_\Gau |J|^{2k}e^{2(q-k)Y_b}\notag\\
  &\ll_{k,Q} b^{q^2} V^{k(k-1)}\log^k(2V).
                                                    \label{eq:uinteger}
\end{align}
The first inequality applies \eqref{eq:compress} to
\(J^k(P_b^0)^{q-k}\), including negative \(q-k\).
For the second, expand the \(2k\) integrals.
At \(j\le b\) the coefficients on each side in the Gaussian
exponent have the form \(q+O_k(jV/n)\) before the factor
\(1/j\). This gives \(O_{k,Q}(b^{q^2})\).
Above \(b\), each pair \(\tau_i,\sigma_j\) on opposite sides
gives a factor bounded in modulus by
\(C V/(1+|\tau_i-\sigma_j|)\). In fact
\[
  \sum_{l>b}\frac{e^{-2l/n}}l
       \cos\left((\tau_i-\sigma_j)l/n\right)
          \le\log^+\frac V{1+|\tau_i-\sigma_j|}+O(1).
\]
Cutting at \(n\) has bounded cost. Sum trivially up to
\(n/(1+|\tau_i-\sigma_j|)\), and by parts with the geometric
sum thereafter, using \(|\tau_i-\sigma_j|\le\pi n\).
Bound the \(k(k-1)\) off-diagonal factors by \(O(V)\).
The remaining \(k\) pairs involve disjoint variables, each
costing at most
\[
  \frac{C}{V^2}\int_{I^2}\frac{V\dd\tau\dd\sigma}
                             {1+|\tau-\sigma|}\ll\log(2V).
\]
This
proves \eqref{eq:uinteger}.

Let \(g\) be the piecewise linear interpolation of
\(g(k)=k(k-1)\) at the nonnegative integers. H\"older at
the two adjacent orders in \eqref{eq:uinteger} gives
\begin{equation}\label{eq:Utail}
 \EE |J|^{2q}\ll_Q b^{q^2} V^{g(q)}\log^C(2V),\qquad
             q^2-g(q)=q-\{q\}(1-\{q\})>0
                    \quad(q>0),
\end{equation}
where \(\{q\}\) is the fractional part and the expectation
can be taken in either model. Use dyadic bands in
\eqref{eq:cauchy} and a central interval split at zero.
It follows, uniformly on compact sets of positive orders,
that restriction to \(|\tau|>R\) costs \(O(n^{q^2}R^{-\delta})\)
in the \(2q\)-th moment for some \(\delta>0\), \(R\ge2\).

\subsection{A lower bound uniform in matrix size}

The upper bound just obtained has a matching lower bound in
order of magnitude. For \(A>1\) fixed, put \(r=e^{-A/n}\).
By subharmonicity and invariance under rotation of \(U\),
\[
       \EE_\Haar |Z_{m,n}(1)|^{2q}
                    \ge\EE_\Haar |Z_{m,n}(r)|^{2q}.
\]
In \eqref{eq:poisson} for \(D_A^q\), the expected degree
is at most \(q^2 n/(2A)\). Thus for \(A\ge1+Q^2\)
and \(n\ge A\),
\[
                \EE_\Haar |D_A|^{2q}\gg_Q (n/A)^{q^2}.
\]
Expand \(D_A-Z_{m,n}(r)\) using the same circle of radius
\(e^{-1/n}\) as in \eqref{eq:cauchy}. The sum of the
Cauchy kernels beyond degree \(n\) is
\[
    \frac{1}{2\pi n}\frac{(r/w)^{n+1}}{1-r/w},
             \qquad w=e^{-(1+i\tau)/n}.
\]
For \(A\ge2,\ n\ge A\) its modulus is
\(O(e^{-(A-1)}/(1+|\tau|))\). By \eqref{eq:Utail} the error
has moment \(O(e^{-2q(A-1)}n^{q^2})\) uniformly on any compact
subset of \(q>0\). Take \(A\) large in terms of this compact
set. The inequality
\(|a+b|^{2q}\le C_Q(|a|^{2q}+|b|^{2q})\) gives
\begin{equation}\label{eq:upos}
                 \EE_\Haar |Z_{m,n}(1)|^{2q}\gg n^{q^2}.
\end{equation}

\section{The determinant for a finite truncation ratio}
\label{sec:toeplitz}

We identify the law of \(D_z/P\) on bounded sets of the
right half-plane under the probability
\[
           \dd\qt_{m,n,q}
         =\frac{e^{2qY}}{\EE_\Haar e^{2qY}}\dd\PP_\Haar .
\]
This notation will be used only for matrices. The exponential
with the first \(n\) modes is used in the density, the
full determinant on the circle in \eqref{eq:cauchy}.

\subsection{The correction to the Gaussian transform}

For sequences \(a_j,c_j\) with exponential decay, form
\[
 \phi_+(w)=\exp\left(-\sum_{j\ge1}a_j w^j/j\right),\qquad
 \phi_-(w)=\exp\left(-\sum_{j\ge1}c_j w^{-j}/j\right),\qquad
 b=\phi_-/\phi_+ .
\]
Write \(b_l\) for the \(l\)-th Laurent coefficient on the
unit circle. Weyl integration followed by the identity of
Borodin and Okounkov \cite[Theorem 1]{BO} in the Hankel form
\cite[(1), pp.~1--2]{BWi} gives
\begin{equation}\label{eq:BO}
 \EE_\Haar\exp\left(\sum_{j\ge1}
              (a_jX_j+c_j\bar X_j)/j\right)
 =\exp\left(\sum_{j\ge1} a_j c_j/j\right)
                      \det(1-H_+H_-),
\end{equation}
where the operators on \(\ell^2(\{0,1,\ldots\})\) have matrices
\[
 (H_+)_{uv}=b_{m+1+u+v},\qquad
 (H_-)_{uv}=(1/b)_{-m-1-u-v}.
\]
Indeed the left side is the Toeplitz determinant of
\(\phi_+\phi_-\) of size \(m\). The factors are nonvanishing
and analytic on the required regions including a neighbourhood
of the circle. Their logarithms have zero constant coefficient.
They may depend on \(n\) because the identity is exact.
The Hankel operators are Hilbert--Schmidt. We use the
trace norm bound \(\|HJ\|_1\le\|H\|_2\|J\|_2\) for two such
operators and continuity of the Fredholm determinant in trace
norm \cite{Simon}. See also \cite[p.~7 and (4.1)]{Born}.
When \(c_j=\bar a_j\) we
have \(H_-=H_+^*\).

Take \(a_j=a(j/n),\ c_j=c(j/n)\), where the functions
are piecewise \(C^1\) on \([0,\infty)\) with finitely many
jumps away from zero, continuous from the right at zero,
with bounded one-sided derivatives and
exponential decay of both functions and derivatives.
Suppose \(a(0)=c(0)\), and let \(m/n\to\lambda\in[1,\infty]\).
Define
\begin{equation}\label{eq:Blim}
 B(x)=\exp\left(\int_0^\infty
         \big(a(t)e^{itx}-c(t)e^{-itx}\big)\frac{dt}t\right),
 \qquad
 \wh f(s)=\frac{1}{2\pi}\int_\R f(x)e^{-isx}\dd x .
\end{equation}
For finite \(\lambda\), let \(\bH_\lambda(B)\) be the
integral operator on \(L^2(\R_+)\) with kernel
\begin{equation}\label{eq:Hkernel}
       \frac{\wh{B'}(\lambda+x+y)}{i(\lambda+x+y)}.
\end{equation}
Use the \(L^2\) Fourier transform. Write
\(\check B(x)=1/B(-x)\), and set
\[
 \bD_\lambda(a,c)=
     \det(1-\bH_\lambda(B)\bH_\lambda(\check B)),\qquad
 \bD_\infty(a,c)=1 .
\]

\begin{lem}\label{lem:BOlim}
The determinant in \eqref{eq:BO} tends to \(\bD_\lambda(a,c)\).
The limit holds also with coefficients in a fixed finite linear
combination of such pairs whose scalar multipliers converge.
For \(c=\bar a\), with \(a(0)\) real, the limit is strictly positive.
\end{lem}

\begin{proof}
Put \(B_n(x)=b(e^{ix/n})\) on \([-\pi n,\pi n]\). For fixed
\(x\), ordinary Riemann sums give \(B_n(x)\to B(x)\).
Both \(B_n\) and its inverse are uniformly bounded. After
subtracting \(a(0)\one_{[0,1]}\) from both functions, the
absolute sum in the exponent is bounded. The common constant
term uses the uniform bound on
\(\sum_{j\le n}\sin(jx/n)/j\), by splitting at \(n/|x|\)
and summing by parts. Differentiating and summing by parts
using bounded variation gives
\[
      |B_n'(x)|+|(1/B_n)'(x)|\ll(1+|x|)^{-1}
                  \quad (|x|\le\pi n).
\]
The derivatives converge pointwise by Riemann sums. Extended
by zero they converge in \(L^2(\R)\).

On the cells \([l/n,(l+1)/n)\), \(l\in\Z\), form the step
function with values
\[
     il b_l=\frac{1}{2\pi}\int_{-\pi n}^{\pi n}
                              B'_n(x)e^{-ilx/n}\dd x .
\]
There is no boundary term by periodicity. This step function
tends in \(L^2(\R)\) to \(\wh{B'}\). For a smooth compactly
supported function in place of \(B_n'\), this follows by
rapid decay and Riemann sums. For the approximation use
Parseval on the interval of length \(2\pi n\), which makes
the squared \(L^2\) norm of the step function exactly
\(1/(2\pi)\) times the squared norm of the input.

Identify the coordinate vectors with normalized indicators
of the successive cells of width \(1/n\) in \(\R_+\), extending
by zero on the orthogonal complement. The kernel of \(H_+\)
then takes the values \(n b_l\) at
\(l=m+1+\lfloor nx\rfloor+\lfloor ny\rfloor\).
It converges in \(L^2(\R_+^2)\) to \eqref{eq:Hkernel}.
Indeed the squared norm is
\[
     \sum_{l>m}(l-m)|b_l|^2
       \le \frac{n}{m}\frac1n\sum_{l>m}|il b_l|^2.
\]
Use the same inequality for differences from a continuous
compactly supported approximation to the step values \(il b_l\).
For this approximation the claim is a Riemann sum, and for
the limiting kernel the squared norm is bounded by
\(\lambda^{-1}\|\wh{B'}\|_2^2\). This proves convergence also
when \(\lambda=\infty\), in which case the norm tends to zero.
The negative indices of \(1/b\) give the operator with
\(\check B\) by reflection. The products converge in trace norm.
All bounds persist for the stated varying coefficients.
For conjugate coefficients, strict positivity follows from
the lower bound after \eqref{eq:poisson}.
\end{proof}

\subsection{The limiting analytic ratios}

Let \(\chi(t)=\one_{[0,1]}(t)\) and now write
\(h_z^*(t)=e^{-zt}-\chi(t)\) for \(t\ge0\). Under
\(\qt_{m,n,q}\) consider the analytic functions
\[
      L_n(z)=\sum_{j\ge1} h_z^*(j/n)X_j/j,\qquad
                               e^{L_n(z)}=D_z/P .
\]
For \(q\to q_*>0\) and \(m/n\to\lambda\), their limit in law
locally uniformly on \(\Re z>0\) is denoted by \(L_{q_*,\lambda}\).
For fixed \(q>0\) its defining transform is
\begin{align}
  &\EE\exp\left(2\Re\sum_{\nu=1}^l d_\nu
                             L_{q,\lambda}(z_\nu)\right)\notag\\
  &\quad =
    \exp\left(\int_0^\infty
          (|a(t)|^2-q^2\chi(t))\frac{dt}t\right)
    \frac{\bD_\lambda(a,\bar a)}
         {\bD_\lambda(q\chi,q\chi)},\qquad
          a=q\chi+\sum_{\nu=1}^l d_\nu h^*_{z_\nu}.
                                           \label{eq:mgf}
\end{align}
The \(d_\nu\) are arbitrary complex numbers.
In fact \eqref{eq:BO} and Lemma~\ref{lem:BOlim} give
\eqref{eq:mgf} for the limiting transforms. The singularity at
zero cancels before taking the Riemann sum. The transforms
are uniformly bounded for bounded \(d_\nu\) and \(z_\nu\)
in a compact subset of the half-plane, also by
\eqref{eq:compress} and the lower bound for \(\EE_\Haar e^{2qY}\).
Applying the mean-value inequality on slightly larger compact
sets to the exponentials of the real and imaginary parts
gives all fixed exponential moments of the supremum of
\(|L_n|\) on a compact set. Normal families give tightness,
and the transforms identify the unique limit. In particular
this argument constructs the law in \eqref{eq:mgf}.

Write \(\bU_{q,\lambda}\) for the limit in mean \(2q\)-th
power of
\begin{equation}\label{eq:Ulimit}
   \int_{-R}^{R}\frac{e^{1+i\tau}}{2\pi(1+i\tau)}
                  \exp(L_{q,\lambda}(1+i\tau))\dd\tau
                                             \quad(R\to\infty).
\end{equation}
To verify existence, the corresponding fixed-\(R\) integral
in \eqref{eq:cauchy} divided by \(P\) converges in law
and moments under \(\qt_{m,n,q}\), since \(K_n\) has the
displayed limit locally uniformly. For the omitted part use
the cancellation \eqref{eq:cancel} with \(P\) in place of
\(P_L(0)\) and \eqref{eq:Utail}. Exactly as in
Section~\ref{sec:profile}, the error tends to zero in mean
\(2q\)-th power uniformly in \(m\ge n\) and on compact sets
of \(q>0\). This proves existence, convergence of these
moments also for moving \(q\to q_*>0\), and continuity in
the two limiting parameters. As
\[
  \EE_\Haar e^{2qY}
     =\big(e^{\gn q^2}\bD_{m/n}(q\chi,q\chi)+o(1)\big)n^{q^2}
\]
by \eqref{eq:BO} and the harmonic sum, we obtain
\eqref{eq:umom} with
\begin{equation}\label{eq:gamma}
    \gamma(q,\lambda)=e^{\gn q^2}\bD_\lambda(q\chi,q\chi)
                                    \EE|\bU_{q,\lambda}|^{2q}.
\end{equation}
The formula is positive by \eqref{eq:upos}. The sequential
argument applies uniformly because \(1\le m/n\le\infty\)
is compact in the reciprocal parameter.

At \(\lambda=\infty\) the same calculation with the Gaussian
variables in place of the traces gives \eqref{eq:mgf} without
the determinant ratio. Thus
\(\gamma(q,\infty)=\lim n^{-q^2}\EE_\Gau|Z_n(g)|^{2q}\).
Compute this same limit using \(D^{[n]}\) throughout the
Gaussian integral. Its coefficients up to \(n\) coincide
exactly with those already used. In the tilted logarithmic
ratios the integrals in \eqref{eq:mgf} now stop at one,
giving precisely the Gaussian logarithm in \eqref{eq:Gq}.
The tail estimate applies to both integrals, so
\begin{equation}\label{eq:gaussconst}
    \lim_{n\to\infty} n^{-q^2}\EE_\Gau |Z_n(g)|^{2q}
                        =e^{\gn q^2}\EE |F_q(1)|^{2q}.
\end{equation}
This proves the claimed link to \eqref{eq:constant}.

\section{A local estimate for truncations}\label{sec:local}

The event in \eqref{eq:utail} is sensitive to bounded
displacements of \(Y\) about \(qT\). The error bound from
\eqref{eq:Utail} alone would lose the factor \(1/\sqrt T\)
in the answer. In this section \(q\) belongs to a fixed compact
interval in \((0,\infty)\) and \(I_0\) denotes any real interval
of length one. Use the bands \(I\) and notation \(J,b,V\)
of \eqref{eq:uinteger}, always with the full determinant
\(D_{1+i\tau}\).

\begin{prop}\label{prop:localU}
For some \(\eps,\delta>0\), uniformly for \(m\ge n\),
\begin{equation}\label{eq:localU}
  \et_{m,n,q}|J/P|^{2q+\eps}\one_{\{Y\in I_0\}}
                     \ll T^{-1/2} V^{-\delta}.
\end{equation}
\end{prop}

\subsection{Integer powers localized at the shorter sum}

We first prove for each nonnegative integer \(k\)
\begin{equation}\label{eq:intlocal}
 \EE_\Haar |J|^{2k} e^{2(q-k)Y_b}\one_{\{Y_b\in I_0\}}
   \ll T^{-1/2}b^{q^2}V^{k(k-1)}\log^C(2V).
\end{equation}
Here and in this proof the bounds may depend on \(k\).
For \(V>\sqrt n\) use \eqref{eq:uinteger}, absorbing
\(\sqrt T\) into the logarithmic factor. Suppose \(V\le\sqrt n\).
Set
\[
           C_k(\xi)=\EE_\Haar |J|^{2k}
                         \exp((2q-2k+i\xi)Y_b).
\]
Its modulus is bounded by the right side of
\eqref{eq:uinteger}. We need a second bound, which can
afford a large fixed power of \(V\) in return for decay in
\(\xi\). We claim
\begin{equation}\label{eq:fourierU}
       |C_k(\xi)|\ll b^{q^2-\xi^2/4}(2V)^C
                                      \qquad(|\xi|\le1).
\end{equation}

Expand the \(2k\) integrals, with angles
\(\theta_\nu,\varphi_\nu\) equal to the respective frequencies
divided by \(n\). All angles have modulus at most \(2V/n\).
In \eqref{eq:BO}, up to mode \(b\), the two coefficients
are \(q+i\xi/2+O_k(jV/n)\) at mode \(j\). Thereafter
they are \(O_k(e^{-j/n})\). Thus the first exponential
on the right of \eqref{eq:BO} is bounded by
\(C b^{q^2-\xi^2/4}(2V)^C\) in modulus. The integral of
the absolute weights costs at most a constant.
We must still bound the determinant by a polynomial in \(V\).
The factors in the symbol need not be conjugate.

Write \(r=e^{-1/n}\) and use \(B\) for the ratio
\(\phi_-/\phi_+\) in \eqref{eq:BO}, as \(b\) now denotes the
number of low modes. It has the form
\begin{align}
  B(w)&=B_0(w)
       \prod_{\nu=1}^k
         \frac{1-r e^{i\varphi_\nu}/w}{1-r e^{-i\theta_\nu}w},
                                                \label{eq:Bshift}\\
 B_0(w)&=\exp\left((q-k+i\xi/2)\sum_{j\le b}
                                       (w^j-w^{-j})/j\right).
                                                        \notag
\end{align}
On all three circles of radii \(1,e^{4V/n},e^{-4V/n}\),
\(B_0\) and \(B_0^{-1}\) are uniformly bounded. Use the
sine sum bound on the unit circle and
\(\sum_{j\le b}(e^{4Vj/n}-1)/j=O(1)\).
Their angular derivatives have \(L^2\) norm \(O(\sqrt b)\)
by Parseval for the logarithmic derivatives.

On the unit circle each quotient in \eqref{eq:Bshift} and
its inverse is \(O(V)\). Indeed the denominator's modulus is
comparable to \(1/n\) plus the angular distance to its centre,
and the two centres differ by at most \(4V/n\).
On the larger circle the quotient is \(O(1)\), and on the
smaller its inverse is \(O(1)\), since the minimum distance
is now \(\gg V/n\). On the original circle each of the
rational factors has logarithmic derivative of \(L^2\) norm
\(O(\sqrt n)\), by integrating the inverse squared distance.
On the other circles this becomes \(O(\sqrt{n/V})\).
Consequently both \(B\) and \(B^{-1}\) have angular derivatives
of \(L^2\) norm \(O_k(V^k\sqrt n)\) on the original circle,
and the respective bounds on the larger and smaller circles
are \(O_k(\sqrt{n/V})\).

Compute the positive Laurent coefficients for \(H_+\)
by moving the contour to \(e^{4V/n}\), and the negative
ones for \(H_-\) by moving it to \(e^{-4V/n}\).
Write the operators computed on the new contours as
\(H_+^0,H_-^0\). By Parseval and \(m\ge n\),
\begin{equation}\label{eq:rank}
 \|H_\pm\|_2\ll_k V^k,\qquad
 \|H_\pm^0\|_2\ll_k 1,\qquad
 \rank(H_\pm-H_\pm^0)\le k.
\end{equation}
For the first two bounds, the squared norm is at most \(1/m\)
times the sum of squares of the Fourier coefficients of the
angular derivative, since the radial weights on the new
contours only decrease the extracted coefficients.
For the rank assertion, a pole of order \(l\) contributes to
the coefficient of index \(h\) a polynomial of degree at most
\(l-1\) in \(h\) times a fixed number to the power \(h\),
by the residue formula. At \(h=\pm(m+1+u+v)\) the matrix
has rank at most \(l\), by the binomial theorem. In both
cases the base raised to \(u+v\) has modulus below one,
the reciprocal of the exterior pole for positive indices
and the interior pole for negative indices. At most
\(k\) poles counted with multiplicity are crossed on each
side. This argument needs no separation of the angles.

It follows that \(H_+H_-\) is the sum of an operator of bounded
trace norm and one of rank at most \(2k\) and norm polynomial
in \(V\). In the bound for the determinant by
\(\prod_j(1+s_j)\) over the singular values, the first \(2k\)
factors cost at most a polynomial. The sum of the remaining
singular values is bounded by the trace norm of
\(H_+^0H_-^0\), by the variational characterization of singular
values. This proves \eqref{eq:fourierU}. Merely bounding
the trace norm of the original product by a polynomial would
have given an exponential of that polynomial.

Majorize the indicator of \(I_0\) by a translate of a
nonnegative integrable function with Fourier transform supported
in \([-1,1]\), for instance a suitable multiple of
\((\sin(x/2)/(x/2))^2\). Use \eqref{eq:uinteger} up to
\(C_1\sqrt{\log(2V)/T}\) in absolute frequency, and
\eqref{eq:fourierU} on the rest of the support. Since
\(\log b\ge T/2-O(1)\), the Gaussian tail absorbs the
polynomial for \(C_1\) large. This proves \eqref{eq:intlocal}.

\subsection{Moving back to the full logarithm}

For either sign we also have
\begin{equation}\label{eq:shortlocal}
 \EE_\Haar e^{2qY_b\pm(Y-Y_b)}\one_{\{Y_b\in I_0\}}
             \ll T^{-1/2}b^{q^2}V^{1/4}\log^C(2V).
\end{equation}
Again \eqref{eq:compress} suffices when \(V>\sqrt n\).
Otherwise use the same majorant. The coefficients on both
sides of \eqref{eq:BO} are \(q+i\xi/2\) up to \(b\),
then \(\pm1/2\) up to \(n\), then zero. The first factor
costs \(O(b^{q^2-\xi^2/4}V^{1/4})\). The sine sum bound
and Parseval give \(O(1)\) for the two ratios in supremum
norm and \(O(\sqrt n)\) for their derivative norms. Thus
the determinant is bounded. Integration proves
\eqref{eq:shortlocal}.

To prove Proposition~\ref{prop:localU}, partition according to
\(Y_b\in I_0+j\), \(j\in\Z\), using half-open intervals or
overcounting the endpoints. On \(Y\in I_0\),
\[
 e^{2qY}|J/P|^{2q+\eps}
 \le e^{\eps(|j|+1)}e^{2qY_b}(|J|e^{-Y_b})^{2q+\eps},
 \qquad |Y-Y_b|\ge |j|-1.
\]
Use H\"older in the measure with density
\(e^{2qY_b}\one_{\{Y_b\in I_0+j\}}\), with weights
\(1-\eta,\eta\) for the power of the integral and the
last restriction. For the first factor interpolate
\eqref{eq:intlocal} at
\(u=(q+\eps/2)/(1-\eta)\) as in \eqref{eq:Utail}.
For the second use \eqref{eq:shortlocal} at cost
\(O(e^{-|j|})\) times the given bound. After taking the
indicated powers and including \(e^{\eps(|j|+1)}\), we get
\[
 \ll e^{-(\eta-\eps)|j|} T^{-1/2}b^{q^2}\log^C(2V)
                        V^{(1-\eta)g(u)+\eta/4}.
\]
As \(g(q)<q^2\), we can take \(\eta>0\) small and then
\(0<\eps<\eta/2\) small so that the last exponent stays
strictly below \(q^2\), uniformly on the compact set.
Sum in \(j\) and divide by \(\EE_\Haar e^{2qY}\asymp n^{q^2}\).
This proves \eqref{eq:localU}.

\section{Large values of the unitary truncations}
\label{sec:matrixprob}

Fix a sequence \(q\to q_*>0\) and \(m/n\to\lambda\in[1,\infty]\).
Use the finite measures
\[
               \dd\mu_n=\sqrt{\pi T}\dd\qt_{m,n,q},
                       \qquad x=Y-qT .
\]
We show that on every bounded interval of \(x\), the joint
measures of \(x\) and \(Z_{m,n}(1)/P\) converge weakly to
\begin{equation}\label{eq:localmeasure}
             \dd x\ \otimes\ \mathop{\rm Law}(\bU_{q_*,\lambda}),
\end{equation}
restricted to the same interval. The variable on the right
need not have a density for this argument.

\subsection{Local convergence of the analytic functions}

First retain \(L_n\) as in Section~\ref{sec:toeplitz}.
For \(z_\nu\) in the right half-plane and \(d_\nu\in\C\), put
\[
     V_n=\exp\left(2\Re\sum_\nu d_\nu L_n(z_\nu)\right),
      \qquad a=q\chi+\sum_\nu d_\nu h^*_{z_\nu}.
\]
In \(\et_{m,n,q}(e^{i\xi x}V_n)\) the two coefficient
functions in the numerator of \eqref{eq:BO} are
\(a+i\xi\chi/2\) and \(\bar a+i\xi\chi/2\).
They agree at zero. For \(\xi\) in any bounded interval,
\begin{equation}\label{eq:locchar}
        |\et_{m,n,q}(e^{i\xi x}V_n)|\ll e^{-\xi^2 T/4}.
\end{equation}
Indeed, Lemma~\ref{lem:BOlim} bounds the determinant and
the real part of the Gaussian exponent changes by
\(-(\xi^2/4)\sum_{j\le n}1/j\). These bounds are uniform
on compact sets of the \(z_\nu,d_\nu\), by the proof of
the lemma. At \(\xi=v/\sqrt T\), for each fixed \(v\),
\[
 \et_{m,n,q}(e^{iv x/\sqrt T}V_n)
   \longrightarrow e^{-v^2/4}
          \EE\exp\left(2\Re\sum_\nu d_\nu
                             L_{q_*,\lambda}(z_\nu)\right).
\]
Here the cross term in the exponent is
\(i\xi(qT+O(1))\), cancelled to within \(o(1)\) by the
centring.

For a Schwartz function \(f\) with compactly supported
Fourier transform, inversion now gives
\begin{equation}\label{eq:marklimit}
   \int f(x)V_n\dd\mu_n
       \longrightarrow
     \left(\int_\R f(y)\dd y\right)
          \EE\exp\left(2\Re\sum_\nu d_\nu
                              L_{q_*,\lambda}(z_\nu)\right).
\end{equation}
The normalization follows from
\(\int_\R e^{-v^2/4}\dd v=2\sqrt\pi\).
The unit interval majorant used after \eqref{eq:rank}
and \eqref{eq:locchar} give
\(\int_{x\in I_0}V_n\dd\mu_n\ll1\) uniformly in the
location of \(I_0\). Thus \eqref{eq:marklimit} extends to
continuous compactly supported \(f\). For example first
approximate by smooth compactly supported functions, then
truncate their Fourier transforms smoothly, with convergence
in the Schwartz topology. Positive approximation above and
below gives the same conclusion for indicators of bounded
intervals.

The bounds with arbitrary real exponential tests on the
components of \(L_n\) give tightness in the topology of
uniform convergence on compact sets, on each such interval.
Indeed the mean-value inequality on slightly larger discs
used for \eqref{eq:mgf} applies to these finite measures.
Higher exponential moments give uniform integrability of
the finite dimensional tests. Hence \eqref{eq:marklimit}
identifies the joint limit there as Lebesgue measure times
the law of \(L_{q_*,\lambda}\).
Integrating on a fixed frequency interval in
\eqref{eq:cauchy} is continuous in this topology with
the limiting kernel in \eqref{eq:Ulimit}. By
Proposition~\ref{prop:localU} and a dyadic sum, the
\(2q+\eps\) moment of the omitted normalized integral over
\(|\tau|>R\) on a unit interval of \(x\) under \(\mu_n\)
is \(O(R^{-\delta'})\) for some \(\delta'>0\).
For \(2q+\eps\ge1\) apply Minkowski and otherwise sum the
powers. This proves \eqref{eq:localmeasure}. We also have
\begin{equation}\label{eq:UImatrix}
       \sup_{I_0}\int_{x\in I_0}|Z_{m,n}(1)/P|^{2q+\eps}
                                         \dd\mu_n\ll1 .
\end{equation}

\subsection{Removing the change of law}

The probability in \eqref{eq:utail} equals
\[
 \frac{e^{-2q^2T}\EE_\Haar e^{2qY}}{\sqrt{\pi T}}
 \int e^{-2qx}\one_{\{|Z_{m,n}(1)/P|>e^{-x}\}}\dd\mu_n .
\]
On bounded intervals of \(x\) the boundary of the event
has zero limiting measure by \eqref{eq:localmeasure}, since
for each fixed complex value there is at most one boundary
point in \(x\). The right tail of the integral is uniformly
summable over unit intervals by the bound on their masses.
For \(x<0\) the integrand is at most
\(e^{\eps x}|Z_{m,n}(1)/P|^{2q+\eps}\), so
\eqref{eq:UImatrix} gives the same conclusion on the left.
Consequently the integral tends to
\[
 \int_\R e^{-2q_*x}
           \PP(|\bU_{q_*,\lambda}|>e^{-x})\dd x
           =\frac{\EE|\bU_{q_*,\lambda}|^{2q_*}}{2q_*}.
\]
By \eqref{eq:gamma} this is the remaining factor needed for
\eqref{eq:utail}. Positivity and continuity allow the
parameters to be taken at their current values and give
the stated uniformity. This completes
Theorem~\ref{thm:matrix}.

\section{Concentration of a Fourier integral in growing dimension}
\label{sec:frame}

For a single exponential random variable of mean one the
modulus of the characteristic function is \((1+x^2)^{-1/2}\).
We need concentration of a product of such factors, with
real powers, even when some powers tend to zero.
Consider finitely many nonzero linear forms \(\ell\) on
\(\R^d\), identified with their column vectors, and positive
weights \(c_\ell\). Repetitions are allowed. Assume that
\[
  B=\sum_\ell c_\ell\ell\ell^{\mathsf T}>0,\qquad
  v_\ell=B^{-1/2}\ell,\quad d_\ell=|v_\ell|^2 .
\]
In this section \(k\to\infty\), \(d=O(k)\),
\(c_\ell\ll1\), \(d_\ell\ll 1/k\) and there are \(O(k^2)\)
forms. Put
\[
  \bI_B=\frac{(2\pi)^{d/2}}{\sqrt{\det B}},\qquad
  F_\beta(r)=\prod_\ell
           (1+\beta\ell(r)^2)^{-c_\ell/(2\beta)} .
\]

\begin{lem}\label{lem:concentration}
For \(1\le\beta\le4\) we have
\begin{equation}\label{eq:integralbound}
              \int_{\R^d} F_\beta(r)\dd r
                    \le e^{O(\beta)}\bI_B .
\end{equation}
For \(1\le\beta\le2\) and any \(O(k^2)\) test forms \(h\) with
\(|B^{-1/2}h|^2\ll 1/k\),
\begin{equation}\label{eq:concentrate}
 \int_{\max_h |h(r)|>k^{-1/2}\log k} F_\beta(r)\dd r=o(\bI_B).
\end{equation}
Also, if \(r\) has centred normal law with precision \(B\)
(that is, covariance \(B^{-1}\)), then for any fixed \(C>0\)
and a sufficiently small fixed \(\eta=\eta(C)>0\),
\begin{equation}\label{eq:quartic}
 \EE \left[\one_{\{\max_\ell|\ell(r)|\le\eta\}}
           \exp\left(C\sum_\ell c_\ell\ell(r)^4\right)\right]
                                                \ll_C 1 .
\end{equation}
\end{lem}

\begin{proof}
Put \(z=B^{1/2}r\) and \(u_\ell=v_\ell/\sqrt{d_\ell}\).
We have
\[
   \sum_\ell c_\ell d_\ell u_\ell u_\ell^{\mathsf T}=I_d,\qquad
   \sum_\ell c_\ell d_\ell=d,\qquad
   \sum_\ell c_\ell d_\ell^2=O(1).
\]
The geometric Brascamp--Lieb inequality in the form of Ball
\cite[Example 1.6 and Proposition 2.8]{BCCT},
\cite[Lemma 4.2]{BRu} applies to these unit vectors with
weights \(c_\ell d_\ell\). For nonnegative \(f_\ell\) it gives
\[
  \frac1{(2\pi)^{d/2}}\int
    \prod_\ell f_\ell(u_\ell^{\mathsf T}z)^{c_\ell d_\ell}\dd z
  \le \prod_\ell\left(\int_\R f_\ell(t)
                        \frac{dt}{\sqrt{2\pi}}\right)^{c_\ell d_\ell}.
\]
Take \(f_\ell(t)=(1+\beta d_\ell t^2)^{-1/(2\beta d_\ell)}\).
By the beta integral and Stirling's formula each normalized
integral is \(1+O(\beta d_\ell)\), since
\(\max_\ell\beta d_\ell=o(1)\). This proves
\eqref{eq:integralbound}. For \eqref{eq:quartic} take
\[
 f_\ell(t)=\exp(-t^2/2+C d_\ell t^4)
                          \one_{\{\sqrt{d_\ell}|t|\le\eta\}}.
\]
If \(C\eta^2\le1/4\) the integrand is at most
\(e^{-t^2/2}+C d_\ell t^4 e^{-t^2/4}\). The same estimate of
the product proves \eqref{eq:quartic}.

For concentration let \(1\le\beta\le2\). Take independent
\(Y_\ell\sim\beta\chi^2_{c_\ell/\beta}\) and put
\(D=\sum_\ell Y_\ell v_\ell v_\ell^{\mathsf T}\).
The gamma transform gives
\[
 F_\beta(B^{-1/2}z)=\EE e^{-z^{\mathsf T}Dz/2},\qquad
                              \EE D=I_d .
\]
In particular the total integral divided by \(\bI_B\) is
\(\EE(\det D)^{-1/2}\). For two copies of the integration
variable with the \emph{same} \(D\), use
\[
 (1+x^2+y^2)^2\ge(1+2x^2)(1+2y^2).
\]
Indeed the difference is \((x^2-y^2)^2\). This bounds the
joint integrand after expectation by the product of two
\(F_{2\beta}\) factors. Hence
\begin{equation}\label{eq:replicate}
                    \EE(\det D)^{-1}\le e^{O(\beta)} .
\end{equation}

We next show
\begin{equation}\label{eq:fourtrace}
              \EE\Tr (D-I_d)^4\ll \beta^3/k .
\end{equation}
The centred \(Y_\ell\) have variance \(2\beta c_\ell\) and
fourth moment \(48\beta^3 c_\ell+12\beta^2 c_\ell^2\).
In the trace expansion an index occurring just once gives
zero. Terms with one index cost
\(O(\beta^3\sum c_\ell d_\ell^4)=O(\beta^3/k^2)\).
With two distinct indices \(\ell,j\) used twice each, the
trace of the four rank-one factors in any order is at most
\(d_\ell d_j(v_\ell^{\mathsf T}v_j)^2\). For alternating indices
this follows by Cauchy--Schwarz, and otherwise by equality.
Now
\[
        \sum_{\ell,j} c_\ell c_j(v_\ell^{\mathsf T}v_j)^2
                  =\Tr I_d^2=d.
\]
The cost is \(O(\beta^2/k)\), proving \eqref{eq:fourtrace}.

The event \(D\not\ge I_d/2\) has probability
\(O(\beta^3/k)\). Its contribution to the normalized integral
is \(o(1)\) by \eqref{eq:replicate} and Cauchy--Schwarz.
On its complement, normalizing the Gaussian integral at
each \(D\) gives covariance at most \(2I_d\) in the \(z\)
variable. The conditional probability of the region in
\eqref{eq:concentrate} is \(O(k^2 e^{-c\log^2 k})\) by the
variance assumption on the test forms. Multiply by the bound
for the total mass in \eqref{eq:integralbound}.
\end{proof}

\section{The volume with upper bounds on all margins}
\label{sec:volume}

Let \(s\) vary over a compact subset of \((0,\infty)\) and
write \(q=ks\), \(k\) an integer tending to infinity.
For \(\bP_k\) of Section~\ref{sec:dickman} put
\[
           I(k,s)=\int_{\bP_k}\prod_{i,j}
                           \frac{x_{ij}^{s-1}}{\Gamma(s)}\dd x_{ij}.
\]

\begin{prop}\label{prop:vol}
Uniformly for these \(s\),
\begin{equation}\label{eq:vol}
 I(k,s)\sim
 \frac{e^{k(q+2)+1/(3s)} (2/\pi)^k}
 {(q+2)^{kq}\sqrt{8(q+2)}(q+4)^{k-1}}.
\end{equation}
In particular \(I(k,1)=\gamma(k,\infty)\).
\end{prop}

\subsection{The two exceptional directions}

Use \(2k\) coordinates \(r_i\) and signs \(\epsilon_i=1\)
for \(1\le i\le k\), \(\epsilon_i=-1\) for \(k<i\le 2k\).
Write \(\sum_\times\) for a sum over \(1\le i\le k<j\le2k\).
To allow for a change in the curvature in the arithmetic
application, let \(D\) lie in a compact subset of
\((0,\infty)\) and set
\begin{equation}\label{eq:precision}
   r^{\mathsf T}\bB r=
    4\sum_i r_i^2+sD\sum_\times(r_i-r_j)^2 .
\end{equation}
The eigenvalues on the constant vector, on \(\epsilon\),
and on the remaining \(2k-2\) dimensions are respectively
\begin{equation}\label{eq:eigen}
    4,\qquad d_+=4+2qD,\qquad d_0=4+qD .
\end{equation}
Indeed expansion of the second sum gives zero on the constant
direction, \(2k\) on the sign direction and \(k\) on the
subspace of vectors of sum zero in each group.
For Lemma~\ref{lem:concentration} use \(2r_i,\ r_i-r_j\)
with the differences taken across the two groups.
They all have squared length \(O(1/k)\) after application of
\(\bB^{-1/2}\). For \(2r_i\) the squared projection on the
constant vector before that change is \(2/k\), and the
differences are orthogonal to it.

Let \(r\) be Gaussian of precision \(\bB\). The coordinates
\(r_i,-r_{k+j}\), \(1\le i,j\le k\), may be written as
\[
       r_i=A_i+v+t,\qquad -r_{k+j}=C_j+v-t,\qquad
       v=\frac{G}{\sqrt{2kd_+}},\quad t=\frac{G'}{\sqrt{8k}} .
\]
Here \(G,G'\) are independent standard real normals. Each of
\(A,C\) is obtained from a vector of \(k\) such normals by
subtracting the sample mean and dividing by \(\sqrt{d_0}\).
The two vectors and \(G,G'\) are independent of one another.

Along any sequence \(s\to s_0>0,\ D\to D_0>0\), set
\(h=s_0 D_0\). The law of large numbers
and the central limit theorem give
\[
 \sum A_i^2\to1/h,\qquad k\sum A_i^4\to3/h^2,\qquad
 k\sum A_i^3\ \toLaw\ \bN(0,6/h^3),
\]
the first two convergences being in probability. For the third
one, the centred cube sum of the original normals \(g_i\)
divided by \(\sqrt k\) differs from
\(k^{-1/2}\sum(g_i^3-3g_i)\) by a term tending to zero in
probability. The same holds for \(C\).
The unweighted cubic sum over the pairs is
\[
 \sum_\times (r_i-r_j)^3
   =k\sum A_i^3+k\sum C_i^3+
             6kv\big(\sum A_i^2+\sum C_i^2\big)+8k^2v^3 .
\]
The third term converges to \(6G/h^{3/2}\), the last
tends to zero. In the fourth power the terms involving \(v\)
are negligible. The two fourth power sums contribute
\(6/h^2\) in the limit and the product of second power
sums contributes another \(6/h^2\). Thus
\begin{align}
  \sum_\times(r_i-r_j)^3
       &\ \toLaw\ \bN(0,48/h^3),\notag\\
  \sum_\times(r_i-r_j)^4
       &\ \longrightarrow\ 12/h^2
                       \quad\text{in probability}.       \label{eq:cubic}
\end{align}
For the margin forms, \(\sum_i|2r_i|^3=o(1)\) in mean.
We will also use \(t=(2k)^{-1}\sum r_i\), \(u_i=r_i-t\).
By the same representation each of
\begin{equation}\label{eq:tightlist}
   \sqrt k\,t,\qquad\sum\epsilon_i r_i,\qquad
   \sum r_i^2,\qquad k\sum u_i^4,\qquad
                  k\sum\epsilon_i u_i^3
\end{equation}
is bounded in probability. In the last expression the two
centred vectors enter with the displacement \(v\) in both groups.

\subsection{Proof of Proposition~\ref{prop:vol}}

Take independent gamma variables of shape \(s\) and rate one
in the \(k^2\) cells, and add an independent exponential
variable of mean two to each of the \(2k\) margins.
At their common mean \(q+2\) the joint density of these margins
is
\begin{equation}\label{eq:slack}
       2^{-2k}e^{-k(q+2)}(q+2)^{kq}I(k,s).
\end{equation}
Indeed each cell occurs twice with coefficient \(1/2\) in
the exponent from the slack variables, cancelling its own
exponential density factor. Rescale every cell by \(q+2\).
The density obtained by integrating out the cells is
continuous at this point by dominated convergence.

Use Fourier variables \(r_i\) for rows and \(-r_j\) for
columns. The centred characteristic function is the product
of
\[
         e^{-ic_\ell\ell(r)}(1-i\ell(r))^{-c_\ell}
\]
over the cell forms \(r_i-r_j\) of weight \(s\) and the
margin forms \(2\epsilon_i r_i\) of weight one. Its modulus
is \(F_1\) of Section~\ref{sec:frame}, with matrix \(\bB\)
at \(D=1\). By Lemma~\ref{lem:concentration}
we can invert at zero and the integral outside
\[
                   \bC_k=\{\max_i|r_i|\le k^{-1/2}\log k\}
\]
costs \(o(\bI_\bB)\). Inside \(\bC_k\) the logarithm equals
\[
  -r^{\mathsf T}\bB r/2
       -\frac i3\sum_\ell c_\ell\ell(r)^3
       +\frac14\sum_\ell c_\ell\ell(r)^4+o(1).
\]
The remainder is uniform since \(k^2(k^{-1/2}\log k)^5=o(1)\).
Under the Gaussian law this region has probability tending
to one, and \eqref{eq:quartic} gives uniform integrability
after removal of the Gaussian density. By \eqref{eq:cubic}
the ratio of the integral to \(\bI_\bB\) tends along each
subsequence with limit \(s_0\) to
\(\exp(3/s_0-8/(3s_0))=\exp(1/(3s_0))\).
Divide by \((2\pi)^{2k}\) to recover the density.
Since \(\det\bB=8(q+2)(q+4)^{2k-2}\), comparison with
\eqref{eq:slack} proves \eqref{eq:vol}.

\section{The tilted Euler product at large orders}\label{sec:arith}

We now prove Theorem~\ref{thm:large}. In this and the following
sections \(q\to\infty\), \(q\log q\le C L\), with \(C>0\) fixed. Constants in
estimates in these sections may depend on \(C\).
The proof uses orders \(k\) immediately above and below \(q\).
We need relative precision on the moment itself. An error
\(o(1)\) on the logarithm of its \(2q\)-th root would be
insufficient.

\subsection{The point of evaluation}

Write
\[
  D(q,\rho)=\rho^{q^2}B(q,\rho)
     =(\rho\zeta(1+\rho))^{q^2}
       \prod_p (1-p^{-1-\rho})^{q^2}\EE|1-z_p|^{-2q}.
\]
It extends to \(\rho=0\) with \(D(q,0)=A(q)\). For fixed
\(q>0\) the product after extraction of zeta and its first
two logarithmic derivatives converge absolutely and locally
uniformly up to zero by expansion at the primes.
Consequently
\begin{equation}\label{eq:Delta}
  \Delta(q)=q^{-1}\partial_\rho\log D(q,0),\qquad
  \mu(q,\rho)=\sum_p(\log p)
                    \et_{q,\rho}^{p}\Re\frac{z_p}{1-z_p}.
\end{equation}
The first identity is continuous down to \(q=0\) with the
stated value, since \(\partial_\rho\log D=O(q^2)\) for
\(0<q\le1,\ 0\le\rho\le1\) by the same expansion. For
\(\rho>0\), \(B\) is a Dirichlet series with nonnegative
coefficients evaluated at \(1+\rho\), by the two binomial
series at every prime. Its logarithm is convex in \(\rho\),
so \(\mu+2/\rho\) is strictly decreasing from infinity to
zero. This gives existence and uniqueness in \eqref{eq:saddle}.

\begin{lem}\label{lem:arith}
At zero \(\Delta(q)=2q\log q+O(q)\). Uniformly along any
sequence with \(\rho\log q\to0\), \(\rho>0\), we have
\begin{align}
  \partial_\rho^2\log D(q,\rho)&=-(2+o(1))q^2\log^2 q,
                                                   \label{eq:curve}\\
           1-\tau(q,\rho)&=(2+o(1))\rho^2\log^2 q .
                                                   \label{eq:curvet}
\end{align}
Throughout the full range \(q\log q\le C L\), the solution
to \eqref{eq:saddle} satisfies \(\rho\asymp q/L\),
\(\rho L/q=e^{-\xi}+o(1)\), \(\tau=M_2(\xi)+o(1)\),
where \(\xi=2\rho\log q\).
\end{lem}

\begin{proof}
We first work with \(\rho\ge0\), \(\rho\log q=O(1)\).
This ensures \(q p^{-(1+\rho)/2}\gg1\) on \(p\le q^2\).
For \(p>q^2\) put \(r=p^{-(1+\rho)/2}\).
Uniformly in this range
\begin{align}
 \log\EE|1-z_p|^{-2q}&=q^2r^2+O(q^4 r^4),
                                                    \label{eq:largep}\\
 \et_{q,\rho}^{p}\Re\frac{z_p}{(1-z_p)^j}
           &=q r^2+O(q^3 r^4) \qquad(j=1,2).         \label{eq:largep2}
\end{align}
The error in \eqref{eq:largep} admits up to two derivatives
in \(\rho\) at the additional cost of a factor \(\log p\)
per derivative. In fact expand the density as
\((1-r e^{i\theta})^{-q}(1-r e^{-i\theta})^{-q}\).
Only even degrees survive integration. At \(r\le1/q\)
the terms from degree four on, with or without a factor
of the squared degree, are \(O((qr)^4)\), by bounding the
absolute sum at \(2/q\) for large \(q\). In the second
calculation one power of \(r\) is supplied without a factor
of \(q\). The normalizing denominator is \(1+O(q^2 r^2)\)
and at least one, proving the estimates.

For \(p\le q^2\) the two fractions in \eqref{eq:largep2} have
modulus \(O(1/\sqrt p)\). We also need
\begin{equation}\label{eq:smallpsecond}
  |\partial_\rho^2\log\EE|1-z_p|^{-2q}|
                       \ll q(\log p)^2/\sqrt p .
\end{equation}
The second derivative of the logarithm inside the expectation
satisfies this bound pointwise. One must add the tilted
variance of its first derivative. On \([-\pi,\pi]\) the
logarithm of the tilted density relative to its value at zero is
\[
       -q\log\left(1+\frac{2r(1-\cos\theta)}{(1-r)^2}\right)
\]
with \(r=p^{-(1+\rho)/2}\) as before. It lies between
\(-Cqr\theta^2\) and \(-cqr\theta^2\).
Here \(qr\gg1\), so \(\et_{q,\rho}^{p}\theta^4\ll(qr)^{-2}\)
by integration. The first derivative varies from its value
at zero by \(O(qr\theta^2\log p)\). Its variance is
\(O((\log p)^2)\), proving \eqref{eq:smallpsecond}.

By partial summation,
\(\sum_{p\le q^2}(\log p)^j/\sqrt p\ll q(\log q)^{j-1}\)
and \(\sum_{p>q^2}(\log p)^j/p^2\ll q^{-2}(\log q)^{j-1}\)
for \(j=1,2\). Thus in the first two derivatives of \(\log D\)
the leading terms come from the factors
\((1-p^{-1-\rho})^{q^2}\) for \(p\le q^2\).
The contribution of \(\log(\rho\zeta(1+\rho))\) before
multiplication by \(q^2\) is bounded with both derivatives.
At zero, \(\sum_{p\le q^2}(\log p)/(p-1)=2\log q+O(1)\),
giving the assertion on \(\Delta\).
For the second derivative the sum, after division by
\(-q^2\), is
\[
       \sum_{p\le q^2}\frac{(\log p)^2 p^{-1-\rho}}
                                      {(1-p^{-1-\rho})^2}
                         \sim 2\log^2 q ,
\]
by the prime number theorem and \(\rho\log q=o(1)\).
This proves \eqref{eq:curve}. For \eqref{eq:curvet} start with
\(\sum_p(\log p)^2 p^{-1-\rho}=\rho^{-2}+O(1)\), by
differentiating \(\log\zeta\). The same small primes are
removed to leading order, by \eqref{eq:largep2} and the
small prime bounds.
For the full range, suppose first that \(\rho\log q\) is
bounded. The estimates for the primes below \(q^2\) give
\(o(1)\) after normalization by \(\rho/q\) for \(\mu\)
and \(\rho^2/q\) for the sum in \eqref{eq:stau}.
Their contribution to \(\log B\) is
\(O(q\sum_{p\le q^2}p^{-1/2})=O(q^2/\log q)\).
For \(j=0,\ldots,5\) we use
\begin{equation}\label{eq:mprime}
 \rho^j\sum_{p>z}(\log p)^j p^{-1-\rho}
                =M_j(\rho\log z)+o(1),
                      \qquad z=q^2\ \text{or}\ q^{100}.
\end{equation}
This follows by partial summation with the prime number
theorem with exponential remainder. For instance in logarithmic
coordinates the weight \((\rho v)^j e^{-\rho v}\) has
bounded variation uniformly in \(\rho\), and the difference
between the prime reciprocal measure above \(z\) and
\(\dd v/v\) has cumulative error \(o(1)\) there.
Equations \eqref{eq:largep} and \eqref{eq:largep2} now give
\begin{equation}\label{eq:scale}
  \rho\mu/q=e^{-\xi}+o(1),\qquad \tau=M_2(\xi)+o(1),
  \qquad q^{-2}\log B(q,\rho)=M_0(\xi)+o(1).
\end{equation}
Testing \(\rho=2q/L\) gives \(\rho(\mu+2/\rho)<\rho L\)
for large \(q\). Testing \(\rho=cq/L\) for sufficiently
small fixed \(c=c(C)>0\) gives the reverse inequality.
The unique solution therefore has \(\rho\asymp q/L\) and
satisfies \eqref{eq:scale}. This proves the lemma.
\end{proof}

\subsection{Two parts of the product}

Henceforth use \(\rho\) from \eqref{eq:saddle}. Set
\[
   Y=100\log q,\quad y=e^Y,\quad \sigma=\rho/2,\quad
   a=\rho Y=O(1),\qquad P(t)=P_Y(\sigma+it).
\]
Here \(Y\) and \(P\) are local to the proof for large orders.
Write \(B_{\le y},B_{>y}\) for the corresponding factors of
\(B(q,\rho)\), and \(\mu_{\le y},\mu_{>y}\) for the parts of
the sum in \eqref{eq:Delta}. Use \(\qt\) with expectation
\(\et\) for the probability on the small primes with density
\(|P(0)|^{2q}/B_{\le y}\). Let \(k=\lfloor q\rfloor\) or
\(\lceil q\rceil\), \(s=q/k\). Define
\begin{align}
 m_j&=\rho^j\sum_{p>y}(\log p)^j p^{-1-\rho}
               =M_j(a)+o(1)\qquad(1\le j\le5),
                                                   \label{eq:mj}\\
 H&=\sum_{p\le y}(\log p)^2\et\Re\frac{z_p}{(1-z_p)^2},
       \quad \kappa=m_2,\qquad b=\rho^2 H/(2k).
                                                   \label{eq:bh}
\end{align}
Use \eqref{eq:mprime} for \eqref{eq:mj}. In particular
\(\kappa\gg1\). By \eqref{eq:largep2},
\begin{align}
     \rho\mu_{>y}&=q m_1+O(q^{-80}),\qquad
     q\tau=q\kappa+2kb+O(q^{-80}),\label{eq:match}\\
                 H&\asymp qY^2,\qquad b\asymp a^2. \label{eq:hsize}
\end{align}
Indeed the terms for \(p\le q^2\) in \(H\) cost
\(O(q\log q)\). For \(q^2<p\le y\), the leading sum
\(q\sum(\log p)^2 p^{-1-\rho}\) is \(\asymp qY^2\) since
\(a\) is bounded. The error is \(O(q\log q)\).
Here \(b\) denotes a scalar contribution to the curvature.
The matrix to be used in the inversion has the form
\eqref{eq:precision} with the single coefficient \(\tau\)
on the pairs, as shown in Section~\ref{sec:cell}.

\section{Interpolation with the small primes held fixed}
\label{sec:saddle}

Put \(\delta=q^{-4}\), and smooth the cutoff in \eqref{eq:pseudo}
by using \(\Phi((L-\log n)/\delta)\). Write \(S_\delta\)
for the resulting sum over all positive integers. Let
\(S_{\delta,s}\) have the additional multiplier
\(s^{\Omega_{>y}(n)/2}\), counting prime factors with
multiplicity above \(y\).
The holomorphic hypercontractive inequality of Weissler
\cite{Weiss}, in the Dirichlet polynomial form
\cite[Lemma 10]{BH}, bounds the \(v\)-norm of a dilation
of a polynomial by its \(u\)-norm for \(0<u\le v\) and
radius at most \(\sqrt{u/v}\). We use only \(2\le u\le v\).
With the small prime phases fixed, the coefficients in the
remaining variables are complex numbers. Apply the inequality
there, using \(2q\) and \(2k\) as the two norm indices.
We get
\begin{equation}\label{eq:sandwich}
 \EE_{\le y}\big(\EE_{>y}|S_{\delta,s}|^{2k}\big)^s
 \begin{cases}
    \le \EE |S_\delta|^{2q},& k=\lceil q\rceil,\\
    \ge \EE |S_\delta|^{2q},& k=\lfloor q\rfloor .
 \end{cases}
\end{equation}
For the second inequality the dilation is applied to
\(S_{\delta,s}\), removing its multiplier. The extension from
polynomials follows by absolute convergence for fixed \(X,q\).

\subsection{An integral in twice the integer order}

We will need a density which permits a common translation
of the frequencies. Define
\begin{equation}\label{eq:N}
    N=\int_\R |P(\rho t)|^{2q}\frac{dt}{\pi(1+t^2)},\qquad
             \dd \Qstar=\frac{N}{B_{\le y}}\dd\PP_{\le y}.
\end{equation}
The normalization follows by stationarity in \(t\), and
\(\Estar\) denotes expectation under \(\Qstar\).
The conditional moment gives the nonnegative random variable
\begin{equation}\label{eq:Udef}
  U=\frac{\EE_{>y}|S_{\delta,s}|^{2k}}
             {e^{k\rho L}N^{k/q}B_{>y}^{1/s}} .
\end{equation}
The left side of \eqref{eq:sandwich} is exactly
\begin{equation}\label{eq:Us}
                    e^{q\rho L}B(q,\rho)\Estar U^s .
\end{equation}
Use Fourier inversion on the line \(\sigma+it\), with the
factor \(e^{\delta^2(\sigma+it)^2/2}/(\sigma+it)\) for the
smoothed step. This is obtained by integration of a Gaussian
density, or by its bilateral Laplace transform. Use
\(t=\rho r_i\) in each of the \(2k\) copies, conjugating the
last \(k\) copies after inversion. With \(\epsilon_i\) and
\(\sum_\times\) as in Section~\ref{sec:volume}, put
\[
  \begin{aligned}
  W(r)&=N^{-k/q}\prod_{i\le k}P(\rho r_i)
           \prod_{j>k}\overline{P(\rho r_j)},\\
  K(r)&=\prod_{i=1}^{2k}
     \frac{\exp(\delta^2\rho^2(1/2+i\epsilon_i r_i)^2/2)}
                   {1+2i\epsilon_i r_i}.
  \end{aligned}
\]
Then
\begin{align}
 U&=\pi^{-2k}\int_{\R^{2k}}
      e^{i\rho L\sum_i\epsilon_i r_i}\,K(r)W(r)\bL(r)\dd r,
                                                \label{eq:Uint}\\
 \bL(r)&=\exp\left(s\sum_\times J(r_i-r_j)+O(q^4/y)\right),
                                                \label{eq:Llarge}\\
 J(v)&=\sum_{p>y}p^{-1-\rho}(e^{-i\rho v\log p}-1).
                                                \label{eq:Jlarge}
\end{align}
The error in the exponent can be complex and is uniform
over all real frequencies.

To verify these formulas first stop the Euler products at a
finite prime bound. At each \(p>y\) the total degrees on the
two sides have to match. The terms of common degree one
give \(s p^{-1-\rho}\sum_\times e^{-i\rho(r_i-r_j)\log p}\).
All degrees \(d\ge2\) together cost
\[
 \sum_{d\ge2}\binom{k+d-1}d^2(s/p^{1+\rho})^d
              \ll k^4/p^2 ,
\]
using \(\binom{k+d-1}d\le k^d\). Taking the logarithm costs
the same additional error. The subtracted terms in \(J\)
come from \(B_{>y}^{-1/s}\), since \(q^2/s=k^2s\).
The expansions converge absolutely at fixed \(\rho>0\),
uniformly in the frequencies. The small prime product is
bounded for fixed \(y\), and the smoothing factor has
Gaussian decay. Dominated convergence therefore gives
\eqref{eq:Uint} as the prime bound tends to infinity.
On the side of the sums use absolute convergence with
the smoothed weight.

\subsection{The precision needed for interpolation}

Use the matrix \(\bB\) of \eqref{eq:precision} with
\(D=\tau\), and put \(I_*=\pi^{-2k}\bI_\bB\).
For every fixed \(R>1\), writing \(\pstar=1+R/k\), we will show
\begin{equation}\label{eq:interpolategoal}
 \Estar U\sim e^{F(\xi)}I_*,
 \qquad \|U\|_{\pstar,\Qstar}\le(C_0+o_R(1))I_* ,
\end{equation}
where \(C_0\) is independent of \(R\).
The function
\[
                     f_*(p)=\log\Estar (U/\Estar U)^p
\]
is convex, with \(f_*(0)=f_*(1)=0\), taking the zeroth
power to be one. If \(s\ge1\), its value at \(s\) lies
between zero and \((s-1)f_*(\pstar)/(\pstar-1)\).
If \(s<1\), the bounds are reversed.
Since \(|s-1|\le1/k\) and \(F\) is bounded on compact
sets, the upper limit of \(f_*(\pstar)\) is bounded
independently of \(R\). Taking the limit in \(k\)
and then letting \(R\) grow proves
\begin{equation}\label{eq:sinterpolate}
                       \Estar U^s\sim(e^{F(\xi)}I_*)^s .
\end{equation}
We will thus need an upper bound within a constant factor at
\(\pstar\) and the precise leading coefficient only at one.

\section{Concentration in a common frequency interval}\label{sec:decay}

Write \(\qt_t\) for the probability of density
\(|P(\rho t)|^{2q}/B_{\le y}\) on the small primes,
with expectation \(\et_t\). Thus \(\qt_0=\qt\)
in the notation of Section~\ref{sec:arith}.
Use the logarithm \(X_0(t)+i\Theta(t)=\log P(t)\) given by
the prime series. We first estimate the effect of replacing
a fixed tilt by the mixture \eqref{eq:N}.

\subsection{Translation to the mean frequency}

For \(1\le j\le5\) the terms of \(X_0^{(j)}\) and
\(\Theta^{(j)}\) belonging to the prime \(p\) are
\(O_j((\log p)^j/\sqrt p)\) uniformly on the real axis.
Their means under any \(\qt_t\) are \(O_j(q(\log p)^j/p)\).
Use the trivial bound for \(p\le q^2\), and otherwise that
the density at \(p\) differs from one by \(O(q/\sqrt p)\)
and the original means vanish. In particular derivatives
of order \(j\) in the rescaled argument, as in \(X_0(\rho r)\),
have means \(O(q)\) and squared bounds summing to \(O(1)\),
since \(a=O(1)\). These latter estimates hold also under
the original law. Under \(\qt_0\) the means of \(X_0\)
and \(\Theta\) are even and odd respectively.

Put \(R_t=N/|P(\rho t)|^{2q}\). We have \(\et_t R_t=1\)
and for \(0\le d\le D\) with \(D\) fixed,
\begin{equation}\label{eq:trans}
          \et_t R_t^{-d/q}\le e^{O_D(\log q/q)}(1+t^2)^{d/q}.
\end{equation}
Indeed restrict the integral in \eqref{eq:N} to
\(|r-t|\le q^{-3}\) and use Jensen. This gives
\[
  R_t\gg q^{-3}(1+t^2)^{-1}
       \exp\left(2q\,\mathop{\rm avg}_{|r-t|\le q^{-3}}
                      (X_0(\rho r)-X_0(\rho t))\right).
\]
The average has mean \(O(q^{-2})\) and its independent
centred summands have squared bounds summing to \(O(q^{-6})\)
by the derivative estimates. The exponential inequality
for bounded summands proves \eqref{eq:trans}.
For \(|t|\le1\) and \(|d|\le D\) it follows also that
\(R_t^{d/q}=1+o(1)\) in every fixed positive moment norm
under \(\qt_t\), uniformly. Indeed the displayed lower bound
and Markov's inequality for \(R_t\) give convergence in
probability, and \eqref{eq:trans} and \(\et_t R_t=1\)
give bounded higher moments.

For a partition of the \(2k\) indices into groups \(E\),
write \(n=|E|\), \(t=n^{-1}\sum_{i\in E}r_i\) and
\(u_i=r_i-t\) in each group. H\"older with weights \(n/(2k)\)
bounds \(\|W(r)\|_{\pstar,\Qstar}\) by the product of
\begin{equation}\label{eq:group}
 G_E=\left(\et_t\left[R_t^{(q-k\pstar)/q}
            \prod_{i\in E}\left|
                \frac{P(\rho r_i)}{P(\rho t)}\right|^{2k\pstar/n}
                     \right]\right)^{n/(2k\pstar)} .
\end{equation}
To see the equality for each H\"older factor, in the
original density keep \(N^{1-k\pstar/q}\) and insert
\(|P(\rho t)|^{2q}\) when changing measure.
As \(R>1\), \(q-k\pstar\) is negative and bounded in
terms of \(R\).
For a singleton \eqref{eq:trans} gives
\begin{equation}\label{eq:single}
           G_{\{i\}}\le e^{O_R(\log q/q)}(1+r_i^2)^{O_R(1/k)}.
\end{equation}
For \(n\ge k\) we claim
\begin{equation}\label{eq:ge}
 G_E\le e^{O_R(\log q/q)}(1+t^2)^{O_R(1)}
       \exp\left(-\frac{\rho^2H}2\sum_{i\in E}u_i^2
                         +C_1 k\sum_{i\in E}u_i^4\right),
\end{equation}
where \(C_1\) is independent of \(R\) for large \(k\)
at fixed \(R\).

Indeed separate the two factors inside the expectation by
Cauchy--Schwarz and use \eqref{eq:trans} for the first.
By stationarity the logarithm in the second, before the
multiplier \(2k\pstar/n\), has the law under \(\qt_0\) of
\[
                 \sum_{i\in E}(X_0(\rho u_i)-X_0(0)).
\]
Its mean is \(-\rho^2 H\sum u_i^2/2+O(q\sum u_i^4)\)
by evenness and the fourth derivative bound, since
\(\et_0 X_0''(0)=-H\). In the centred sum the linear terms
cancel prime by prime. By the second derivative bounds the
sum of squared bounds for the centred contributions is
\(O((\sum u_i^2)^2)=O(k\sum u_i^4)\).
The exponential estimate and \(2k\pstar/n\le4\) for
large \(k\) give \eqref{eq:ge}.

\subsection{A bound on the differences at large primes}

The real part of \(J(v)\) in \eqref{eq:Jlarge} is nonpositive.
Since \(\sum_\times(r_i-r_j)^2\le2k\sum r_i^2\), half the
Gaussian decay in \(K(r)\) suffices to leave on each pair
the factor
\[
   h(v)=\exp\left(s\Re J(v)-\delta^2\rho^2v^2/(8k)\right)
                   \qquad(v=r_i-r_j).
\]
The following estimates hold also for \(s=1,\ k=\lceil q\rceil\).
We have
\begin{equation}\label{eq:nearJ}
       \Re J(v)\le-\kappa v^2/2+m_4 v^4/24 ,
\end{equation}
by the upper Taylor bound for cosine. Moreover,
for each fixed \(\eta,c_0>0\),
\begin{equation}\label{eq:longdecay}
   \sup_{|v|\ge\eta} h(v)\le e^{-c_\eta},\qquad
   \int_\R h(v)^l\dd v\ll_{c_0} k^{-1/2}
                         \quad(l\ge c_0 k)
\end{equation}
for some \(c_\eta>0\).

For a proof put \(w=\rho |v|\),
\(D_0=Y+10\log(2+w)\). On each interval
\([D,2D]\) in the variable \(\log p\), where \(D\ge D_0\),
\(wD\ge1\) and \(\rho D\) is bounded by a fixed constant,
the gain in \(-\Re J(v)\) is bounded below by a positive
constant. Indeed, the part where \(w\log p\) is within
\(\eps\) of a multiple of \(2\pi\) can be covered in this
variable by intervals of total length \(O(\eps D)\) and
individual lengths \(\min(1,\eps/w)\). The total length
bound uses \(wD\ge1\). For each interval the length in
the prime variable is at least the \(4/5\)-th power of its
left endpoint once \(q\) is large, by the choice of \(D_0\).
The Brun--Titchmarsh inequality at modulus one
\cite[(1.12), p.~121]{MV}, also recalled in \cite[(1), p.~1]{Yam},
bounds the sum of prime reciprocals there by \(O(1/D)\)
times its logarithmic length. Thus the cost of the cover is
\(O(\eps)\), whereas the full sum is \(\log 2+o(1)\).
Take \(\eps\) small and use \(p^{-\rho}\ge e^{-2\rho D}\)
outside this cover.

If \(|v|\ge\eta\) and \(w\le q^{10}\), take
\(D=\max(D_0,1/w)\). This proves the first bound of
\eqref{eq:longdecay} there, since \(\rho D\) is bounded
in terms of \(\eta,C\). For \(w>q^{10}\) use just the
Gaussian. For the integral, take successive doublings from
\(\max(D_0,1/w)\) up to \(1/\rho\) whenever possible.
Adding their gains gives, for some fixed \(c>0\),
\[
 h(v)\ll
       \big((1+|v|)^{-c}+(\rho D_0)^c\big)
                     \exp(-\delta^2 w^2/(8k)).
\]
Indeed the number of available intervals is at least
\(\log_2\min(|v|,1/(\rho D_0))-O(1)\) when the minimum
exceeds one. Here \(\log_2\) denotes the logarithm to base two.
For a fixed \(l_0\) with \(cl_0>2\) the integral of
\(h^{l_0}\) is at most polynomial in \(q\). In the second
term integrate in \(w\), retaining the factor
\(\rho^{cl_0-1}\), which is bounded even when \(1/\rho\)
grows faster than any power of \(q\).
Use the first bound of \eqref{eq:longdecay} on the remaining
power away from zero, and \eqref{eq:nearJ} near zero,
where \(\kappa\gg1\). This proves \eqref{eq:longdecay}.

\subsection{The cost of dispersion}

We claim
\begin{equation}\label{eq:outside}
 \int_{\R^{2k}\setminus\bC_k}|K(r)\bL(r)|
                     \|W(r)\|_{\pstar,\Qstar}\dd r=o_R(\bI_\bB).
\end{equation}
The same integral on \(\bC_k\) is at most
\((C_0+o_R(1))\bI_\bB\) for \(C_0\) independent of \(R\).
We may drop the factors \(e^{O(k\delta^2\rho^2+q^4/y)}=1+o(1)\)
from \eqref{eq:Uint}.

Here is a first bound for integrating over differences.
In a uniform spanning tree of the complete bipartite graph
on two groups of size \(k\), symmetry gives each edge
probability \((2k-1)/k^2\) of being present. Thus
\(\prod_\times h(r_i-r_j)^{1/2}\) is the geometric mean
over the trees of their products with exponent
\(k^2/(4k-2)\) on each edge. Bound it by the arithmetic mean.
The edge differences on one tree, together with a chosen
root coordinate, give coordinates of absolute Jacobian one,
by successively removing leaves. The differences therefore
cost at most
\begin{equation}\label{eq:tree}
                         (C_2/\sqrt k)^{2k-1}
\end{equation}
by \eqref{eq:longdecay}. For the integral over common
translations with the differences fixed, two factors
\((1+4r_i^2)^{-1/2+O_R(1/k)}\) suffice by Cauchy--Schwarz,
at bounded cost. Such factors remain after \eqref{eq:single}
and the denominators of \(K\), with total prefactor \(q^{O_R(1)}\).

Fix a small \(\eta>0\). If at least \(k^2/100\) pairs across
the groups have \(|r_i-r_j|>\eta\), the remaining half of
the product saves \(e^{-c k^2}\) by \eqref{eq:longdecay}.
This gives \(o_R(\bI_\bB)\) by \eqref{eq:eigen}.
Otherwise there is an index in the first group within
\(\eta\) of at least \(9k/10\) coordinates of the second.
One of these coordinates is itself within \(\eta\) of
at least \(9k/10\) coordinates of the first.
Let \(E\) consist of all indices within \(4\eta\) of the
first chosen coordinate. Put \(n=|E|\), \(h_0=2k-n\).
Then \(h_0\le k/5\). Every index outside \(E\) has at
least \(k/2\) opposite partners in \(E\) at distance at least
\(2\eta\). For each such outside variable take half the power
of these factors to save \(e^{-c k}\). Integrate the remaining
half by H\"older and \eqref{eq:longdecay} at cost \(O(1/\sqrt k)\).
In doing this one can fix the inside variables and choose as
partners the indices within \(2\eta\) of the first centre.
The singleton factor and its corresponding denominator cost
\(O(1)\) by \eqref{eq:single}. We have used no pair twice.

For the variables in \(E\) use the mean \(t\), and
\(u_i=r_i-t\) as in \eqref{eq:ge}, so \(|u_i|\le8\eta\).
Expansion and \(\sum_{i\in E}u_i=0\) give
\[
  \sum_{\substack{\times\\ i,j\in E}}(r_i-r_j)^2
            \ge (k-h_0)\sum_{i\in E}u_i^2 .
\]
Indeed the cross term is twice the square of the sum in
one group, and each group contains at least \(k-h_0\) indices.
Equations \eqref{eq:nearJ} and \eqref{eq:ge} thus give a
bound in these \(n-1\) centred coordinates of
\begin{equation}\label{eq:inside}
   \exp\left(-\tfrac12 D_E\sum u_i^2+C_3 k\sum u_i^4\right),
 \quad D_E=q\kappa+\rho^2 H-s\kappa h_0
                    =q\tau-s\kappa h_0+O(q^{-80}).
\end{equation}
Here \(D_E\gg k\) and \(C_3\) is independent of \(R\).
The remaining factors are bounded by
\[
   e^{O_R(\log q/q)}(1+t^2)^{O_R(1)}
                  \prod_{i\in E}(1+4r_i^2)^{-1/2}.
\]
The product is at most \(e^{-c n t^2}\) when \(|t|\le16\eta\),
by \(\sum r_i^2\ge nt^2\), and at most
\((1+t^2)^{-n/2}\) otherwise. Its integral with the extra
factors in the orthonormal coordinate \(\sqrt n\,t\)
is bounded by a constant independent of \(R\) for all
sufficiently large \(k\) at fixed \(R\).

On the centred hyperplane the quartic exponential in
\eqref{eq:inside} has bounded second moment under the
Gaussian of precision \(D_E\) restricted to \(\max|u_i|\le8\eta\),
if \(\eta\) is sufficiently small. To see this directly,
write \(z_i=\sqrt{D_E}\,u_i\). The coordinate vectors
projected on this hyperplane have squared length \(d=1-1/n\).
Once normalized they satisfy the geometric Brascamp--Lieb
identity with weights \(d\). Use the proof of
\eqref{eq:quartic} with one-variable functions
\(e^{-x^2/2+C_4 x^4/k}\one_{\{|x|\le8\eta\sqrt{D_E/d}\}}\)
and \(C_4\) large enough for \(2C_3 k d/D_E^2\le C_4/k\).
The normalized integrals are \(1+O(1/k)\) from above.
Thus the integral over the centred coordinates costs at most
\[
 C(2\pi/D_E)^{(n-1)/2}
       \le C e^{C h_0}(2\pi/(q\tau))^{(n-1)/2}.
\]
If \(h_0\ge1\), combine this with the outside factors.
By \eqref{eq:eigen}, the cost summed over all centres
and sets of outside variables, relative to \(\bI_\bB\), is
at most
\[
  C\sum_{1\le h_0\le k/5} 2k\binom{2k}{h_0}
        \left(C\sqrt{q\tau/k}\,e^{-ck}\right)^{h_0}=o(1).
\]
For \(h_0=0\) there is just one group and no need to count
centres. Outside \(\bC_k\), either \(\sqrt n\,|t|\) or
\(\sqrt k\max|u_i|\) exceeds \(\tfrac12\log k\).
The former range costs \(o(1)\) of the stated bound by the
estimates in \(\sqrt n\,t\). For the latter use the Gaussian
tail \(O(k e^{-c\log^2 k})\) and Cauchy--Schwarz in
\eqref{eq:inside}. This proves \eqref{eq:outside}. The same
calculation on the full group gives the claimed bound on
\(\bC_k\), completing the second assertion of
\eqref{eq:interpolategoal}.

\section{How the fluctuations restore the pair sums}\label{sec:cell}

It remains to compute the complex average in
\eqref{eq:Uint}. Take a subsequence on which \(\xi\) tends
to \(\xi_0\ge0\). The upper endpoint \(a=50\xi\) of
the rescaled small prime range then has a limit too.
Use \(t=(2k)^{-1}\sum r_i\), \(u_i=r_i-t\) and set
\[
                S_j=\sum_i u_i^j,\qquad
                  T_j=\sum_i\epsilon_i u_i^j .
\]
In this section \(o_{\PP}(1)\) refers to the Gaussian law
of \(r\) with precision \(\bB\) at \(D=\tau\).
In particular \(\sqrt k\,t,T_1,S_2,k S_4,k T_3\) are
bounded in probability by \eqref{eq:tightlist}, and
\(T_2=o_{\PP}(1)\) by the law of large numbers in each group.

\subsection{The derivatives of the short product}

Under \(\qt_0\) put, for \(1\le h\le4\),
\[
  Z_h=\rho^h\sum_{p\le y}(\log p)^h
                            \sum_{l\ge1}l^{h-1}z_p^l,\quad
  b_h=\et_0 Z_h/q,\quad \zeta_h=Z_h-q b_h .
\]
Here \(Z_h\) denotes a derivative in this section only.
It is \(i^h\) times the \(h\)-th derivative of
\(\log P(\rho r)\) at zero. The means are real and satisfy
\begin{equation}\label{eq:bhmom}
 b_h=M_h(\xi)-M_h(a)+o(1),\qquad
          qb_1=\rho\mu_{\le y},\qquad qb_2=\rho^2H .
\end{equation}
The pair \((\zeta_1,\zeta_2)\) has a centred circular
complex Gaussian limit, possibly zero, with
\begin{equation}\label{eq:bhcov}
        \et_0\zeta_i\overline{\zeta_j}=b_{i+j}+o(1),
             \qquad \et_0\zeta_i\zeta_j=o(1)
                                  \qquad(1\le i,j\le2).
\end{equation}
All fixed exponential moments of the moduli are bounded.

Indeed the mean contribution of \(p\le q^2\) is
\(O(\sum_{p\le q^2}p^{-1/2})=O(q/\log q)\) before
division by \(q\), since \(\rho\log p\) is bounded.
For the variance, the contribution at \(p\) varies by
\(O(|\theta|/\sqrt p)\) from its value at angle zero.
The angle estimate used for \eqref{eq:smallpsecond}
holds here since \(q p^{-(1+\rho)/2}\) is bounded below
for \(p\le q^2\). Thus the total variance on these primes
is \(O(\sum_{p\le q^2}1/(q\sqrt p))=o(1)\).
For \(q^2<p\le y\) use the expansion in
\eqref{eq:largep2}, valid also for the series with
\(l^{h-1}\) in place of \(1\) or \(l\).
In the covariance with conjugation the leading term before
the logarithmic weights is \(p^{-1-\rho}\), and in the
covariance without conjugation it is zero.
The errors are \(O(q^2/p^2)\), by expanding the two series
and the density through total degree two as in
\eqref{eq:largep}. Their sum is \(O(1/\log q)\).
This proves \eqref{eq:bhmom} and \eqref{eq:bhcov} by
\eqref{eq:mprime}. The largest centred summand tends to
zero by the factor \((\rho\log p)^h\) at each fixed prime
and the bound \(O(p^{-1/2})\) otherwise. The triangular
array central limit theorem applies. The exponential bounds
follow from the squared bounds in Section~\ref{sec:decay}.

\subsection{Averaging at the common frequency}

In \(\Estar W(r)\) change the law to \(\qt_t\), leaving the
factor \(R_t^{(q-k)/q}\). After translation to \(\qt_0\)
the exponent of the remaining product is
\begin{align*}
 Z={}&\sum_i \big(X_0(\rho u_i)-X_0(0)\big)
     +i\sum_i\epsilon_i\big(\Theta(\rho u_i)-\Theta(0)\big).
\end{align*}
The common phase cancels. Its mean is
\[
     \et_0 Z=-iq b_1 T_1-\frac{q b_2}2 S_2+
       \frac{i q b_3}6 T_3+\frac{q b_4}{24} S_4+
                             O\left(q\sum_i|u_i|^5\right)
\]
by the mean fifth derivative bound and parity.
In \(\bC_k\) this error is \(o(1)\) uniformly.
The centred part is
\[
 Z-\et_0 Z=
   -i(\Re\zeta_1)T_1-\tfrac12(\Re\zeta_2)S_2
                  -\tfrac i2(\Im\zeta_2)T_2 + E .
\]
The term in \(\Im\zeta_1\) vanishes by \(S_1=0\).
The independent centred contributions to \(E\) have squared
bounds summing to \(O((\sum|u_i|^3)^2)=o(1)\) uniformly
on \(\bC_k\), by the third derivative estimates.

On compact sets of \(T_1,S_2\) the exponentials of the
centred real parts have bounded moments of every fixed
order. We can thus remove the residual factor
\(R_t^{(q-k)/q}\) at cost \(o(1)\) after extracting
\(\exp(\et_0 Z)\), by Cauchy--Schwarz and \eqref{eq:trans}
and the convergence following it. The error \(E\) can be
removed in the same way, using
\(|e^z-1|\le |z|(1+e^{\Re z})\).
As \(T_2=o_{\PP}(1)\), the limiting Gaussian transform
\eqref{eq:bhcov} gives
\begin{equation}\label{eq:Wexp}
 \frac{\Estar W(r)}{\exp(\et_0 Z)}
   =\exp\left(-\frac{b_2}4 T_1^2
             +\frac{i b_3}4 T_1 S_2+\frac{b_4}{16} S_2^2\right)
                                                +o_{\PP}(1).
\end{equation}
The passage to varying bounded coefficients in the transform
uses the exponential bounds. Tightness permits removal of
the compact restrictions.

Here are the identities which account for all three terms
of \eqref{eq:Wexp}. Since the two groups have sums
\(T_1/2\) and \(-T_1/2\) in the \(u_i\) coordinates,
\begin{align}
 \sum_\times(r_i-r_j)^2 &= k S_2+T_1^2/2,\notag\\
 \sum_\times(r_i-r_j)^3 &= k T_3+3T_1 S_2/2,\notag\\
 \sum_\times(r_i-r_j)^4 &= k S_4+2T_1 T_3+
                                 3(S_2^2-T_2^2)/2 .     \label{eq:rejoin}
\end{align}
Since \(s=1+O(1/k)\), the mean terms of degrees two through
four and the transform in \eqref{eq:Wexp} give, to a relative
error \(o_{\PP}(1)\), the exponential with terms
\(-s b_2/2,\ i s b_3/6,\ s b_4/24\) times the respective
pair sums. We used \(T_1T_3=o_{\PP}(1)\).
The quadratic term on the sign direction would have been
different had we omitted the centred fluctuations.

\subsection{The Gaussian integral}

Expand the logarithm of \(\bL\) in \eqref{eq:Llarge}
through degree four. In \(\log K\) the smoothing terms are
uniformly \(o(1)\) on \(\bC_k\). The linear phase of the
integrand after averaging has coefficient
\[
           \rho L-2-q b_1-q m_1=O(q^{-80})
\]
on \(i T_1\), by \eqref{eq:saddle} and \eqref{eq:match}.
The quadratic term is \(-r^{\mathsf T}\bB r/2+o_{\PP}(1)\)
by \eqref{eq:match}, using the exact \(b_2\) and \(\kappa\).
The terms of degrees three and four from the denominators
are \(o_{\PP}(1)\). By \eqref{eq:mj}, \eqref{eq:bhmom}
and \eqref{eq:cubic}, those from the products are
\begin{equation}\label{eq:34}
       \frac{i s M_3(\xi)}6\sum_\times(r_i-r_j)^3
       +\frac{s M_4(\xi)}{24}\sum_\times(r_i-r_j)^4
                                            +o_{\PP}(1).
\end{equation}
The fifth order remainder from \(\bL\) is
\(O(k^2(k^{-1/2}\log k)^5)=o(1)\) uniformly on the region.

For the exchange of limit and integral let \(\bB_0\) have
eigenvalue 4 on the constant vector and \(4+q\tau\) on
its orthogonal complement. On \(\bC_k\), (i) the absolute
averaged integrand and (ii) the Gaussian density factor
times the exponential of the two main terms of \eqref{eq:34}
are both bounded by
\[
 C e^{-r^{\mathsf T}\bB_0 r/2}
                  \exp\left(C\sum_i r_i^4+C k\sum_i u_i^4\right).
\]
For (i) use \eqref{eq:ge}, \eqref{eq:inside} with the full
group, and \(\log(1+4r_i^2)=4r_i^2+O(r_i^4)\).
For (ii) use \(\bB\ge\bB_0\) and the difference bound
for fourth powers. Under precision \(\bB_0\) the last
exponential has bounded second moment on this region by
the centred hyperplane estimate after \eqref{eq:inside}
and the one-dimensional Gaussian estimate for \(t\), using
\(\sum r_i^4\ll\sum u_i^4+k t^4\).
The density ratio of the two normalized Gaussians uses just
the sign coordinate. In that coordinate the variance ratio
lies between \(1/2\) and \(2\). Thus events of probability
\(o(1)\) under either law have probability \(o(1)\) under
the other, by restricting the standardized coordinate to
a large compact interval. Also \(\bI_{\bB_0}\asymp\bI_\bB\).
It follows by uniform integrability under the first, broader
Gaussian that the two integrals, with their complex phases,
differ by \(o(\bI_\bB)\).

Now use \eqref{eq:cubic} with \(h=M_2(\xi_0)\),
and \eqref{eq:quartic} for the integral under precision
\(\bB\). The fourth power contributes \(M_4(\xi_0)/(2h^2)\)
in the exponent. The cubic contributes
\(-2M_3(\xi_0)^2/(3h^3)\) by the Gaussian transform.
This proves the first assertion of \eqref{eq:interpolategoal}
along each convergent subsequence, in view of
\eqref{eq:outside}.

\subsection{The smoothed moment}

By \eqref{eq:eigen}, for either choice of \(k\),
\begin{align*}
       (e^{F(\xi)} I_*)^s
        &= e^{s F(\xi)}\left(\frac2\pi\right)^q
                          \left(\frac{d_0^{1-k}}{2\sqrt{d_+}}\right)^s\\
        &\sim e^{F(\xi)-4/\tau}
                  \left(\frac{2}{\pi q\tau}\right)^q\sqrt{q\tau/8}.
\end{align*}
Indeed \((d_0/(2\sqrt{d_+}))^s\sim\sqrt{q\tau/8}\)
since \(s=1+O(1/k)\), and \((1+4/(q\tau))^{-q}\sim e^{-4/\tau}\)
since \(\tau\gg1\). Equations \eqref{eq:sandwich},
\eqref{eq:Us} and \eqref{eq:sinterpolate} prove
\eqref{eq:sfinal} with \(\EE |S_\delta|^{2q}\) on the left.

\section{The sharp cutoff and the two transitions}\label{sec:shift}

\subsection{Returning to the original polynomial}

We show that the change of norm is \(o(1/q)\) relative
to the norm of the smoothed sum. At \(k=\lceil q\rceil\),
monotonicity of norms, followed by positivity in the
integer expansion, gives
\begin{equation}\label{eq:errorlarge}
 \|S(L)-S_\delta\|_{2q}
  \le \left\|\sum_{n\ge1}\frac{f(n)}{\sqrt n}
                 \exp\left(-\frac{(L-\log n)^2}{2\delta^2}\right)
                                                    \right\|_{2k}.
\end{equation}
Indeed, the displayed weight dominates the absolute difference
of the two cutoffs. Positivity is used only after passage to
the integer order.

Apply the same inversion to the right side, now with no
dilation. The Gaussian weight replaces the factors
\((1+2i\epsilon_i r_i)^{-1}\) and their constant multipliers
by a constant times \(\delta\rho\) for each index, leaving
the exponential part of \(K\) unchanged. H\"older and stationarity
bound the expectation of the product of small factors by
\(B_{\le y}(k,\rho)\) in modulus. By \eqref{eq:Llarge} and \eqref{eq:tree}
at \(s=1\) the integral over the differences costs at most
\((C_2/\sqrt{k})^{2k-1}\), using half the product of the
factors \(h\) and discarding the rest. The reserved Gaussian
on the root coordinate has integral \(O(1/(\delta\rho))\).
Taking the \(2k\)-th root gives the upper bound
\begin{equation}\label{eq:errorroot}
   C e^{\rho L/2} B(k,\rho)^{1/(2k)}
                     k^{-1/2}(\delta\rho)^{1-1/(2k)} .
\end{equation}

The difference
\[
             \frac{\log B(k,\rho)}{2k}
                           -\frac{\log B(q,\rho)}{2q}
                  \le \tfrac12\log(1/\rho)+O(\log Y)
\]
follows for the large primes from \eqref{eq:largep} and
\(\sum_{p>y}p^{-1-\rho}=\log(1/(\rho Y))+O(1)\).
For the small primes,
\(0\le \log B_{\le y}(v,\rho)\ll v^2\log Y\) by centring
the logarithm and the bounded summand estimate. By convexity
the derivative is \(O(q\log Y)\) for \(q\le v\le q+1\),
using the bound up to \(2q\). This gives the stated cost.
By the smoothed equivalent the ratio of \eqref{eq:errorroot}
to \(\|S_\delta\|_{2q}\) is at most
\[
           C Y^C(\delta\rho)^{1-1/(2k)}\rho^{-1/2}=o(1/q)
\]
since \(\delta=q^{-4}\), \(Y=100\log q\) and \(\rho\to0\).
The triangle inequality now proves \eqref{eq:sfinal}.

Write \(x e^x=2q\log q/L\). By \eqref{eq:scale} and
\eqref{eq:saddle} we have \(\xi e^\xi\sim x e^x\).
Thus \(\xi/x\to1\), also when \(x\to0\), by monotonicity
of both factors. In particular
\(|M_0(x)-M_0(\xi)|\le|\log(x/\xi)|=o(1)\).
Taking logarithms in \eqref{eq:sfinal} and using
\eqref{eq:scale} proves \eqref{eq:transitionlog}.

\subsection{Expanding around zero}

For the rest of this section suppose \(q\log q=o(L)\).
Then \(\rho\sim q/L\), \(\tau\to1\) and \(F(\xi)\to1/3\).
Write \(\tau=\tau(q,\rho)\) and
\[
       G(q)=e^{-5/3}\sqrt{q/8}
             (e/q)^{q^2}\big(2/(\pi q)\big)^q,
       \qquad \rho_0=\frac{q+2}{L+\Delta(q)} .
\]
By Lemma~\ref{lem:arith} and Taylor's formula,
\begin{align}
 \log D(q,\rho)&=\log A(q)+q\Delta(q)\rho
                      -(1+o(1))q^2\rho^2\log^2 q,\notag\\
  \rho/\rho_0&=1+O(\rho^2\log^2 q),\qquad
               q\log\tau=O(q\rho^2\log^2 q).         \label{eq:rho0}
\end{align}
For the second assertion use
\(L=(q+2)/\rho-q^{-1}\partial_\rho\log D\)
and \eqref{eq:curve}. Replacing \(\rho\) by \(\rho_0\) in
\[
         q\rho(L+\Delta(q))-q^2\log\rho
\]
changes this expression by
\(O(q\rho^2\log^2 q+q^2\rho^4\log^4 q)\), since the coefficient
of the relative displacement in the linear term is \(2q\).
At \(\rho_0\) the expression is
\[
              q^2\log(L+\Delta(q))+q^2(1-\log q)+2+o(1)
\]
by expansion of \(\log(1+2/q)\).
Equation \eqref{eq:sfinal} and \eqref{eq:rho0} therefore give
\begin{equation}\label{eq:precompare}
  \log\frac{\mathcal M_q(X)}
              {A(q)G(q)(L+\Delta(q))^{q^2}}
       =-(1+o(1))q^4\log^2 q/L^2+o(1).
\end{equation}

To identify \(G(q)\), take any sequence of real \(q\)
tending to infinity. For each of these orders choose \(X\)
large enough that \(q^3\log q/L\to0\) along the sequence and
\(\mathcal M_q(X)/(A(q)\gamma(q,\infty)L^{q^2})\)
is within \(1/q\) of one by Theorem~\ref{thm:mom}.
Then \eqref{eq:precompare} gives
\(\gamma(q,\infty)\sim G(q)\). This proves
\eqref{eq:largegamma} for the full real parameter and
completes Theorem~\ref{thm:large}.

Finally \eqref{eq:precompare} gives \eqref{eq:break2}.
Adding \(q^2\log(1+\Delta(q)/L)\) gives \eqref{eq:break1}
since \(\Delta(q)\sim2q\log q\) and \(q\log q=o(L)\).
This proves \eqref{eq:firstexample}. In the range of
\eqref{eq:allorders} use \eqref{eq:break2} along sequences
tending to infinity, and Theorem~\ref{thm:mom} along bounded
sequences, where the shift changes the answer by \(1+o(1)\).
This proves Corollary~\ref{cor:transition}.

\section{How small primes determine the fraction of the maximum}
\label{sec:one}

We turn to the last question in Section~\ref{sec:results}.
Here and below \(q\) is no longer restricted by \(q\log q\le C L\).
We first prove \eqref{eq:sup} directly, then prepare an
estimate that will give much finer information even when
the right side tends to zero.

\subsection{Discarding the largest primes}

Write \(P^+(n)\) and \(P^-(n)\) for the largest and smallest
prime factor, with \(P^+(1)=1\) and \(P^-(1)=\infty\).
For \(m\ge2,\ x>0\) put
\[
  A(x,m)=\frac{1}{2\sqrt{x}}\sum_{\substack{n\le x\\P^+(n)\le m}}
                                   n^{-1/2},\qquad
  g(x)=\frac{1}{2\sqrt{x}}\sum_{n\le x} n^{-1/2}.
\]
Thus \(0\le A(x,m)\le g(x)\le1\), and \(g(x)=1+O(x^{-1/2})\)
for \(x\ge1\). Factor each integer uniquely as \(nd\)
with \(P^+(n)\le m<P^-(d)\). In \(S(L)/(2\sqrt X)\) group
the terms with a given \(d\), keeping \(f(d)\) outside.
Conditional on the primes up to \(m\) the resulting
coefficient has modulus at most \(A(X/d,m)/d\). For \(d>1\)
use the bound preceding \eqref{eq:smoothcost} with
\(k=\lceil q\rceil\). For \(1\le q\le C m\) this gives
\begin{equation}\label{eq:rough}
 \frac1{4X}\left\|\sum_{\substack{n\le X\\P^+(n)>m}}
                      \frac{f(n)}{\sqrt n}\right\|_{2q}^2
  \le \prod_{p>m}(1-p^{-2})^{-k}-1\ll_C\frac{q}{m\log m}.
\end{equation}
Indeed, use the Dirichlet series of \(\tau_k\) at two and
\(\sum_{p>m}p^{-2}\ll 1/(m\log m)\).

Take \(m=q\), first along any sequence with \(L/\log q\to u\)
finite. By Dickman's theorem \cite{Dick}, in the form
\cite[(1.1)]{Gor}, and partial summation,
\(A(X,q)\to\dick(u)\). For this use the counting result
at \(aX\) for each fixed \(0<a\le1\), with the number
of all integers as majorant, or use \(g(X)\) if \(q\ge X\).
This gives the upper bound. For the lower bound project
onto the primes up to \(q\) by conditional expectation.
On the event that the arguments at all primes up to
\(\min(q,X)\) have modulus at most \(L^{-2}\), the real part
of the projection divided by \(2\sqrt X\) is at least
\((1-O(L^{-2}))A(X,q)\), since there are at most \(L/\log2\)
factors with multiplicity. The probability of this event to the
power \(1/(2q)\) is at least \(\exp(-O(\log L/\log q))\to1\).

If \(L/\log q\to\infty\), bound the norm from above by
\(N_{X^\eps}\) for any fixed \(\eps>0\), then let \(\eps\downarrow0\).
The limit \(\dick(+\infty)=0\) follows also from
\(u\dick(u)=\int_{u-1}^u\dick(v)\dd v\) for \(u\ge1\).
This argument along sequences proves the uniformity in
\eqref{eq:sup}. The assertion on \(\liminf\log q/L\)
also holds if orders below two are allowed, by monotonicity.

\subsection{Two comparisons at integer orders}

For the sharper estimates we need to replace a set of phases
by one and retain a bound in both directions. Let \(S^{(m)}\)
be \(S(L)\) with \(f(p)\) replaced by one at all primes
\(p\le m\). For a positive integer \(k\) and
\(0<\delta<1\), \(L\delta=o(1)\), we have
\begin{equation}\label{eq:align}
 0\le \log\|S^{(m)}\|_{2k}-\log N_k
     \ll L^2\delta^2+\pi(m)\log(\pi/\delta)/k .
\end{equation}
The first inequality follows by expanding the moment.
All terms that used to survive integration still do,
and all coefficients are nonnegative. For the second,
restrict the small phases to arcs \(|\arg f(p)|\le\delta\)
and use Jensen on these arcs with the other phases fixed.
The averaged coefficients are real by symmetry and at least
\(1-O(L^2\delta^2)\) times the aligned ones. Use positivity
in the remaining variables and the cost of the arcs.

The next comparison treats the cutoff in a single factor.
For any set of primes \(\bP\), let \(0<r_p\le p^{-1/2}\)
with \(\sum_{\bP}r_p^2<\infty\). Write \(r(n)\) for the
completely multiplicative extension supported on integers
with primes in \(\bP\), and set
\[
     U=\prod_{p\in\bP}(1-r_p f(p))^{-1},\qquad
     B_U=\EE |U|^{2k}.
\]
The product converges in every fixed positive moment norm.
Indeed for even moments the orthogonal expansion gives
convergent Euler products by the square summability, and
the norm of a tail product minus one tends to zero by the
same expansion. All limits here are taken at fixed parameters.

\begin{lem}\label{lem:row}
On two lists of \(k\) positive integers with the same product
\(m\), give each pair of lists probability \(r(m)^2/B_U\).
Let \(D_1\) be the first entry of the first list, and
\(R_p\) the exponent of \(p\) in \(D_1\). Denote this law
and expectation by \(\PP_1,\EE_1\). For any finitely
supported sequence \(c_n\ge0\),
\begin{equation}\label{eq:dual}
 \EE_1 c_{D_1}\le
     \frac{\|\sum_n c_n r(n) f(n)\|_{2k}}{\|U\|_{2k}}
                      \le \sup_n c_n .
\end{equation}
The \(R_p\) for \(p\in\bP\) are independent. If
\(\et^p\) denotes expectation at \(p\) with density
proportional to \(|1-r_p f(p)|^{-2k}\), then
\begin{equation}\label{eq:Rtail}
   \PP_1(R_p\ge l)=r_p^l\et^p\Re(f(p)^l)
        \ll r_p^l\min(1,kr_p)\qquad(l\ge1),
\end{equation}
with a matching lower bound for \(l=1\).
\end{lem}

\begin{proof}
Normalization and independence follow by expanding
\(\EE|U|^{2k}\) and factoring at the primes.
The upper bound follows by positivity at integer order.
For the lower bound, replace just one \(U\) in the expansion.
By orthogonality
\[
  \EE\left[\left(\sum c_n r(n)f(n)\right)\overline U
                            |U|^{2k-2}\right]=B_U\EE_1 c_{D_1}.
\]
Apply H\"older. Restricting the first series instead to
multiples of \(p^l\) replaces that \(U\) by \(r_p^l f(p)^lU\),
which proves the equality in \eqref{eq:Rtail} by symmetry.

Write \(r=r_p\). If \(kr\le1\) the normalized density differs
from one by \(O(kr)\), proving the upper bound. Its first
Fourier coefficient is \(\gg kr\) by retaining the linear
term of the absolutely positive expansion of the unnormalized
density and using that the total mass is \(O(1)\).
For \(kr>1\) use the trivial upper bound. The mean of
\(\cos\theta\), \(\theta=\arg f(p)\), under this density
is nondecreasing in \(r\). Indeed its derivative is a
covariance with \(2k(\cos\theta-r)/(1-2r\cos\theta+r^2)\),
an increasing function of \(\cos\theta\). The value at
\(r=1/k\) therefore gives the lower bound. These arguments
for the angular estimates apply also to real \(k\ge2\).
\end{proof}

\section{Between the two scales of the order}\label{sec:interior}

In this section assume
\begin{equation}\label{eq:interior}
  q\log q/L\to\infty,\qquad \log q=o(L).
\end{equation}
Throughout the section write
\[
  W=\log q,\quad u=L/W,\quad v=\log u,\quad d=W-v,
       \qquad j_*=\frac{W}{W+v}.
\]
Thus \(v,d\to\infty\). Define for \(1/2<j<1\)
\[
 R(a)=I_0'(2a)/I_0(2a),\qquad
 \bJ(j)=\int_0^\infty x^{-j}R(x^{-j})\dd x .
\]
The two ends of this integral will both matter.
Expansion at zero and the Gaussian angular bound at infinity
give \(R(a)=a+O(a^3)\) at zero and \(R(a)=1+O(1/a)\)
at infinity. For the latter, the density proportional to
\(e^{2a\cos\theta}\) has mean square angle \(O(1/a)\).
The derivative of the angular mean of \(\cos\theta\)
is twice its variance. Thus \(R\) is increasing and
\begin{equation}\label{eq:Jinterior}
 \bJ(j)=\frac{1}{1-j}+\frac{1}{2j-1}+O(1),
 \qquad \frac12\int_0^\infty\log I_0(2x^{-j})\dd x=j\bJ(j).
\end{equation}
The second identity follows by parts. With \(Z=\Re f(2)\)
the right side equals \(2^{1/j-1}G_Z(j)/j\) in the notation
of \cite[(1.5)]{Lam}.

\begin{thm}\label{thm:interior}
Under \eqref{eq:interior} put
\[
  \bE(q)=\min_{\rho>0}
        \left(\frac{\rho L}{2}+\frac{\log B(q,\rho)}{2q}\right)-\log W,
       \qquad r(q)=u j_*(1-j_*).
\]
Then
\begin{align}
  \log N_q&=\bE(q)+O(v),\label{eq:intermin}\\
  \log N_q&=\frac{L}2\frac{W-v}{W+v}
     -j_*^2u\left(\log\frac{W}{\bJ(j_*)}-1\right)+o(u).
                                      \label{eq:interexp}
\end{align}
Moreover, with \(X\) held fixed in the differentiation,
\begin{equation}\label{eq:interslope}
                 \frac{d\bE(q)}{d\log q}\sim r(q).
\end{equation}
\end{thm}

Since \(W/\bJ(j_*)\asymp\min(d,v)\), this gives
\[
     \log N_q\sim\frac{L}2\frac{W-v}{W+v},\qquad
     \log\frac{M_X}{N_q}\sim\frac{Lv}{W+v}.
\]
In particular we obtain the example \(q=L^a,\ a>1\) in
Section~\ref{sec:results}. When \(W/v^2\to\infty\), we have
\(\log(M_X/N_q)=u(v+\log v-1+o(1))\).
We retain \(-\log W\) in \eqref{eq:intermin} even for
arbitrarily slow growth of \(u\).

\subsection{Locating the minimum}

The minimum is taken at the unique solution of
\(\mu(q,\rho)=L\), by \eqref{eq:Delta} and strict convexity
of \(\log B\) in \(\rho\). Strictness follows from the
positive coefficients at both 1 and 2. Put
\[
 j=(1+\rho)/2,\quad \beta=1-j,\quad y=q^{1/j},\quad
 Z=\log y=W+a,\quad a=\beta Z,\quad \rho Z=W-a.
\]
We will always have \(0<a<W\). To see this, test \(a\)
between \(v/2\) and \((W+v)/2\). In this interval
\(a,W-a\to\infty\). For \(r_p=p^{-j}\) the estimates in
the proof of Lemma~\ref{lem:row} give
\begin{equation}\label{eq:localresponse}
  \et_{q,\rho}^p\Re\frac{z_p}{1-z_p}
                    \asymp \min(r_p,qr_p^2).
\end{equation}
For the lower bound retain the first term of the geometric
series, the higher Fourier coefficients being nonnegative.
For the upper bound use \(\sum_{l\ge1} r_p^l\ll r_p\)
and the density bound when \(qr_p\le1\).
By partial summation, for \(h=1,2,3\),
\begin{equation}\label{eq:respsum}
  \sum_p(\log p)^h\min(r_p,qr_p^2)
      \asymp Z^{h-1}e^a\left(\frac1\beta+\frac1\rho\right).
\end{equation}
Indeed, for \(p\le y\) the corresponding integral in
\(s=\log p\) is \(\int_{\log2}^Z s^{h-1}e^{\beta s}\dd s\).
For \(p>y\) it is \(q\int_Z^\infty s^{h-1}e^{-\rho s}\dd s\).
Use \(\beta Z,\rho Z\to\infty\) and \(q e^{-\rho Z}=e^a\).

Thus \(\mu\asymp e^a W/\min(a,W-a)\), below \(L=uW\)
at the lower endpoint and above it at the upper one.
At the solution,
\begin{equation}\label{eq:alocate}
                    a=v+\log\min(d,v)+O(1).
\end{equation}
In fact \(a-v=\log\min(a,W-a)+O(1)\) first shows
\(a-v\to\infty\), then \(a-v\le\log d+O(1)\)
and \(a-v\le\log a+O(1)\). Hence
\(a\sim v\) and \(W-a\sim d\), as required.

\subsection{A lower bound from one entry near the cutoff}

First take \(q=k\) integral. Use Lemma~\ref{lem:row} with
all primes and \(r_p=p^{-j}\). Put \(D=\log D_1\).
Equations \eqref{eq:Rtail} and \eqref{eq:Delta} give
\[
  \EE_1 D=\mu=L,\qquad \Var_1 D\asymp LW,\qquad
  \sum_p(\log p)^3\EE_1 |R_p-\EE_1 R_p|^3\ll LW^2.
\]
For the last two estimates use \eqref{eq:respsum}
and the geometric upper bound on the tails.
The lower bound for each variance follows from
\(\PP_1(R_p=0)\ge1-r_p\gg1\) and \eqref{eq:Rtail} at \(l=1\).
The Berry--Esseen error is \(O(u^{-1/2})\), by truncation
and convergence of the moments. For a sufficiently large
fixed integer \(A\) it follows that
\[
      \PP_1(L-(A+1)W\le D\le L-W)\gg u^{-1/2}.
\]
Indeed the Gaussian mass is at least \(cA/\sqrt u\)
for sufficiently large \(u\), with \(c\) independent of \(A\).

We narrow this interval to width one by inserting a fixed
number of prime factors. Let \(h=4(A+1)\), and restrict the
event above by requiring \(R_p\le l_0\) for
\[
                    W/(3h)\le\log p\le W/2 .
\]
For \(l_0\) large in terms of \(h\) the lost probability
is \(o(u^{-1/2})\) by summing \(p^{-(l_0+1)/2}\) and using
\(u\le q\). For any remaining entry put \(g_0=L-D\).
Choose \(h-1\) primes with logarithms within \(W/(4h^2)\)
of \(g_0/h\), then a last prime making the sum of the \(h\)
logarithms lie in \([g_0-1,g_0]\). All lie in the prescribed
range for large \(W\). The sum of the reciprocals of the
products of these primes is \(\gg 1/W\) by the prime
number theorem. Each of the first \(h-1\) intervals contributes
a bounded positive amount and the last contributes \(\gg1/W\).

For every \(l\le l_0+h\) in this range of primes,
\(\PP_1(R_p=l+1)/\PP_1(R_p=l)\gg r_p\ge1/p\).
Indeed \(kr_p\to\infty\) uniformly, so the angular density
concentrates at zero by the Gaussian estimate in the proof
of \eqref{eq:smallpsecond}. Subtracting two tails in
\eqref{eq:Rtail} gives \(\PP_1(R_p=l)\asymp r_p^l\).
Independence gives the product of the insertion bounds,
including repeated insertions. Each final entry has at most
\(3hu\) prime factors in the range, counted with multiplicity.
It therefore occurs at most \((3hu)^h\) times, by reading
off an ordered list of removed factors. We conclude that
\begin{equation}\label{eq:fill}
                  \PP_1(L-1\le D\le L)\gg\frac1{W u^{h+1}} .
\end{equation}
Use \eqref{eq:dual} with \(c_n=n^{\rho/2}\one_{\{n\le X\}}\).
This proves the lower bound in \eqref{eq:intermin}, and
also the upper bound if \(W\le u^4\), since then
\(\log W\le4v\).

\subsection{The upper bound when the order is much larger}

Suppose \(W>u^4\), so \(j\to1\), and take
\(M=q\exp(6uv)\). By \eqref{eq:rough} the contribution of
integers with a prime above \(M\) has norm
\(O(\sqrt X e^{-3uv})\). We claim
\begin{equation}\label{eq:prodcomp}
   W\ll B(q,\rho)^{1/(2q)},\qquad
   \prod_{p\le M}(1-p^{-j})^{-1}\ll B(q,\rho)^{1/(2q)} .
\end{equation}
For \(p\le y\), the logarithm of the local moment differs from
\(-2q\log(1-r_p)\) by \(O(\log(2+qr_p))\) by the same
angular comparison. The error summed and divided by \(2q\)
is \(O(y/(qZ))=O(e^a/W)=o(1)\), by summing
\(1+\log(y/p)\) over \(p\le y\) and using \eqref{eq:alocate}.
This proves the first assertion by Mertens' product formula.
On \(y<p\le M\) the sum of \(p^{-j}\) is
\(O(uv e^a/W)=o(1)\), since \(\beta\log M=a+o(1)\).
This proves \eqref{eq:prodcomp}. In particular the discarded
norm is negligible since
\((1-\rho)L/2=La/(W+a)\sim uv\).

Bound the remaining sum deterministically. The part up to
\(\sqrt X\) costs at most \(2X^{1/4}\). Above this insert
\(2\log n/L\), then use \(\log n=\sum_{p^l\mid n}\log p\).
For \(z\ge1\),
\[
  \sum_{\substack{p\le M,\ l\ge1\\p^l\le z}}
              \frac{\log p}{p^{l/2}}\ll z^{\rho/2}M^\beta .
\]
Indeed the \(l=1\) contribution is \(O(\min(z,M)^{1/2})\)
and the rest is \(O(1+\log z)\), with \(\rho\to1\).
Summing over \(p^l\) first at \(z=X/m\) leaves the bound
\[
      \ll \frac{e^{\rho L/2}M^\beta}L
                   \prod_{p\le M}(1-p^{-j})^{-1}.
\]
As \(M^\beta\asymp uv\), this proves the required upper
bound by \eqref{eq:prodcomp}.

\subsection{An expansion uniform at both ends of the strip}

We prove, at the minimizer and also at the same \(\rho\)
with \(q\) replaced by a fixed multiple and \(y,Z,a\)
adjusted accordingly,
\begin{align}
  \mu(q,\rho)&=(1+o(1)) e^a\bJ(j),                  \label{eq:muinter}\\
  \frac{\log B(q,\rho)}{2q}
       &=\log W+\frac{e^a}{Z}j\bJ(j)+o(u).         \label{eq:logBinter}
\end{align}
Here \(e^a\bJ(j)\asymp L\) by \eqref{eq:Jinterior},
\eqref{eq:respsum} and the bounded displacement of \(Z\)
under such a change of order. We use \(u=L/W\) with either
choice, as the two values are equivalent.

For \eqref{eq:muinter}, replace the response in
\eqref{eq:localresponse} by \(r_p R(qr_p)\).
The error is \(O(r_p^2+qr_p^3)\) by replacing
\(\Re(z_p/(1-z_p))\) by \(r_p\cos\theta\) and the angular
density by the one proportional to \(e^{2qr_p\cos\theta}\).
The log densities before normalization differ by \(O(qr_p^2)\),
so the distance in total variation is \(O(\min(1,qr_p^2))\).
Below \(y^{3/4}\) use just the bound \(O(r_p)\) for
both responses, at cost \(O(e^{3a/4}/\beta)=o(e^a\bJ(j))\)
with the logarithmic weight. On \([y^{3/4},y]\) use
\(qr_p^2\le q^{-1/2}\), and above \(y\) the error is
\(O(q^{-1})\) times \(qr_p^2\).
The prime number theorem with weight \(\log p\)
replaces the remaining sum by the integral in \(\dd p\)
with relative error \(o(1)\), by monotonicity of the kernel
and partial summation. The same discarded range in the
integral down to zero costs \(O(e^{3a/4}/\beta)\).
Substitute \(p=yx\) to obtain \eqref{eq:muinter}.

For \eqref{eq:logBinter}, replace the local contribution
to the left side by \(H(p)=(2q)^{-1}\log I_0(2qp^{-j})\).
The total error is
\[
           O\left(\sum_p r_p^2\right)
           =O(1+\max(0,\log(1/\rho)))=o(u).
\]
Indeed \(\rho Z=W-a\to\infty\), and either \(W\le u^4\)
or \(\rho\to1\). On \(p\le y\) extract \(p^{-j}\) first.
By Mertens' theorem and partial summation,
\begin{equation}\label{eq:mertinter}
       \sum_{p\le y}p^{-j}
            =\log W+O(1)+(1+o(1))\frac{e^a}a .
\end{equation}
For the part \((p^\beta-1)/p\) compare with
\(\int_0^a (e^s-1)\dd s/s\sim e^a/a\).
For instance split at \(p=\sqrt y\), where the lower part
is \(O(e^{a/2})\) using \(p^\beta-1\le\beta p^\beta\log p\).
On the upper part use the prime number theorem, or the
exponential error for the reciprocal measure.
The continuous term \(e^a/a\) equals
\(Z^{-1}\int_0^y p^{-j}\dd p\).

On \(0<p\le y\) the difference \(p^{-j}-H(p)\)
is nonnegative, decreasing, of size
\(O(q^{-1}(1+\log(y/p)))\). This follows from
\(R\le1\) and the Gaussian angular bound.
Its sum over primes equals the integral with measure
\(\dd p/Z\) up to \(o(e^a/Z)\). To see this, use the
prime number theorem on \([\eps y,y]\) for fixed \(\eps\).
Below \(\eps y\), after removing \(p<\sqrt y\) at cost
\(O(\sqrt y Z/q)=o(e^a/Z)\), the sum and integral are
\(O(\eps(1+\log(1/\eps))e^a/Z)\).
For \(p>y\), \(H(p)\asymp q p^{-1-\rho}\) is decreasing.
After applying the prime number theorem the replacement of
\(1/\log p\) by \(1/Z\) costs a relative \(O(1/(\rho Z))\),
by integrating the additional weight \(\log(p/y)/Z\).
Thus the total continuous contribution in addition to
\(\log W\) is
\[
        \frac1Z\int_0^\infty H(p)\dd p
                         =\frac{e^a}Z j\bJ(j).
\]
All errors are \(o(u)\) since \(e^a\bJ(j)/Z\asymp u\).
This proves \eqref{eq:logBinter}.

At the minimizing values for any of the orders \(q\),
\(\lfloor q\rfloor,\lceil q\rceil\), we have
\(\log B(2q,\rho)\ll q(u+\log W)\), by these bounds
uniformly for multiples in a fixed positive compact interval.
Convexity and nonnegativity of \(\log B\) in the order
give a variation \(O((u+\log W)/q)=O(1)\) of the minimized
expression over a unit change, by testing at each of the
two minimizers. Monotonicity of norms now gives
\eqref{eq:intermin} for real orders.

Finally \(a\sim v,\ W-a\sim d\) imply
\(\bJ(j)\sim\bJ(j_*)\) by continuity in the interior
and \eqref{eq:Jinterior} at the endpoints. Hence
\[
 a=v+\log\frac W{\bJ(j_*)}+o(1),\qquad
 \frac{\log B(q,\rho)}{2q}=\log W+j_*^2u+o(u).
\]
Expanding \(L(W-a)/(2(W+a))\) at \(a=v\), with remainder
\(O(u(1+\log v)^2/W)=o(u)\), proves \eqref{eq:interexp}.

\subsection{The slope of the minimum}

Differentiate \(\bE(q)\) at fixed \(X\). The minimizer
depends smoothly on \(q\) by strict positivity of the
second derivative in \(\rho\). Its derivative drops out
by stationarity. What remains, besides \(-1/W\), is
\((2q)^{-1}\sum_p E_p\), where \(E_p\) is the relative entropy
of the angular law at \(p\) with respect to the uniform law.
Indeed, for \(Y_p=-2\log|1-z_p|\) we have
\(E_p=q\et_{q,\rho}^p Y_p-\log\EE e^{qY_p}\).
The derivatives converge absolutely for \(\rho>0\).

With \(H_1(z)=2zR(z)-\log I_0(2z)\), we claim
\begin{equation}\label{eq:entropy}
   \frac1{2q}\sum_p E_p
      \sim\frac{y}{2q Z}\int_0^\infty H_1(x^{-j})\dd x
        =\frac{e^a}Z(1-j)\bJ(j).
\end{equation}
The equality follows from \eqref{eq:Jinterior}.
For \(p\le y\), the logarithm of the maximum normalized
density is \(O(\log(2+(y/p)^j))\) by angular comparison,
giving the same bound on \(E_p\). Thus the range
\(p\le\eps y\) contributes \(O(\eps(1+\log(1/\eps))y/Z)\)
to the sum for large \(q\) at fixed \(\eps\).
The corresponding bound for the integral holds by the same
estimate on the angular density with exponent \(2z\cos\theta\).
For \(\eps y\le p\le y\), replacing \(qY_p\) by
\(2qr_p\cos\theta\) costs \(o(1)\) uniformly in the
entropy, since both exponents are bounded and their
difference tends uniformly to zero. For \(p>y\)
the cost is \(O(qr_p^2)=O(H_1(qr_p)/q)\) by the same
comparison, since \(H_1(z)\asymp z^2\) for \(0<z\le1\).
Here \(H_1'(z)=2zR'(z)>0\).
Partial summation as in the proof of \eqref{eq:logBinter}
and \(\rho Z\to\infty\) give the equivalence in
\eqref{eq:entropy}, the integral being bounded below
independently of \(j\). Using \(e^a\bJ(j)\sim L\),
\(W/Z=j\), and \(1-j\sim1-j_*\), the last expression is
equivalent to \(r(q)\gg uv/W\). This absorbs \(-1/W\)
and completes the proof of Theorem~\ref{thm:interior}.

\section{The correction at Dickman levels}\label{sec:dicknorm}

We now specify the order at which the norm reaches a given
fraction of its maximum. It is convenient to parametrize
the level by a smoothness bound \(y\). This allows the
fraction itself to tend to zero or one.

\begin{thm}\label{thm:dicknorm}
Let \(y\to\infty,\ X/y\to\infty\), and set
\[
 V=\log y,\quad u=L/V,\quad
 \lambda=\dick(u),\qquad b=\dick(u-1)/\dick(u).
\]
Assume that \(\log u\le V^{3/5-\eps}\) for some fixed
\(0<\eps<3/5\). For \(t\) in a compact subset of
\((0,\infty)\) we have
\begin{equation}\label{eq:dicknorm}
  \log\frac{N_{ty/b}}{2\sqrt X\,\lambda}
    =\frac bV\left(\log t+C_*+\log 2+
                                  \frac{2-\gn}{u}+o(1)\right).
\end{equation}
For \(z\) in a compact subset of \(\R\),
\begin{equation}\label{eq:dicktail}
  \log\PP\big(|S(L)|>2\sqrt X\,\lambda\,e^{zb/V}\big)
    =-\left(\exp\left(z-1-C_*-\frac{2-\gn}u\right)+o(1)\right)
                                                           \frac yV .
\end{equation}
\end{thm}

For fixed \(\lambda\in(0,1)\) take \(y=X^{1/u}\),
\(\dick(u)=\lambda\). The right side in parentheses in
\eqref{eq:dicknorm} changes sign at
\(t=\frac12\exp(-C_*-(2-\gn)/u)\) up to \(o(1)\).
The norm is continuous and strictly increasing, since
\(|S(L)|\) is nonconstant. By \eqref{eq:sup} its value at
two is below \(\lambda M_X\) for large \(X\).
As \(g(X)=1+o(1/V)\), bracketing the zero with fixed
neighbouring values of \(t\) proves \eqref{eq:normthreshold}.
Taking \(z=(V/b)\log g(X)\) in \eqref{eq:dicktail}
gives \eqref{eq:suptail}. Thus this theorem will complete
Theorem~\ref{thm:sup}. The probability argument is given
in Section~\ref{sec:rates}.

\subsection{The contribution of a band of primes}

We may take \(k=ty/b\) integral in \eqref{eq:dicknorm}.
In fact \(b=\exp(o(V))\) by the bounds below, so consecutive
integers correspond to a change \(o(1)\) in \(\log t\).
Set
\[
 m=y/V^{16},\quad M=yV^{16},\quad P=\log m,\quad w=L/P .
\]
By \eqref{eq:align} with \(\delta=L^{-2}\) it costs
\(O(L^{-2}+\pi(m)\log L/k)=o(b/V)\) in log norm to align
the primes up to \(m\). The resulting polynomial divided by
\(2\sqrt X\) is
\begin{equation}\label{eq:alignedpoly}
            \sum_{P^-(n)>m} \frac{A(X/n,m)}{n} f(n).
\end{equation}

Both ranges of \(u\) use the estimate
\begin{equation}\label{eq:bandbess}
 \frac1{2k}\sum_{m<p\le M}\log I_0(2kb/p)
          =\frac bV\big(16\log V+\log(2t)+C_*+o(1)\big).
\end{equation}
The prime number theorem with exponential error and
partial summation against the decreasing integrand give
\[
       \frac{b}{2tV}\int_{V^{-16}}^{V^{16}}
                                  \log I_0(2t/x)\dd x + o(b/V).
\]
Here replacing \(1/\log p\) by \(1/V\) costs
\(O(b(\log V)^2/V^2)\), since the integral is \(O(\log V)\).
For the exponential error use, for example, the supremum
of the integrand \(O(V^{16})\) times the error in the count
on subintervals of \([m,M]\). Substitute \(s=2t/x\) and
use \eqref{eq:bessel}, with \(\log I_0(s)=O(s^2)\)
at zero and \(\log I_0(s)=s+O(\log(2+s))\) at infinity.
This proves \eqref{eq:bandbess}.

\subsection{The sharp cutoff for bounded smoothness parameter}

First assume \(u\) bounded. For bounded \(a=\log x/P>1\)
and \(\log(x/m)\to\infty\) we will show
\begin{equation}\label{eq:smoothsecond}
       A(x,m)=\dick(a)+(\gn-2)\dick'(a)/P+o(1/P).
\end{equation}
For \(a\) in a compact subset of \((0,\infty)\) we also
have \(A(x,m)=\dick(a)+O(1/P)\), including the point one.

Indeed apply inclusion and exclusion over primes \(p>m\).
The \(l\)-th term sums \(g(x/(p_1\cdots p_l))/(p_1\cdots p_l)\)
over ordered distinct primes with multiplier \((-1)^l/l!\).
Only \(l\le a\) occur, and allowing repetitions costs
\(O(1/m)\) by summing \(p^{-2}\). Replace the reciprocal
prime measure in \(s=\log p/P\) by \(\dd s/s\) on \([1,a]\).
The error in each replacement is
\(O((1+\log x)e^{-c\sqrt P})\) by partial summation,
since \(g\) has variation \(O(1+\log x)\) up to \(x\)
by summing its jumps and its decreases. The total masses
of the other measures are bounded.

The sum of these signed convolutions, including the unit
mass at zero, has cumulative function \(\dick\). In fact
multiplication of the density at \(s>1\) by \(s\) cancels
one of the denominators in each summand, with \(l\)
choices. This gives minus the cumulative function at \(s-1\).
Thus up to an exponentially small error we obtain
\[
               g(x)+\int_1^a \dick'(s)g(m^{a-s})\dd s ,
\]
where the integral is taken as zero if \(a\le1\).
Use \(g(e^z)-1=O(e^{-z/2})\) for \(z\ge0\). The derivative
\(\dick'\) is Lipschitz on bounded intervals to the right of
one by the differential equation, using the right limit at one.
For \((a-1)P\to\infty\) the correction after the substitution
\(z=(a-s)P\) is given by
\[
 \int_0^\infty (g(e^z)-1)\dd z
   =\lim_{B\to\infty}\left(\sum_{n\le B}n^{-1}
                            -2g(B)-\log B\right)=\gn-2 .
\]
This proves both assertions, including the approach from
above to \(a=1\).

Consequently
\begin{equation}\label{eq:Acent}
     \log A(X,m)=\log\lambda+
          \frac bV\left(\frac{2-\gn}u-16\log V+o(1)\right)
\end{equation}
by \(w=uV/P\) and \(u\dick'(u)=-b\dick(u)\).
The terms of \eqref{eq:alignedpoly} with any prime above
\(M\) have norm \(O(V^{-17/2})\) by \eqref{eq:rough},
whose proof uses only the coefficient bound and remains
valid after alignment. Of the rest, those with at least
two primes above \(m\), counted with multiplicity, have
absolute sum \(O((\log V/V)^2)\). To see this, sum first
over the two prime factors and use
\[
  \sum_{m<p,p'\le M}\frac{g(X/(pp'))}{pp'}
    \le\left(\sum_{m<p\le M}\frac1p\right)^2\ll(\log V/V)^2 .
\]
These errors are \(o(1/V)\) also in log norm since
\(A(X,m)\gg1\). The remaining sum is affine and its
nonconstant part is \(O(\log V/V)\) in absolute value.
Expanding its log modulus to first order, with a uniform
remainder \(O((\log V/V)^2)\) before exponentiating,
adds to \(\log A(X,m)\) the quantity
\[
         \frac1{2k}\sum_{m<p\le M}\log I_0
                       \left(\frac{2k A(X/p,m)}{p A(X,m)}\right)
                    +O((\log V/V)^2).
\]
If \(u\) stays away from one, the ratio of \(A\)'s is
\(b+O(\log V/V)\) by the one-term estimate and the
Lipschitz property of \(\dick\). The replacement costs
\(O((\log V/V)^2)\) since \(0\le I_0'/I_0\le1\).

When \(u\to1\), \(X/p<m\) throughout the band, so the
numerator is \(g(X/p)\), allowed to be zero for \(p>X\).
Use \(I_0'(s)/I_0(s)\ll\min(1,s)\) for \(s\ge0\).
The additional cost of replacing \(g(X/p)\) by one is
\[
 \ll\sum_{m<p\le M}\frac1p\min(1,y/p)\min(1,\sqrt{p/X})
             \ll\frac{\sqrt{y/X}}{V}=o(1/V)
\]
by dyadic summation. Here \(\dick(u-1)=1\).
This also permits \(X/y\) to tend arbitrarily slowly
to infinity. Combining \eqref{eq:Acent} and
\eqref{eq:bandbess} proves \eqref{eq:dicknorm} for
bounded \(u\).

\subsection{The slope on a full unit interval}

Now let \(u\to\infty\). We need a relative estimate for
the coefficients in \eqref{eq:alignedpoly}. Put
\(h(s)=-(\log\dick)'(s)\), with \(h(s)=0\) below one
and \(h(1)=1\) by right continuity,
and let \(\xi(s)>0\) solve \(e^\xi=1+s\xi\) for \(s>1\).
We use the classical bounds
\begin{equation}\label{eq:dickslope}
         h\ \text{is nondecreasing},\qquad
                  \xi(s)\le h(s)\le\xi(s+1)\quad(s>1)
\end{equation}
as in the discussion after \cite[(7.7)]{Gor}.
Here is a short verification. The integral identity for
\(\dick\) gives
\[
     h(s)^{-1}=\int_0^1\frac{\dick(s-1+x)}{\dick(s-1)}\dd x .
\]
On \(1<s<2\), \(h(s)=1/(s(1-\log s))\) is strictly
increasing. The right derivative at two is positive since
\(h(2)>3/2\) and for \(s>2\)
\[
                 h'(s)=h(s)(h(s)-h(s-1)-1/s).
\]
There can be no first subsequent zero of \(h'\). Indeed,
strict increase on the previous unit interval makes the
derivative of the integral strictly negative there at its
right endpoint. To bound \(h(s)\) from below use
\(s=\int_0^1\dick(s-x)/\dick(s)\dd x\le\int_0^1 e^{x h(s)}\dd x\).
The opposite comparison at \(s+1\) gives the upper bound.
In particular \(\xi'(s)\ll1/s\) for large \(s\), so
\[
 h(s)=\xi(s)+O(1/s),\qquad h'(s)=O((\log s)/s),\qquad
                      b=u h(u)\asymp u\log u .
\]

Hildebrand's theorem \cite{Hil}, in the form
\cite[(1.2)]{Gor}, and partial summation give
\begin{equation}\label{eq:hil}
 A(m^a,m)=\dick(a)\left(1+O_\eps\left(\frac{\log w}P\right)\right)
                               \qquad(1\le a\le w).
\end{equation}
Indeed, for each such \(a\),
\(P\ge(\log\log(m^a))^{5/3+\eps'}\) for suitable
\(\eps'>0\), since \((3/5-\eps)(5/3+\eps')<1\).
The same holds throughout the summation down to \(m\).
With \(x=m^a\), the main term of the weighted count is
\[
       \tfrac12\dick(a)+\tfrac14\int_0^{\log x}
                  e^{-v/2}\dick(a-v/P)\dd v.
\]
Use the count \(\lfloor x e^{-v}\rfloor\) below \(m\).
Its rounding error and the integral omitted beyond
\(\log x\), divided by \(\dick(a)\), cost
\(O(x^{-1/2}/\dick(a))\), exponentially small by
\eqref{eq:dickslope}. In the integral the ratio to
\(\dick(a)\) lies between one and
\(\exp(Cv\log w/P)\) before multiplication by the weight.
This proves \eqref{eq:hil}. For \(0\le a<1\) use the
upper bound \(A\le1=\dick(a)\).

Write
\[
  h_1=\log\frac{\dick(w-1)}{\dick(w)},\qquad \theta=h_1/P .
\]
At the indices of \eqref{eq:alignedpoly},
\(s=(\log n)/P\) is zero or at least one.
Concavity of \(\log\dick\) gives
\(\dick(w-s)/\dick(w)\le e^{h_1 s}\) for \(1\le s\le w\).
For \(1\le s\le w/2\) we also have
\begin{equation}\label{eq:fullunit}
          \log\frac{\dick(w-s)}{\dick(w)}
                      \ge h_1s-C s(s-1)/w .
\end{equation}
Indeed the values of \(h\) on \([w-s,w]\) differ by
\(O(s/w)\) by \eqref{eq:dickslope} and the derivative of
\(\xi\). The first unit of integration is exact, so only
the remaining \(s-1\) units incur this cost. The inequalities
are equalities at zero as well. This choice of slope will
avoid a relative loss when \(u\) grows very slowly.

For later use the same bounds give
\begin{align}
  \log\dick(w)&=\log\lambda-16b(\log V)/V+o(b/V),  \label{eq:alarge}\\
  h_1&=\log b+O((\log V)/V),\qquad
  p^\theta=b\left(1+O\left(\frac{(\log u)\log V}V\right)\right)
                       \quad(m<p\le M).            \label{eq:plarge}
\end{align}
For the first line integrate \(h\) from \(u\) to \(w=uV/P\),
using the bound on \(h'\) and \(h(u)\asymp\log u\).
For the second use \(h(s)-h(s-1)=O(1/s)\), the derivative
of the log ratio over a unit interval. Here and below
\((\log u)(\log V)^2/V=o(1)\).

\subsection{A product comparison retaining prime powers}

Apply Lemma~\ref{lem:row} to
\(U=\prod_{p>m}(1-p^{-1+\theta}f(p))^{-1}\), which is
admissible since \(\theta=o(1)\). Write \(D=(\log D_1)/P\)
under its law. By \eqref{eq:hil}, \eqref{eq:fullunit}
and \eqref{eq:dual}, the norm of \eqref{eq:alignedpoly}
divided by \(\dick(w)\|U\|_{2k}\) is at most
\(1+O(\log w/V)\) and at least
\begin{equation}\label{eq:rowt}
      (1-O(\log w/V))\,\EE_1\left[
             \one_{\{D\le w/2\}}\exp(-C D(D-1)/w)\right].
\end{equation}
The errors \(O(\log w/V)\) here are \(o(b/V)\), since
\(w\sim u\to\infty\) and \(b=u h(u)\sim u\log u\).
In fact the ratio of the two coefficients at \(n\),
including the factor \(\dick(w)\) in the denominator,
is \(e^{-s h_1} A(X/n,m)/\dick(w)\).

For \(A_0=b\log V/V\) we have
\begin{equation}\label{eq:facD}
      \EE_1 D\ll A_0,\qquad
      \EE_1 D(D-1)\ll A_0^2+A_0(\log V)/V .
\end{equation}
To verify these estimates put \(r_p=p^{-1+\theta}\)
and \(l_p=(\log p)/P\).
By \eqref{eq:Rtail} the means of \(R_p\) are
\(O(\min(r_p,kr_p^2))\). In the sum with weight \(l_p\)
use \eqref{eq:plarge} below \(y\) to obtain \(O(A_0)\),
and partial summation above \(y\) to obtain
\(O(k b^2/(yV))=O(b/V)\), since \(y^\theta\asymp b\).
In the second estimate pairs of distinct primes contribute
\(O(A_0^2)\) by independence. For a single prime write
\[
 l_p R_p(l_p R_p-1)
   =l_p^2 R_p(R_p-1)+l_p(l_p-1)R_p .
\]
The expectation of the first term sums to
\(O(\sum_{p>m} l_p^2 r_p^2)=\exp(-V+o(V))\)
by \eqref{eq:Rtail}. For the other, \(l_p-1\ll\log V/V\)
up to \(y\). Above \(y\) the extra summand
\(\log(p/y)/P\) in this weight costs \(O(1/V)\) relative
to the bound on the first moment there, by integration
against \(p^{-2+2\theta}\). This proves \eqref{eq:facD}.

In particular \(\EE_1 D(D-1)/w=o(b/V)\), since
\(b\ll w\log w\). Also
\(\PP_1(D>w/2)\ll \EE_1 D(D-1)/w^2=o(1)\)
and the latter bound is \(o(b/V)\). For the \(o(1)\)
use \(A_0/w\ll(\log u)\log V/V=o(1)\).
Jensen conditional on \(D\le w/2\) now shows that the
logarithm of \eqref{eq:rowt} is at least \(-o(b/V)\).
We have proved
\[
       \log\frac{N_k}{2\sqrt X}=
              \log\dick(w)+\log\|U\|_{2k}+o(b/V).
\]

In the log norm of the product retain the linear term
of the logarithm at each prime, at total cost
\(O(\sum_{p>m}r_p^2)=o(b/V)\).
Above \(M\), the sum of \(\log I_0(2kr_p)/(2k)\)
is \(O(k\sum_{p>M}r_p^2)=o(b/V)\).
On the band, replacing \(r_p\) by \(b/p\)
costs \(O(b(\log u)(\log V)^2/V^2)=o(b/V)\)
by \eqref{eq:plarge} and the derivative bound on
\(\log I_0\). Apply \eqref{eq:bandbess} and
\eqref{eq:alarge}. The terms \(16b(\log V)/V\)
cancel, and \((2-\gn)/u=o(1)\). This proves
\eqref{eq:dicknorm} in the remaining case.

\section{The primes next to the cutoff}\label{sec:edge}

At orders comparable with \(X\), the multiplier of \(f(p)\)
for \(p\) near \(X\) depends on the small integer
\(\lfloor X/p\rfloor\). Smoothing out this dependence
would change the result. In this section and the next put
\[
  R_X=|S(L)|/M_X,\qquad d=\pi(X),\qquad
  \Lambda(w)=w-\log I_0(w)\quad(w\ge0),
\]
\begin{equation}\label{eq:K}
  K(t)=\int_0^1\Lambda\left(\frac{2t}x g(1/x)\right)\dd x,
  \qquad K_\infty=\frac12\int_0^1
                  \log\left(\frac{4\pi}x g(1/x)\right)\dd x .
\end{equation}
The function \(\Lambda\) is strictly concave and increasing,
with \(\Lambda(0)=0\), \(\Lambda'(w)\ll(1+w)^{-1}\)
and \(\Lambda(w)=\tfrac12\log(2\pi w)+o(1)\) at infinity.
These facts follow by differentiating the angular integral
and scaling \(\theta\) by \(1/\sqrt w\) near zero.
In particular \(K(0)=0\) by continuous extension, with
\(C(1+|\log x|)\) as a majorant for \(0<t\le1\).
Thus \(K\) is strictly concave and continuously differentiable
on \((0,\infty)\), with \(K'\) decreasing from infinity
to zero. Indeed use monotone convergence at zero, and
\(\Lambda'(w)\ll 1/w\) away from zero.
Also \(K(t)-\tfrac12\log t\to K_\infty\).

\begin{thm}\label{thm:edge}
Uniformly for \(t\) in compact subsets of \((0,\infty)\),
\begin{equation}\label{eq:Kmoment}
            \log\EE R_X^{2t X}=-(K(t)+o(1))X/L.
\end{equation}
For \(q/X\to\infty\) one has
\begin{equation}\label{eq:Klast}
       \log\EE R_X^{2q}
           =-\tfrac d2\log(q/X)-(K_\infty+o(1))X/L .
\end{equation}
For fixed \(z>0\), let \(t_z>0\) satisfy \(K'(t_z)=2z\).
Then
\begin{equation}\label{eq:Kprob}
       \log\PP(R_X>e^{-z/L})\sim
                     -\big(K(t_z)-2t_z z\big)X/L .
\end{equation}
For any \(z\downarrow0\),
\begin{equation}\label{eq:Ktiny}
       \log\PP(R_X>e^{-z/L})=-\tfrac d2\log(1/z)
             +\left(\frac{1+\log4}{2}-K_\infty+o(1)\right)X/L .
\end{equation}
\end{thm}

In particular the coefficient \(d\) in \eqref{eq:Klast}
and \eqref{eq:Ktiny} is the exact number of primes up to \(X\),
even when the logarithm it multiplies is arbitrarily large.
We prove the moment assertions here and the probability
assertions in Section~\ref{sec:rates}.

\subsection{The sum after alignment}

Write \(c_n=n^{-1/2}/M_X\) for \(n\le X\), set \(m=X/L^6\)
and align the primes up to \(m\). Since \(m^2>X\), the
aligned sum divided by \(M_X\) is
\[
     1+\sum_{m<p\le X} A_p(f(p)-1),\qquad
                         A_p=\frac{g(X/p)}{p\,g(X)} .
\]
Let \(R_0\) denote its modulus. Put \(D=\sum A_p(1-\Re f(p))\),
\(d_0=\sum A_p\ll\log L/L\), both sums over this band.
The imaginary part has square at most \(2d_0D\) by Cauchy,
and \(D\le2d_0\). Thus \(\log R_0=-D(1+O(d_0))\) uniformly,
even arbitrarily near the maximum. As \(w\Lambda'(w)\ll1\),
for \(q'\) within relative \(O(1/L)\) of \(q>0\) we obtain
\begin{equation}\label{eq:Rzero}
          \log\EE R_0^{2q'}=
                  -\sum_{m<p\le X}\Lambda(2q A_p)+o(X/L).
\end{equation}
Indeed, use the two deterministic multiples of \(D\) as
bounds before exponentiation, then independence. The cost
of the change of argument is \(O(d_0)\) per prime.

For \(q/X\) in a compact subset of \((0,\infty)\), first
take \(q\) integral and use \eqref{eq:align} with
\(\delta=L^{-2}\). The change in log moment is \(o(X/L)\).
The prime number theorem in \eqref{eq:Rzero} gives
\eqref{eq:Kmoment}, using Riemann integration for \(p/X\)
on compact subintervals of \((0,1]\). The portion
\(p\le\eps X\) is \(O(\eps(1+\log(1/\eps))X/L)\)
by summing \(1+\log(X/p)\) and using \(\log p\asymp L\)
on the band.

\subsection{Keeping the cost of the smaller primes}

Now take integer \(q\) with \(q/X\to\infty\). For the
lower bound take arcs of half-width \(\delta=L^{-2}\sqrt{X/q}\).
In the proof of \eqref{eq:align} keep the exact factor
\((\delta/\pi)^{\pi(m)}\) in the moment. The cost of the
other terms in its logarithm is \(O(q L^2\delta^2)=o(X/L)\).
Hence
\[
            \log\EE R_X^{2q}\ge
                  \log\EE R_0^{2q}-\tfrac12\pi(m)\log(q/X)-o(X/L).
\]
For the upper bound keep just the pairs \(1,p\) in
\(1-R_X^2\), giving
\[
       1-R_X^2\ge 2\sum_{p\le m} c_1 c_p(1-\Re f(p)).
\]
Use this in \(R_X^{2l}\) with \(l=\lfloor q/L\rfloor\),
and bound the conditional moment of order \(2(q-l)\)
over the large primes by alignment at fixed small phases.
Positivity in the integer expansion gives this bound
regardless of the fixed phases. It follows that
\[
       \log\EE R_X^{2q}\le
          \log\EE R_0^{2(q-l)}
                   -\sum_{p\le m}\Lambda(2l c_1 c_p).
\]
Since \(\Lambda(w)\ge\tfrac12\log w-O(1)\) for \(w>0\),
the sum is at least \(\tfrac12\pi(m)\log(q/X)-O(\pi(m)L)\),
with error \(o(X/L)\). By \eqref{eq:Rzero} the two bounds
agree up to \(o(X/L)\). Finally on \(m<p\le X\)
we have \(2q A_p\to\infty\) uniformly. Subtract
\(\tfrac12\log(q/X)\) from each \(\Lambda(2q A_p)\)
and apply the prime number theorem as before to obtain
\eqref{eq:Klast}. For both formulas monotonicity of the
moments of \(R_X\le1\) between consecutive integer orders
proves the assertions for all real orders in the stated ranges.

\section{Relative precision near the maximum}\label{sec:sphere}

A last change of scale brings back a volume calculation.
At first sight one might approximate the set of phases
giving \(R_X>1-\delta\) by an ellipsoid centred at zero.
This gives the correct equivalent when \(\delta X\to0\).
Already at \(\delta=1/X\) the first correction changes
the leading constant.

For \(n\le X\) put \(a_n=(v_p(n))_{p\le X}\in\R^d\), the
vector of prime exponents. Retain the probabilities
\(c_n=n^{-1/2}/M_X\) and define
\[
  \bar a=\sum_n c_n a_n,\qquad
  V=\sum_n c_n(a_n-\bar a)(a_n-\bar a)^{\mathsf T}.
\]
The covariance \(V\) is positive definite, as seen by
considering \(1\) and the primes. Put
\[
 h_n=1+(a_n-\bar a)^{\mathsf T} V^{-1}(a_n-\bar a),
             \qquad H_X=\sum_n c_n h_n^2.
\]

\begin{thm}\label{thm:sphere}
With \(d=\pi(X)\), we have
\begin{equation}\label{eq:Hlimit}
                 H_X\sim dX\int_0^1\frac{x}{g(1/x)}\dd x .
\end{equation}
At real orders \(q/(X\sqrt d)\to\infty\),
\begin{equation}\label{eq:sphmoment}
       \EE R_X^{2q}\sim
          \frac{\exp((H_X-d^2)/(16q))}
                          {(4\pi q)^{d/2}\sqrt{\det V}} .
\end{equation}
For every \(0<\delta=o(\sqrt d/X)\),
\begin{equation}\label{eq:sphprob}
      \PP(R_X>1-\delta)\sim
        \frac{(\delta/(2\pi))^{d/2}}{\Gamma(1+d/2)\sqrt{\det V}}
                             \exp(\delta H_X/(4d)).
\end{equation}
\end{thm}

In particular the correction in \eqref{eq:sphmoment}
is of constant size for \(q\asymp dX\). Both formulas
use \(H_X\) itself, also when the correction diverges.

\subsection{The common angle}

Let \(D=d+1\), \(b_n=(a_n,-1)\in\R^D\), and
\(M=\sum c_n b_n b_n^{\mathsf T}\).
The Schur complement gives \(\det M=\det V\) and
\(b_n^{\mathsf T}M^{-1}b_n=h_n\). On the integers up to
\(X\) with probabilities \(c_n\), \(h_n\) is the squared
norm of evaluation at \(n\) on the subspace spanned by
the constant and the coordinates of \(a_n\). Indeed the
coordinates of \(M^{-1/2}b_n\), as functions of \(n\),
are an orthonormal basis. Thus
\begin{equation}\label{eq:hbound}
            h_n\le1/c_n\le2X,\qquad \sum c_n h_n=D.
\end{equation}
Consider first the smaller subspace retaining the constant
and just the primes above \(\sqrt X\). The latter coordinates
are indicators of disjoint classes of probabilities
\(A_p=g(X/p)/(p g(X))\). The residual class has probability
\(A_0\gg1\) by Dickman's theorem. In this subspace the
squared norms of evaluation on the respective classes are
\(1/A_p\) and \(1/A_0\). Their increases to \(h_n\)
are nonnegative with mean equal to the difference of the
dimensions, \(\pi(\sqrt X)\). By \eqref{eq:hbound},
\[
      H_X=A_0^{-1}+\sum_{\sqrt X<p\le X} A_p^{-1}
                            +O(X\pi(\sqrt X)).
\]
This gives \eqref{eq:Hlimit} by the prime number theorem,
using \(g(1/x)\asymp1\) for \(0<x\le1\).

Write \(y\) for the \(d\) prime angles together with an
independent uniform angle on the circle. Let
\[
  B_0(y)=\sum_n c_n(1-\cos(b_n^{\mathsf T}y)),\qquad
  J(t)=\EE e^{-t B_0(y)}=\EE e^{-t} I_0(tR_X).
\]
The last coordinate rotates the entire sum. We show that
for \(t/(X\sqrt d)\to\infty\),
\begin{equation}\label{eq:laplace}
         J(t)\sim (2\pi t)^{-D/2}(\det V)^{-1/2}
                                      \exp(H_X/(8t)).
\end{equation}

Fix a sufficiently small \(\eta>0\). We can restrict the
integral to
\(\dist(b_n^{\mathsf T}y,2\pi\Z)\le\eta\) for every \(n\)
at relative cost at most
\begin{equation}\label{eq:off}
                       C X\sqrt{1+t}\exp(-c_\eta t/X).
\end{equation}
In fact, on the exceptional part for a given \(n\) its
factor is bounded by \(\exp(-c_\eta t/X)\) by
\eqref{eq:hbound}. Removing it increases the unrestricted
integral by a factor at most
\((e^{-tc_n}I_0(tc_n))^{-1}\ll\sqrt{1+t}\).
This follows by retaining its constant Fourier coefficient,
since all factors have nonnegative Fourier coefficients.
The expansions are absolutely convergent at each \(X,t\).

In the remaining region we may remove the reduction modulo
\(2\pi\) in all the constraints. Choose the last coordinate
in \([-\eta,\eta]\) by \(n=1\), then the prime angles in
\([-2\eta,2\eta]\). For \(n=pm\), if
\(|b_m^{\mathsf T}y|\le\eta\) then \(|b_n^{\mathsf T}y|\le3\eta\),
hence \(|b_n^{\mathsf T}y|\le\eta\) by its reduction.
This gives the assertion by induction. Conversely the
real constraints already force this choice of representatives.

\subsection{The Laplace integral}

Put \(z=\sqrt t M^{1/2}y\),
\(u_n=M^{-1/2}b_n/\sqrt{h_n}\), \(\alpha_n=c_n h_n\)
and \(s_n=h_n/t\). The \(u_n\) are unit vectors and
\(\sum\alpha_n u_n u_n^{\mathsf T}=I_D\).
As in Section~\ref{sec:frame}, the geometric
Brascamp--Lieb inequality bounds the transformed integral,
after extracting \((2\pi t)^{-D/2}(\det V)^{-1/2}\), by
\[
 \prod_n\left(\frac1{\sqrt{2\pi}}
     \int_{|x|\sqrt{s_n}\le\eta}
        \exp\left(-\frac{1-\cos(x\sqrt{s_n})}{s_n}\right)\dd x
                       \right)^{\alpha_n}.
\]
Each integral with its normalization is
\(1+s_n/8+O(s_n^2)\). Indeed the first correction to
the Gaussian integrand is \(s_n x^4/24\), with integrated
remainder \(O(s_n^2)\) by Taylor's formula and domination
by a polynomial times \(e^{-x^2/4}\) for small \(\eta\).
The log of the upper bound is
\(H_X/(8t)+O(d X^2/t^2)=H_X/(8t)+o(1)\).

For a lower bound integrate against standard Gaussian
measure in \(\R^D\) and use Jensen conditional on the
angle constraints. The rejected probability is at most
\(2X e^{-c_\eta t/X}\). The excess over the Gaussian
exponent is
\[
  \sum_n\alpha_n\left(\frac{s_n}{24}(u_n^{\mathsf T}z)^4
                    +O(s_n^2|u_n^{\mathsf T}z|^6)\right).
\]
Its conditional expectation is \(H_X/(8t)+o(1)\)
by Gaussian moments, using Cauchy--Schwarz on the excluded
region for each fourth moment. This proves \eqref{eq:laplace}.

\subsection{The change from a linear to a logarithmic exponent}

Put \(A(t)=\EE e^{-t(1-R_X)}\). Then
\(A(t)\sim\sqrt{2\pi t}\,J(t)\).
Indeed the small angles imply \(R_X\ge\cos\eta\).
Off this range use
\(e^{-t}I_0(tR_X)\gg e^{-t(1-R_X)}/\sqrt{1+t}\)
and \eqref{eq:off}. On it use the asymptotic for \(I_0\)
and \(\sqrt{R_X}=1+O(\eta^2)\), then let \(\eta\downarrow0\).

Take \(t=2q+d/2,\ \beta=2q/t\), and tilt the law by
\(e^{-t(1-R_X)}/A(t)\). Under this law
\(\sqrt t(R_X-\beta)\to0\) in probability.
Indeed for any fixed real \(l\) the logarithm of its
Laplace transform at \(l\) is
\begin{align*}
 \frac{l d}{2\sqrt t}+\log A(t+l\sqrt t)-\log A(t)
          &=O_l(d/t+H_X/t^{3/2})+o(1)=o(1).
\end{align*}
The function \(2q\log R+t(1-R)\) is maximal at \(\beta\).
Its difference from the maximum is \(o(1)\) in probability
by Taylor's formula and the ratio of exponentials is at
most one. Hence
\[
        \EE R_X^{2q}\sim A(t)\exp(2q\log\beta+t-2q).
\]
In the logarithm the terms \(-(d/2)\log(t/(2q))\),
\(2q\log\beta+t-2q\) and \(H_X/(8t)\) give respectively
\(-d^2/(8q),\ d^2/(16q)\) and \(H_X/(16q)\) with total
error \(O((d^3+d H_X)/q^2)=o(1)\). This proves
\eqref{eq:sphmoment}.

\subsection{The volume at a prescribed deficit}

We first prove
\begin{equation}\label{eq:Bdeficit}
   \PP(B_0<\delta)\sim
        \frac{(\delta/(2\pi))^{D/2}\exp(\delta H_X/(4D))}
                           {\Gamma(1+D/2)\sqrt{\det V}} .
\end{equation}
Set \(t=D/(2\delta)\). By Markov the contribution outside
the region of small angles is at most \(e^{t\delta}J(t)\)
times \eqref{eq:off}. By Stirling's formula
\(e^{t\delta}J(t)\) divided by the right side of
\eqref{eq:Bdeficit} is \(O(\sqrt D)\), so this is negligible.

In the region of small angles use \(M^{1/2}y=s\omega\)
with \(\omega\) on the unit sphere in \(\R^D\).
Put \(v_n=\sqrt{h_n}u_n^{\mathsf T}\omega\),
\(A_j=\sum c_n v_n^j\).
Then \(A_2=1,\ A_4^2\le A_6\).
The ratio of the volume to that of the ellipsoid with radius
\(s_0=\sqrt{2\delta}\) is the spherical average of
\((s_*/s_0)^D\), where \(s_*\) is the largest admissible
radius. In fact \(B_0\) is increasing on each ray up to
exit from the region. On \(\max_n s_0|v_n|\le\eta/2\),
\begin{equation}\label{eq:radius}
       D\log(s_*/s_0)= D\delta A_4/12+O(D\delta^2 A_6).
\end{equation}
Indeed \(s_*\in[s_0,2s_0]\), with
\[
           \delta=s_*^2/2-s_*^4 A_4/24+O(s_*^6 A_6).
\]
Use first \(1\le s_*^2/s_0^2\le 1+O(\delta A_4)\)
by the lower quartic bound for \(1-\cos\), then substitute
in the fourth power and expand the logarithm.
The upper inequality in \eqref{eq:radius} holds for
all directions with \(s_*\ge s_0\), which necessarily
have \(\max_n s_0|v_n|\le\eta\). Indeed one still has
\(s_*\le2s_0\) by the quadratic bound for small arguments
and \(\delta\ge s_*^2/2-s_*^4 A_4/24\), even if the ray
ends at the angle constraint. The constants in these Taylor
bounds can be taken absolute for \(0<\eta\le1/10\).

The condition for the lower bound fails with probability
at most \(C X e^{-c_\eta D/(\delta X)}\) if
\(\eta/(2s_0)\le\sqrt{2X}\), and otherwise never.
Use the Gaussian representation of a uniform direction,
bounding the event that the Gaussian radius is below
\(\sqrt D/2\) by \(e^{-cD}\), and \eqref{eq:hbound}.
The spherical moments give
\[
 \EE A_4=\frac{3H_X}{D(D+2)},\qquad \EE A_6\ll X^2/D^2,
\]
by dividing the Gaussian moments by the corresponding
moments of the radius. Thus Jensen on this set gives
a lower bound \(\exp(\delta H_X/(4D)+o(1))\).
The cost of conditioning is negligible even using
\(A_4\le2X\). The sixth-order error costs
\(O((\delta X)^2/D)=o(1)\).

For the upper bound directions with \(s_*<s_0\) contribute
\(o(1)\). For the others introduce a standard Gaussian
\(z\) in \(\R^D\) with direction \(\omega\), and restrict
to
\[
        \left|\frac{|z|^2}D-1\right|\le B_1/\sqrt D,
        \qquad B_1\to\infty,\quad B_1(1+\delta X)/\sqrt D\to0 .
\]
This restriction is independent of the direction and has
probability \(1-o(1)\). In the upper exponent of
\eqref{eq:radius} we can replace \(\omega\) by \(z/\sqrt D\)
with a factor \(1+O(B_1/\sqrt D)\) on each positive term.
Keep the constraints \(|u_n^{\mathsf T}z|\sqrt{r_n}\le2\eta\),
where \(r_n=\delta h_n/D\), then drop the radial restriction.
The geometric inequality bounds the resulting expectation
by a product with weights \(\alpha_n\) as in
\eqref{eq:laplace}. The normalized factors are at most
\begin{align*}
 &\frac{1}{\sqrt{2\pi}}\int_{|x|\sqrt{r_n}\le2\eta}
    \exp\left(-x^2/2+(1+O(B_1/\sqrt D))r_n x^4/12+C r_n^2 x^6\right)
                                                               \dd x\\
 &\hspace{35mm}\le 1+(1+O(B_1/\sqrt D))r_n/4+O(r_n^2).
\end{align*}
Here \(C\) can be fixed from \eqref{eq:radius} independently
of \(\eta\) and \(D\). Now choose \(\eta\) small in terms of
\(C\), so the integrand is bounded by \(e^{-x^2/4}\). The weighted sums of second-order errors
and of the change in first-order terms are respectively
\(O((\delta X)^2/D)\) and \(O(B_1\delta X/\sqrt D)\).
Thus the upper bound agrees with the lower bound.
The ball volume and the change of variables, with density
\((2\pi)^{-D}\) on the angles, give \eqref{eq:Bdeficit}.

\subsection{Removing the common angle}

Let \(Z=1-R_X\). Conditional on the prime angles the
fraction of common angles giving \(B_0<s\) is
\(\pi^{-1}\arccos((1-s)/R_X)\) if \(Z<s\), and zero
otherwise. Thus for \(0<s\le\delta\)
\[
 \PP(B_0<s)=(1+O(\delta))\frac{\sqrt2}\pi\EE (s-Z)_+^{1/2}.
\]
Integrate against \((\delta-s)^{-1/2}\dd s\) from
zero to \(\delta\). On the right the beta integral gives
\((1+O(\delta))\EE(\delta-Z)_+/\sqrt2\).
On the left use \eqref{eq:Bdeficit} uniformly for
\(0<s\le\delta\), as follows by taking sequences.
In the exponential one may replace \(s\) by \(\delta\)
at relative cost \(o(1)\) after integration. Indeed
the mean of \(\delta-s\) under the beta weight is
\(O(\delta/D)\) and \(\delta H_X/D^2=o(1)\).
Consequently
\[
     \EE(\delta-Z)_+\sim
       \frac{\delta(\delta/(2\pi))^{d/2}}{\Gamma(2+d/2)\sqrt{\det V}}
                           \exp(\delta H_X/(4d)).
\]
Bound the left derivative by the slopes between \(\delta\)
and \(\delta(1\pm l/d)\) for fixed \(l>0\). The exponential
ratio tends to one and the power ratio to \(e^{\pm l/2}\).
Let \(l\downarrow0\). Since the left derivative is
\(\PP(Z<\delta)\), this proves \eqref{eq:sphprob}.

\section{Logarithmic upper tails at growing levels}\label{sec:rates}

We finish with the probabilities above the range of
Theorem~\ref{thm:tails}. In addition to completing the
proofs of Theorems~\ref{thm:sup}, \ref{thm:dicknorm}
and \ref{thm:edge}, we give three formulas in terms
of the level itself and one centred at the norm.
Write \(Z=\log|S(L)|\).

\begin{thm}\label{thm:rates}
If \(s/T\to\infty\) and \(sT/L\to0\), then
\begin{equation}\label{eq:rates1}
          \log\PP(Z>s)\sim-\frac{s^2}{\log(L/(s\log s))}.
\end{equation}
For each \(c>0\) take \(x>0\) with \(x e^x=2c\).
Recall \(M_0(x)=\int_x^\infty e^{-v}\dd v/v\) for \(x>0\)
and put
\(z(c)=x/4+c M_0(x)\). Then
\begin{equation}\label{eq:rates2}
      \log\PP(Z>z(c)L/T)\sim-c^2 M_0(x)(L/T)^2 .
\end{equation}
The function \(z(c)\) increases continuously from zero to
infinity.

For \(0<\alpha\le\alpha_1<1/2\) with \(\alpha T\to\infty\)
put
\[
 j=1/2+\alpha,\qquad
 Q_\alpha=(L/\bJ(j))^{j/(1-j)},\qquad U_\alpha=L/\log Q_\alpha .
\]
Then
\begin{equation}\label{eq:rates3}
   \log\PP(|S(L)|>X^\alpha)
           \sim-2j(1-j)e^{-1/(1-j)}Q_\alpha U_\alpha .
\end{equation}
Finally, under \eqref{eq:interior} with \(r(q)\) from
Theorem~\ref{thm:interior}, for each fixed real \(z\),
\begin{equation}\label{eq:rates4}
       \log\PP(Z>\log N_q+z r(q))\sim-2e^{z-1} q r(q).
\end{equation}
\end{thm}

For \(s\) up to \(L/T^{h(X)}\), with \(h(X)\to\infty\)
arbitrarily slowly, \eqref{eq:rates1} in its range of
overlap agrees with \cite[Theorem 1]{AHZ}.
Indeed the denominator is then equivalent to \(\log(L/s)\).
The distinction matters, for example, at \(s=L/T^a\)
for any fixed \(a>1\), where the denominator is asymptotic
to \((a-1)\log T\). Formula \eqref{eq:rates2} treats
\(s\asymp L/T\), and \eqref{eq:rates3} treats larger
\(s\) up to any fixed proportion less than \(1/2\) of \(L\).
The centring in \eqref{eq:rates4} also applies to the approach
to \(L/2\) under \eqref{eq:interior}. Its proof gives explicit
replacements for \(\log N_q\) up to \(o(r(q))\).

\subsection{One change of measure}

Here is the elementary form we will use. Suppose at speed
\(B\to\infty\) and for each fixed \(t\) in an open interval
of positive numbers,
\begin{equation}\label{eq:laprate}
      B^{-1}\log\EE e^{2t B Y}=a_X+F(t)+o(1),
\end{equation}
where \(a_X\) is independent of \(t\), and \(F\) has
continuous strictly increasing derivative. If \(y_X\to y\)
with \(F'(t_0)=2y\) at an interior point, then
\begin{equation}\label{eq:lapout}
       B^{-1}\log\PP(Y>y_X)=a_X+F(t_0)-2t_0y+o(1).
\end{equation}
For the upper bound apply Markov at \(t_0\).
For the lower bound choose \(t>t_0\), arbitrarily close,
and tilt by \(e^{2t B Y}\) divided by its mean. Under the
new law \(Y\) converges in probability to \(F'(t)/2\).
Indeed apply Markov with \(t\pm h\) in the original
transform and take sufficiently small fixed \(h>0\).
The offset \(a_X\) cancels. Restrict to a small interval
about \(F'(t)/2\) above the desired level and undo the tilt.
Shrink the interval and let \(t\downarrow t_0\).
This proves \eqref{eq:lapout} even for a diverging offset.
We use subsequences whenever parameters in a compact set
need to converge.

\subsection{From powers of the logarithm to powers of the length}

For \eqref{eq:rates1} put \(D=\log(L/(s\log s))\)
and \(q=s/D\). Then \(D,q\to\infty\),
\(q\log q/L\to0\) and
\[
                  \log(L/(q\log q))\sim D .
\]
In fact if \(\log s\le T/2\), the logarithmic corrections
are \(O(\log T)=o(D)\). Otherwise \(\log s/\log q\to1\)
and \(\log D=o(D)\). In \eqref{eq:transitionlog},
\(M_0(x)=\log(1/x)+O(1)\) as \(x\to0\).
Hence \(\log\bM_{tq}(X)/(q^2 D)\to t^2\) for each fixed
\(t>0\). Use \eqref{eq:lapout} with \(Y=Z/s\),
\(B=q^2D,\ t_0=1,\ a_X=0\). This gives \eqref{eq:rates1}.

For \eqref{eq:rates2} take \(Y=ZT/L\), \(B=(L/T)^2\).
Now \eqref{eq:transitionlog} gives
\[
        F(c)=c^2(M_0(x)+e^{-x}),\qquad F'(c)/2=x/4+cM_0(x).
\]
Here \(x e^x=2c\), and the offset is zero. To see the range
and strict increase of the slope write
\[
        z(c)=\frac{x}{4}+\frac12\int_0^\infty
                              \frac{x}{x+s} e^{-s}\dd s .
\]
The cost \(2cz(c)-F(c)\) is \(c^2M_0(x)\). This proves
\eqref{eq:rates2}, also uniformly on compact \(c\)-intervals
in \((0,\infty)\).

For \eqref{eq:rates3} take \(W=\log(tQ_\alpha)\),
\(v=\log(L/W)\) for fixed \(t>0\). We have \(W\asymp T\)
and
\begin{equation}\label{eq:Wd}
    W-v=\frac{2j-1}{1-j}\log(L/\bJ(j))
                    +\log(W/\bJ(j))+\log t\to\infty ,
\end{equation}
since \(\bJ(j)\asymp_{\alpha_1} 1/\alpha\).
Thus \eqref{eq:interior} holds, and
\(\bJ(W/(W+v))\sim\bJ(j)\). This follows by continuity
if \(\alpha\) stays away from zero. If \(\alpha\to0\),
the first term of \eqref{eq:Wd} dominates since
\(\log(W/\bJ(j))=O(1+\log(\alpha T))\). Hence
\((W/(W+v)-1/2)/\alpha\to1\), and use \eqref{eq:Jinterior}.
Equivalently the parameter \(a\) at the minimizing point
in Section~\ref{sec:interior} equals
\(\log(L/\bJ(j))+o(1)\) by \eqref{eq:muinter}.
Substitute in \(L(W-a)/(2(W+a))\) and use
\(W=\frac{j}{1-j}\log(L/\bJ(j))+\log t\).
Equations \eqref{eq:intermin} and \eqref{eq:logBinter} give
\[
   \log N_{tQ_\alpha}
      =\alpha L+U_\alpha\left(j^2+j(1-j)\log t+o(1)\right).
\]
Take \(Y=(Z-\alpha L)/U_\alpha\), \(B=Q_\alpha U_\alpha\).
Along any sequence on which \(j\) converges, the limiting
function in \eqref{eq:laprate} is the limit of
\(2t(j^2+j(1-j)\log t)\). Its minimum is at the limit
of \(t=e^{-1/(1-j)}\), so \eqref{eq:lapout} at level zero
gives \eqref{eq:rates3}.

\subsection{The slope of the norm and the remaining levels}

We claim that throughout \eqref{eq:interior}, for fixed \(t>0\),
\begin{equation}\label{eq:rateslope}
           \log N_{tq}=\log N_q +r(q)(\log t+o(1)).
\end{equation}
Use \(u=L/W,\ W=\log q\) as in Section~\ref{sec:interior}.
If \(u\ge W^2\), then \(r(q)\gg uv/W\gg Wv\)
and \(r(tq)\sim r(q)\) uniformly on positive compact
\(t\)-intervals. Integrate \eqref{eq:interslope} and use
\eqref{eq:intermin}. In this case \(\bE(q)\) gives the
centre up to \(o(r(q))\).

If \(u<W^2\) take \(b_0=\dick(u-1)/\dick(u)\)
and \(y=q b_0\). Then \(V=\log y=W+O(\log W)\) since
\(b_0\sim u\log u\), by \eqref{eq:dickslope} and
\(\xi(u)\sim\log u\). Put \(u'=L/V\), \(b'=\dick(u'-1)/\dick(u')\).
We have \(u'\sim u\to\infty\), \(b'\sim b_0\),
and \(b'/V\sim u(\log u)/W\sim r(q)\).
Theorem~\ref{thm:dicknorm} applies at parameter \(t b'/b_0\).
It gives
\[
          \log N_{tq}=\log(2\sqrt X\,\dick(u'))
                 +\frac{b'}{V}(\log t+C_*+\log 2+o(1)).
\]
Subtract the value at \(t=1\) to obtain \eqref{eq:rateslope}
also in this case. Thus \(Y=(Z-\log N_q)/r(q)\)
at speed \(B=q r(q)\to\infty\) has \(F(t)=2t\log t\)
with zero offset. The optimizing parameter at level \(z\)
is \(e^{z-1}\), proving \eqref{eq:rates4}.

In the notation of Theorem~\ref{thm:dicknorm} take
\(Y=(V/b)\log(|S(L)|/(2\sqrt X\,\lambda))\)
and \(B=y/V\). Equation \eqref{eq:dicknorm} gives
\eqref{eq:laprate} with zero offset and limiting function
obtained from
\[
                   2t\big(\log t+C_*+\log 2+(2-\gn)/u\big)
\]
along any subsequence with \(1/u\) convergent. The optimizing
parameter is the limit of
\(\tfrac12\exp(z-1-C_*-(2-\gn)/u)\) along convergent levels.
This proves \eqref{eq:dicktail} and finishes
Theorems~\ref{thm:dicknorm} and \ref{thm:sup}.

Finally take \(B=X/L\) and \(Y=L\log R_X\).
By \eqref{eq:Kmoment}, \(F(t)=-K(t)\) with zero offset,
giving \eqref{eq:Kprob} at level \(-z\).
For \(z\downarrow0\) instead use \(Y=(L/z)\log R_X\)
at the same speed. With \(d=\pi(X)\), by \eqref{eq:Klast}
at \(q=tX/z\)
we have
\[
      a_X=-\frac{dL}{2X}\log(1/z),\qquad
                   F(t)=-\tfrac12\log t-K_\infty .
\]
The parameter for level \(-1\) is \(1/4\). This proves
\eqref{eq:Ktiny} and completes Theorem~\ref{thm:edge}.

\section*{AI assistance and verification}
OpenAI Codex (GPT-6) developed the arguments, conducted the
literature searches and prepared and reviewed the manuscript.
Separate finite checks in Lean include the fourth trace
contraction in Section~\ref{sec:frame}, given the frame identity
and the tensor of mixed moments, the centred identities
for sums over pairs in Section~\ref{sec:cell}, and bounds
on the weighted lengths for a finite frame as used in
Section~\ref{sec:sphere}. The estimates for integrals
and the asymptotic results are proved in writing.
No independent review is claimed.
\phantomsection

\end{document}